\documentclass[10pt]{amsart}
\pdftrailerid{}
\usepackage{mathtools,amssymb}
\usepackage{booktabs,array}
\usepackage{enumitem,needspace,setspace,etoolbox}
\setlist[enumerate]{font=\normalfont}
\usepackage[a4paper,left=2.8cm,right=2.8cm,top=3cm,bottom=3cm]{geometry}
\usepackage[hidelinks]{hyperref}
\AddToHook{cmd/subsection/before}{\Needspace{4\baselineskip}}
\AddToHook{cmd/subsubsection/before}{\Needspace{6\baselineskip}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Inn}{Inn}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\proj}{proj}
\newcommand{\Cent}{\mathrm{C}}
\newcommand{\Norm}{\mathrm{N}}
\newcommand{\Zent}{\mathrm{Z}}
\newcommand{\Fit}{\mathrm{F}}
\newcommand{\Osub}{\mathrm{O}}
\newcommand{\Db}{D^{\mathrm{b}}}
\newcommand{\Kb}{K^{\mathrm{b}}}
\newcommand{\Ltensor}{\mathbin{\otimes^{\mathbf{L}}}}
\makeatletter
\patchcmd{\@tocline}{\hfil\hbox}
  {\nobreak\leaders\hbox{\normalfont\kern.25em.\kern.25em}\hfill\hbox}
  {}{}
\patchcmd{\abstract}{\leftmargin3pc}{\leftmargin4pc}{}{}
\makeatother
\numberwithin{equation}{section}
\numberwithin{table}{section}
\hypersetup{pdftitle={A reduction of Broué's abelian defect group conjecture to quasisimple groups},
 pdfkeywords={Broué's abelian defect group conjecture, derived equivalence, group graded algebra, block extension, Brauer map, quasisimple group}}
\allowdisplaybreaks
\renewcommand{\le}{\leqslant}

\renewcommand{\ge}{\geqslant}

\title{A reduction of Brou\'e's abelian defect group conjecture to quasisimple groups}
\date{}
\begin{document}

\begin{abstract}
This is a companion paper of~\cite{KLBDM}.
Let $k$ be an algebraically closed field of prime characteristic $p$. Brou\'e's abelian defect group conjecture over $k$ predicts that a block $b$ of a finite group $G$ with abelian defect group $D$ is derived equivalent to its Brauer correspondent $b'$ in $\Norm_G(D)$. For principal blocks, Craven and Rouquier reduced several forms of Brou\'e's abelian defect group conjecture to simple groups, generalising a reduction of Marcus. This preprint considers the following graded form for arbitrary blocks. For every finite group $A$ containing $G$ as a normal subgroup of index prime to $p$ such that $b$ is $A$-invariant, there is an $A/G$-graded derived equivalence between $kAb$ and $k\Norm_A(D)b'$ compatible with the Brauer map. This condition holds for all blocks with abelian defect groups if and only if it holds when $G$ is quasisimple, $\Zent(G)$ is cyclic of order prime to $p$ and acts faithfully on $kGb$ by multiplication, and $D\not\le\Zent(G)$.\par Tang's preprint~\cite{Tang} proves Brou\'e's abelian defect group conjecture for $p=2$, and the present preprint acknowledges the priority. For completeness, the present preprint gives an independent proof for this case.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\enlargethispage{3pt}
\setcounter{tocdepth}{2}

\section{Introduction}\label{sec:intro}

Let $p$ be a prime and let $k$ be an algebraically closed field of characteristic $p$. For a finite group $H$, the blocks of $kH$ are the primitive idempotents of $\Zent(kH)$. Let $Q$ be a $p$-subgroup of $H$ and let $(kH)^Q$ be the subalgebra of elements of $kH$ fixed under conjugation by $Q$. The \emph{Brauer map} $\Br_Q\colon(kH)^Q\to k\Cent_H(Q)$ sends $\sum_{h\in H}a_hh$ to $\sum_{h\in\Cent_H(Q)}a_hh$. The defect groups of a block $c$ of $kH$ are characterised in~\cite[Theorem~6.2.1(ii)]{Linckelmann2018} as the $p$-subgroups $Q$ of $H$ maximal subject to $\Br_Q(c)\ne0$. By Brauer's first main theorem~\cite[Theorem~6.7.6(i),(ii)]{Linckelmann2018}, if $Q$ is a defect group of $c$, then $c'=\Br_Q(c)$ is a block of $k\Norm_H(Q)$ with defect group $Q$, the \emph{Brauer correspondent} of $c$. A prime on a block denotes its Brauer correspondent. Let $G$ be a finite group and let $b$ be a block of $kG$ with defect group $D$. Brou\'e's abelian defect group conjecture over $k$~\cite[Conjecture~6.7.10]{Linckelmann2018} asserts that if $D$ is abelian, then the algebras $kGb$ and $k\Norm_G(D)b'$ are derived equivalent. For principal blocks, Craven and Rouquier~\cite[Theorem~4.35]{CravenRouquier2013} reduced several forms of this conjecture to simple groups. The main theorem states that a graded form holds for all blocks with abelian defect groups if it holds for certain blocks of quasisimple groups.

Let $f$ be a block of $k\Cent_G(D)$ with $b'f=f$, and let $\Norm_G(D,f)$ be its stabiliser in $\Norm_G(D)$. By~\cite[Theorem~6.2.6(iii)]{Linckelmann2018} for $D\trianglelefteq\Norm_G(D)$, the idempotent $f$ is a block of $k\Norm_G(D,f)$ and $b'$ is the sum of the distinct $\Norm_G(D)$-conjugates of $f$. Moreover, $k\Norm_G(D,f)f$ and $k\Norm_G(D)b'$ are Morita equivalent. For abelian $D$, Brou\'e~\cite[Conjecture~6.1]{Broue1990} conjectured that the blocks $b$ of $kG$ and $f$ of $k\Norm_G(D,f)$ are isotypic, and asked in~\cite[Question~6.2]{Broue1990} whether the corresponding block algebras over a complete discrete valuation ring with residue field $k$ and sufficiently large fraction field of characteristic zero are derived equivalent. Since these algebras are free over the valuation ring, such an equivalence gives one over $k$ by~\cite[Corollary~2.2]{Rickard1991}.
\par Kessar and Linckelmann~\cite[the paragraph following Theorem~1.12]{KL} proposed the following refinement for any $p$-modular system $(K,\mathcal{O},F)$. Every block of $\mathcal{O}G$ with abelian defect group is splendidly Rickard equivalent to its Brauer correspondent. There is no splitting field hypothesis.\par In 2004 Navarro~\cite[p.~1139]{Navarro2004} proposed Galois versions of Dade's conjectures. The Kessar--Linckelmann refinement in the stronger form of~\cite[Theorem~84.2\textup{(i)}]{KLBDM} implies the alternating sum formula of the \emph{Galois--Dade conjecture} for blocks with abelian defect groups. See the argument following~\cite[Corollary~84.3]{KLBDM}. For a reduction of the general conjecture to a condition on the universal covers of nonabelian simple groups, see~\cite[Theorem~14.69 and Corollary~14.71]{Feit26}.\par
Marcus~\cite[\S 1]{Marcus2005} pointed out that the derived equivalence predicted by Brou\'e's abelian defect group conjecture should be compatible with extensions of index prime to $p$. Let $A$ be a finite group containing $G$ as a normal subgroup of index prime to $p$ such that $b$ is $A$-invariant, and write $\Gamma=A/G$. Then every $A$-conjugate of $D$ is a defect group of $b$ and hence $G$-conjugate to $D$. By the Frattini argument, $A=G\Norm_A(D)$. Thus inclusion induces an isomorphism $\Norm_A(D)/\Norm_G(D)\cong\Gamma$. Moreover, $b'$ is $\Norm_A(D)$-invariant. The \emph{block extensions} $U=kAb$ and $V=k\Norm_A(D)b'$ are $\Gamma$-graded by the cosets of $G$ and of $\Norm_G(D)$, respectively, with identity components $U_1=kGb$ and $V_1=k\Norm_G(D)b'$.

Graded derived equivalences between $U$ and $V$, defined in Section~\ref{sec:graded} following Marcus~\cite[Definition~4.6]{Marcus1998}, are induced by bounded complexes of $\Gamma$-graded $(U,V)$-bimodules. By Lemma~\ref{lem:centralisers}, each complex $X$ inducing such an equivalence yields a $\Gamma$-graded algebra isomorphism $\phi_X$ from $\Cent_U(U_1)$ to $\Cent_V(V_1)$. Write $\overline{\phi}_X$ for the induced isomorphism on the quotients by the graded Jacobson radicals as defined before Lemma~\ref{lem:radical}. By Lemma~\ref{lem:blocks}, the Brauer map $\Br_D$ also induces an isomorphism $\overline{\Br}_D$ between these quotients. This is a form of Dade's isomorphism of Clifford extensions~\cite[Theorem~10.20]{Dade1973}. Following Marcus and Minu\c{t}\u{a}~\cite[Definition~5.5]{MarcusMinuta2021}, Definition~\ref{def:compatible} calls the equivalence compatible with the Brauer map if $\overline{\phi}_X=\overline{\Br}_D$.

Consider the following condition on a block $b$ of $kG$ with abelian defect group $D$.
\begin{equation}\label{eq:condition}
\parbox{0.86\linewidth}{For every finite group $A$ containing $G$ as a normal subgroup of index prime to $p$ such that $b$ is $A$-invariant, there is an $A/G$-graded derived equivalence between $kAb$ and $k\Norm_A(D)b'$ compatible with the Brauer map.}
\end{equation}
Lemma~\ref{lem:red-iso}\textup{(ii)} shows that condition~\eqref{eq:condition} does not depend on the choice of $D$. Let $H$ be a finite group whose centre has order prime to $p$. For a linear character $\lambda\colon\Zent(H)\to k^\times$, let $e_\lambda$ be the primitive idempotent of $k\Zent(H)$ with $ze_\lambda=\lambda(z)e_\lambda$ for all $z\in\Zent(H)$. Each block $c$ of $kH$ satisfies $ce_\lambda=c$ for exactly one such $\lambda$.

\begin{theorem}\label{thm:reduction}
The following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Condition~\eqref{eq:condition} holds for all blocks with abelian defect groups if and only if every finite quasisimple group $H$ with $\Zent(H)$ cyclic of order prime to $p$ has the following property. Every block $c$ of $kH$ with abelian defect group $Q\not\le\Zent(H)$ and $ce_\lambda=c$ for a faithful linear character $\lambda$ of $\Zent(H)$ satisfies~\eqref{eq:condition}.
\item Let $G$ be a finite group and let $b$ be a block of $kG$ with abelian defect group $D$ such that condition~\eqref{eq:condition} fails for $b$. Suppose that $G$ and $b$ are chosen to minimise $(|G:\Zent(G)|,|G|)$ lexicographically. Then $G$ is quasisimple with $D\not\le\Zent(G)$, the centre $\Zent(G)$ is cyclic of order prime to $p$, and $be_\lambda=b$ for a faithful linear character $\lambda$ of $\Zent(G)$.
\end{enumerate}
\end{theorem}

Taking $A=G$ in condition~\eqref{eq:condition} gives the following consequence of Theorem~\ref{thm:reduction}\textup{(i)}.

\begin{corollary}\label{cor:broue}
Let $G$ be a finite group and let $b$ be a block of $kG$ with abelian defect group $D$ and Brauer correspondent $b'$. Suppose that every finite quasisimple group $H$ with $\Zent(H)$ cyclic of order prime to $p$ has the following property. Every block $c$ of $kH$ with abelian defect group $Q\not\le\Zent(H)$ and $ce_\lambda=c$ for a faithful linear character $\lambda$ of $\Zent(H)$ satisfies~\eqref{eq:condition}. Then $kGb$ and $k\Norm_G(D)b'$ are derived equivalent.
\end{corollary}
\par For $p=2$, Tang~\cite[Theorem~1.1 and Corollary~8.3]{Tang} proved Brou\'e's conjecture over a splitting system and over every algebraically closed field of characteristic~$2$. For an independent proof over $k$, let $H$ and $c$ be as in Corollary~\ref{cor:broue}. The block idempotents over $k$ already lie in $\overline{\mathbb{F}}_2H$, and the Brauer maps commute with extension of scalars. Hence $c$, viewed as a block over $\overline{\mathbb{F}}_2$, has the same defect groups. It satisfies condition~\textup{(1.1)} of the companion preprint by~\cite[Theorem~38.1]{KLBDM}. By~\cite[Proposition~6.6]{KLBDM} the resulting normalised splendid Rickard complexes give graded derived equivalences compatible with the Brauer map, also after extension of scalars to $k$. Thus $c$ satisfies~\eqref{eq:condition}, and Corollary~\ref{cor:broue} applies.\par
For a block $b$ of $kG$, let $\Aut(G)_b$ be the stabiliser of $b$ in $\Aut(G)$.

\begin{theorem}\label{thm:split}
Let $G$ be a finite group and let $b$ be a block of $kG$ with abelian defect group $D$ and Brauer correspondent $b'$. Then condition~\eqref{eq:condition} holds for $b$ if and only if, for one representative $P$ of each conjugacy class of maximal $p'$-subgroups of $\Aut(G)_b$, there is a $P$-graded derived equivalence between $k(G\rtimes P)b$ and $k\Norm_{G\rtimes P}(D)b'$ compatible with the Brauer map.
\end{theorem}

Fong and Harris~\cite[Theorem~7H]{FongHarris1993} proved Brou\'e's conjecture on isotypies for principal $2$-blocks with abelian defect groups. Using the classification of finite simple groups, they also showed in~\cite[Theorem~5E, Proposition~5G and Corollary~7G]{FongHarris1993} that this conjecture holds for the principal block of a group $G$ with abelian Sylow $p$-subgroups under two conditions. For each component $H$ of $G/\Osub_{p'}(G)$, let $Q$ be a Sylow $p$-subgroup of $H$. There must be an isotypy between the principal blocks of $H$ and $\Norm_H(Q)$ compatible with extensions by Hall $p'$-subgroups of $\Out(H)$. The principal blocks of $G/\Osub_{p'}(G)$ and of the normaliser of one of its Sylow $p$-subgroups must also correspond under the perfect isometry induced by these isotypies. Marcus~\cite[Theorem~5.1 and (5.2)]{Marcus1996} gave conditions for lifting derived equivalences and splendid Rickard equivalences over a complete discrete valuation ring from the components to extensions of index prime to $p$, wreath products and subgroups of direct products. Craven and Rouquier~\cite[Theorem~4.35]{CravenRouquier2013} generalised Marcus's reduction.

\begin{remark}\label{rem:literature}
Marcus and Minu\c{t}\u{a}~\cite[Theorem~5.8]{MarcusMinuta2021} state that their construction of graded derived equivalences for wreath products with symmetric groups preserves compatibility with the Brauer map. A block of defect zero gives a counterexample. In their notation, $\mathcal{O}$ is a complete discrete valuation ring with residue field $k$ and $Q$ is a defect group of their block of $\mathcal{O}N$, where $N$ is a normal subgroup of a finite group $G$. Their proof uses $\Cent_{G\wr\mathfrak{S}_n}(Q^n)=\Cent_G(Q)^n$, with $\mathfrak{S}_n$ the symmetric group of degree $n$. The equality holds for $Q\ne1$, since an element whose permutation moves a factor then moves some element of $Q^n$. For $Q=1$ and $n>1$ the centraliser contains $\mathfrak{S}_n$. The proof of Proposition~\ref{prop:products} uses the equality only for blocks of positive defect.

Let $p$ be odd and take $G=N=1$ and $n=2$. Write $\mathfrak{S}_2=\langle\tau\rangle$. The shift $\mathcal{O}[1]$ of the regular bimodule and $\Br_1$ both induce the identity on $\mathcal{O}/J(\mathcal{O})=k$, where $J(\mathcal{O})$ is the Jacobson radical of $\mathcal{O}$. Let $u$ generate over $\mathcal{O}$ the identity component $\mathcal{O}[1]^{\otimes2}$ of $\mathcal{O}[1]\wr\mathfrak{S}_2=\mathcal{O}[1]^{\otimes2}\otimes_{\mathcal{O}}\mathcal{O}\mathfrak{S}_2$. In~\cite[3.6]{MarcusMinuta2021}, symmetric groups act on tensor powers of complexes as in~\cite[\S 4.1]{Benson1998}. For $x$ and $y$ of cohomological degrees $i$ and $j$, an adjacent transposition sends $x\otimes y$ to $(-1)^{ij}y\otimes x$. As both factors of $\mathcal{O}[1]^{\otimes2}$ have odd degree, $\tau u=-u\tau$. The centraliser of $\mathcal{O}$ in $\mathcal{O}\mathfrak{S}_2$ is $\mathcal{O}\mathfrak{S}_2$ and its graded Jacobson radical is $J(\mathcal{O})\mathfrak{S}_2$. Hence the induced isomorphism on $k\mathfrak{S}_2$ sends $\tau$ to $-\tau$, whereas $\Br_1$ induces the identity.
\end{remark}

The proof of Theorem~\ref{thm:reduction} involves central extensions by cyclic groups of order prime to $p$. It uses the classification of finite simple groups through Schreier's conjecture, which states that the outer automorphism group of every finite simple group is solvable. This conjecture holds by~\cite[Theorem~7.1.1(a)]{GorensteinLyonsSolomon1998}.

Section~\ref{sec:split} contains the proof of Theorem~\ref{thm:split}. Section~\ref{sec:tensor} shows that a finite-dimensional commutative local $k$-algebra on which the grading group acts can be cancelled from graded derived equivalences between crossed products as defined at the beginning of Section~\ref{sec:graded}. The proof adapts Keller's construction~\cite[\S 8.3.1]{Keller1998} of bimodule complexes from tilting complexes, as Marcus~\cite[proof of Theorem~2.4]{Marcus2003} did for algebras graded by a finite group. Section~\ref{sec:central} uses cancellation and Puig's theorem on the hyperfocal subalgebra~\cite[Theorem~1.8]{Puig2000} to study quotients by central $p$-subgroups. Section~\ref{sec:power} concerns normal subgroups of index a power of $p$. Let $R$ be a normal subgroup of $A$ contained in $G$. If $b$ covers an $A$-invariant block of $kR$ of defect zero, then Section~\ref{sec:zero} constructs a central extension of $A/R$.

Section~\ref{sec:reduction} proves Theorem~\ref{thm:reduction}\textup{(ii)}, from which part~\textup{(i)} and Corollary~\ref{cor:broue} follow. Let $G$ and $b$ be as in part~\textup{(ii)} and choose $A$ for which no equivalence as in~\eqref{eq:condition} exists. Analysis of the normal subgroups of $A$ contained in $G$ shows that $\Osub_p(G)=1$, that $\Osub_{p'}(G)=\Zent(G)$ and that every component of $G$ is normal in $G$ and intersects $D$ nontrivially. Schreier's conjecture and Proposition~\ref{prop:power} then imply that $G$ is the product of $\Zent(G)$ and its components. By Proposition~\ref{prop:products} and minimality, $G$ is quasisimple. Finally, let $\lambda$ be the linear character of $\Zent(G)$ with $be_\lambda=b$. Lemma~\ref{lem:kernel} applied to $\ker\lambda$ and minimality imply that $\lambda$ is faithful.

\section{Graded derived equivalences of blocks}\label{sec:graded}

Algebras are finite-dimensional over $k$.
Unless otherwise stated, modules are finite-dimensional right modules
and tensor products are over $k$. Let $U$ and $V$ be \emph{crossed products} graded by
a finite group $\Gamma$, that is, $\Gamma$-graded algebras in which
each homogeneous component contains a unit of the algebra.
For $T\le\Gamma$, write $U_T=\bigoplus_{g\in T}U_g$ and use
corresponding notation for $V$, graded modules and complexes.

The conventions for graded bimodules and graded derived equivalences follow
Marcus~\cite[\S 2 and Definition~4.6]{Marcus1998}.
Morphisms of graded modules and bimodules, including the differentials
of complexes, preserve degrees. For a complex $X$ of graded
$(U,V)$-bimodules, $U_gX_hV_{h'}\subseteq X_{ghh'}$ for $g,h,h'\in\Gamma$.
Grade a tensor product by multiplying the degrees of the
homogeneous factors in order. A bounded complex $X$ of graded
$(U,V)$-bimodules and a bounded complex $Y$ of graded $(V,U)$-bimodules
induce inverse \emph{graded derived equivalences} if
\begin{equation}\label{eq:inverse}
 X\Ltensor_V Y\cong U,\qquad Y\Ltensor_U X\cong V
\end{equation}
in the unbounded derived categories of all graded bimodules.

\begin{lemma}\label{lem:projective}
Let $U$ and $V$ be crossed products graded by a finite group $\Gamma$
and let $X$ and $Y$ be complexes of graded $(U,V)$- and
$(V,U)$-bimodules, respectively, with terms of arbitrary dimension
and with bounded finite-dimensional cohomology.
Suppose that~\eqref{eq:inverse} holds. Then $X$ and $Y$ are isomorphic
in the derived categories of all graded bimodules
to bounded complexes whose terms are finitely generated and projective
as graded left and as graded right modules.
\end{lemma}

\begin{proof}
Rickard~\cite[proof of Corollary~5.5]{Rickard1991} truncated a projective
bimodule resolution for self-injective algebras.
Following Rickard~\cite[Lemma~9.2.6]{Rickard1998}, Marcus~\cite[1.4]{Marcus2001} stated that for symmetric algebras as in~\cite[1.1]{Marcus2001}, a graded
derived equivalence can be induced by a complex whose terms are
projective as left and as right modules.
Rouquier and Zimmermann~\cite[Lemma~2.2]{RouquierZimmermann2003}
used Rickard's truncation for bounded complexes of ungraded bimodules
whose restrictions to both algebras are \emph{perfect}, that is, quasi-isomorphic to bounded complexes of finitely generated projective modules.
For unbounded complexes of graded bimodules, it follows
from~\eqref{eq:inverse} that the terms of the bounded complexes constructed below
are projective as left and as right modules.

For a graded $(U,V)$-bimodule $M$, evaluation at $1\otimes 1$
gives a bijection from the morphisms of graded bimodules $U\otimes_k V\to M$
to $M_1$. Hence $U\otimes_k V$ is projective since taking the identity
component is exact. The component $M_1$ generates $M$ because
every $U_g$ contains a unit. Each finite-dimensional graded
$(U,V)$-bimodule is therefore a quotient of a finite direct sum of copies of $U\otimes_k V$.
Repeating this for the kernels gives a bounded above resolution.
By truncation, $X$ and $Y$ are
obtained from their cohomology modules by finitely many shifts and
cones. Every morphism in the derived category from a bounded above
complex of projective graded bimodules is represented by a chain map.
Taking cones of such maps therefore gives resolutions of this form
for $X$ and $Y$. These resolutions compute the derived tensor
products in~\eqref{eq:inverse}.

By~\eqref{eq:inverse}, the derived tensor functors are inverse
equivalences between the bounded above derived categories of all
right $U$-modules and all right $V$-modules.
For a right $V$-module $M$ of any dimension, the space of morphisms $X\to M[j]$
in the derived category of all right $V$-modules is isomorphic to $H^j(M\Ltensor_V Y)$.
This group vanishes for $j$ greater than the highest cohomological
degree of $Y$ with nonzero cohomology, since one may truncate $Y$ above
this degree and resolve $M$ in nonpositive degrees.
Choose $i$ with $H^j(X)=0$ for $j\le i$.
In the resolution of $X$, the terms in degrees at most $i$ resolve
the cokernel of the differential into degree~$i$ as a right $V$-module.
Since the resolution is a bounded above complex of free right
$V$-modules, chain maps to $M[1-i]$ modulo
homotopy compute both the space of morphisms for $j=1-i$ and the first
extension group of this cokernel by $M$.
For sufficiently negative $i$ this group vanishes for all $M$.
Hence the cokernel is projective as a right $V$-module.
For left modules the inverse functor is $Y\Ltensor_U-$.
Interchanging $X$ and $Y$ shows that the corresponding cokernel for $Y$ is projective as a left $V$-module and as a right $U$-module.

Truncating at these cokernels preserves the isomorphism classes in the
derived categories of graded bimodules. On either side the surjection
from the free module in cohomological degree~$i$ onto the cokernel splits. Projecting the image
of each homogeneous element under a splitting to the component of
the same degree gives a splitting that preserves degrees.
\end{proof}

When $X$ and $Y$ induce inverse graded derived equivalences, take
the representatives of Lemma~\ref{lem:projective}. Their
ordinary tensor products compute the derived tensor products
in~\eqref{eq:inverse} and have cohomology only in degree~$0$.
Truncation gives the same isomorphisms in the bounded derived
categories of finite-dimensional graded bimodules.
The functor induced by $X$ is $-\Ltensor_U X$ from
$\Db(\mathrm{mod}\text{-}U)$ to $\Db(\mathrm{mod}\text{-}V)$.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:restriction}
Let $U$ and $V$ be crossed products graded by a finite group $\Gamma$,
let $X$ be a bounded complex of graded $(U,V)$-bimodules and let
$T\le\Gamma$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Multiplication induces isomorphisms
\[
 U_g\otimes_{U_1}X_1\cong X_g\cong X_1\otimes_{V_1}V_g
 \qquad(g\in\Gamma).
\]
\item For every bounded complex $Z$ of graded left $V$-modules,
the natural map $X_T\otimes_{V_T}Z_T\to(X\otimes_V Z)_T$ is an
isomorphism.
\item If $X$ and a bounded complex $Y$ of graded $(V,U)$-bimodules
induce inverse graded derived equivalences
between $U$ and $V$, then $X_T$ and $Y_T$ induce inverse graded
derived equivalences between $U_T$ and $V_T$.
\end{enumerate}
\end{lemma}

\begin{proof}
Under the hypothesis of \textup{(iii)}, Marcus~\cite[Corollary~4.9(a)]{Marcus1998} showed that $U_T$ and $V_T$ are graded derived equivalent and that $X_T$ and $Y_T$ induce inverse equivalences
between the bounded derived categories of all left $U_T$-modules and all left $V_T$-modules. A direct argument also gives
the map on tensor products.
The multiplication maps are isomorphisms since $U_g$ and $V_g$
contain units. Summing over $T$ gives
$U_T\otimes_{U_1}X_1\cong X_T\cong X_1\otimes_{V_1}V_T$.
Under the second isomorphism and $X\cong X_1\otimes_{V_1}V$,
the map in \textup{(ii)} becomes the identity
on $X_1\otimes_{V_1}Z_T$.

To prove \textup{(iii)}, it suffices to use the representatives of
Lemma~\ref{lem:projective}, since taking components in $T$
preserves quasi-isomorphisms.
Both algebras are free on both sides over their identity components.
Since $X_1$ is a direct summand of $X$ as a complex of
$(U_1,V_1)$-bimodules, its terms are projective as left and as right modules.
The isomorphisms $U_T\otimes_{U_1}X_1\cong X_T\cong X_1\otimes_{V_1}V_T$ show that the terms of $X_T$
have the same property, and likewise for $Y_T$.
Part~\textup{(ii)} and~\eqref{eq:inverse} give
$X_T\otimes_{V_T}Y_T\cong U_T$ and $Y_T\otimes_{U_T}X_T\cong V_T$
in the derived categories of graded bimodules.
\end{proof}

For an element $y$ acting on a complex, write $\ell_y$ and $r_y$
for left and right multiplication by $y$, respectively.
Rickard~\cite[Proposition~9.2]{Rickard1989} proved that derived
equivalent rings have isomorphic centres.
If $X$ induces a graded derived equivalence between $U$ and $V$,
then the maps $z\mapsto\ell_z$ and $w\mapsto r_w$ are isomorphisms
from $\Zent(U)$ and $\Zent(V)$, respectively, onto the endomorphism
algebra of $X$ in the derived category of $(U,V)$-bimodules.
Indeed, tensoring on the right or on the left with $X$ induces
equivalences of derived categories of bimodules taking $U$ or $V$
to $X$. The \emph{isomorphism of centres induced by $X$} sends $z$
to the unique $w$ such that $\ell_z=r_w$.
For a composite of two such equivalences the induced isomorphism
is the composite of the isomorphisms of centres, since the two
actions of a central element agree on a tensor product over its
algebra. In particular, inverse equivalences induce inverse
isomorphisms of centres by~\eqref{eq:inverse}.

Write $\mathcal{C}(U)=\Cent_U(U_1)$ with the grading induced by $U$.
For $g\in\Gamma$, conjugation by a unit of $U_g$ defines the action
of $g$ on $\mathcal{C}(U)$. Two such units differ by a unit of $U_1$,
which commutes with $\mathcal{C}(U)$.

\begin{lemma}\label{lem:centralisers}
Let $X$ induce a graded derived equivalence between crossed products
$U$ and $V$ graded by a finite group $\Gamma$.
Then there is a $\Gamma$-equivariant graded algebra isomorphism
$\phi_X\colon\mathcal{C}(U)\to\mathcal{C}(V)$ characterised by
$\ell_y=r_{\phi_X(y)}$ as morphisms $X_1\to X_g$ in the derived
category of $(U_1,V_1)$-bimodules for $g\in\Gamma$ and
$y\in\mathcal{C}(U)_g$. Moreover, for every $T\le\Gamma$,
the restriction of $\phi_X$ to $\mathcal{C}(U_T)$ is $\phi_{X_T}$
and its restriction to $\Zent(U_T)$ is the isomorphism of centres
induced by $X_T$.
\end{lemma}

\begin{proof}
Marcus~\cite[Corollary~4.9(d)]{Marcus1998} obtained a $\Gamma$-equivariant graded algebra isomorphism between the centralisers. The construction of $\phi_X$ by evaluation at the identity also determines its restriction to the centres.
Let $Y$ induce the inverse equivalence.
Evaluation at $1$ induces an isomorphism from the space of morphisms
$U_1\to U_g$ in the derived category of $(U_1,U_1)$-bimodules onto
$\mathcal{C}(U)_g$. By Lemma~\ref{lem:restriction}\textup{(iii)}, tensoring on the
right with $X_1$ is an equivalence with inverse induced by $Y_1$.
Under $U_g\otimes_{U_1}X_1\cong X_g$, left multiplication therefore
induces a bijection from $\mathcal{C}(U)_g$ to the space of morphisms
$X_1\to X_g$ in the derived category of $(U_1,V_1)$-bimodules.
Tensoring $(V_1,V_1)$-bimodules on the left with $X_1$ gives the
bijection from $\mathcal{C}(V)_g$ by right multiplication.
This defines $\phi_X$.

For homogeneous $y,y'\in\mathcal{C}(U)$ the following identities hold on $X_1$
\[
 \ell_{yy'}=\ell_y r_{\phi_X(y')}=r_{\phi_X(y')}\ell_y
            =r_{\phi_X(y)\phi_X(y')},
\]
since the actions commute on $X$. Let $u\in U_h$ and $v\in V_h$ be units.
Twisting the actions of $U_1$ and $V_1$ by conjugation by $u$ and
$v$, respectively, is an exact autoequivalence. For each $g\in\Gamma$,
the map $x\mapsto uxv^{-1}$ is a bimodule isomorphism from $X_g$
onto $X_{hgh^{-1}}$ with these twisted actions on the target.
It carries $\ell_y=r_{\phi_X(y)}$ to
$\ell_{uyu^{-1}}=r_{v\phi_X(y)v^{-1}}$.
This proves the $\Gamma$-equivariance of $\phi_X$.

By Lemma~\ref{lem:restriction}\textup{(iii)}, $X_T$ induces a graded derived
equivalence between $U_T$ and $V_T$. For $g\in T$, the equalities
defining $\phi_{X_T}$ and $\phi_X$ coincide. Hence $\phi_{X_T}$ is
the restriction of $\phi_X$ to $\mathcal{C}(U_T)=\mathcal{C}(U)_T$.
Let $z\in\Zent(U_T)$ correspond to $w\in\Zent(V_T)$ under the
isomorphism of centres induced by $X_T$. By definition,
$\ell_z=r_w$ on $X_T$ in the derived category of $(U_T,V_T)$-bimodules.
Write $z_g$ and $w_g$ for the components of $z$ and $w$ of degree~$g$.
After restriction to $(U_1,V_1)$-bimodules, compose with the
inclusion of $X_1$ and the projection to $X_g$. This gives
$\ell_{z_g}=r_{w_g}$ and hence $\phi_X(z_g)=w_g$ for every $g\in T$.
It follows that $\phi_X(z)=w$.
\end{proof}

\begin{lemma}\label{lem:twist-compose}
Let $X$ induce a graded derived equivalence between crossed products
$U$ and $V$ graded by a finite group $\Gamma$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $\alpha\colon U'\to U$ and $\beta\colon V'\to V$ be
graded algebra isomorphisms and let ${}_\alpha X_\beta$ denote
$X$ with the actions through $\alpha$ and $\beta$. Then
${}_\alpha X_\beta$ induces a graded
derived equivalence between $U'$ and $V'$, and the maps of
Lemma~\ref{lem:centralisers} satisfy $\phi_{{}_\alpha X_\beta}=\beta^{-1}\circ\phi_X\circ\alpha$.
\item Let $W$ be a crossed product graded by $\Gamma$ and let $M$ induce
a graded derived equivalence between $V$ and $W$. Then $X\Ltensor_VM$
induces a graded derived equivalence between $U$ and $W$, and
$\phi_{X\Ltensor_VM}=\phi_M\circ\phi_X$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $Y$ be an inverse of $X$ as in~\eqref{eq:inverse}.
In \textup{(ii)}, fix also an inverse $M'$ of $M$. By the characterisation
in Lemma~\ref{lem:centralisers}, $\phi_X$ depends only on the
isomorphism class of $X$ in the derived category of graded bimodules.
Take the representatives of Lemma~\ref{lem:projective} for these complexes.

As $\alpha$ and $\beta$ are graded algebra isomorphisms,
${}_\beta Y_\alpha$ is an inverse of ${}_\alpha X_\beta$. Let
$g\in\Gamma$ and $u\in\mathcal{C}(U')_g$. Left multiplication by $u$
on ${}_\alpha X_\beta$ is left multiplication by $\alpha(u)$ on $X$.
By Lemma~\ref{lem:centralisers}, this agrees on $X_1$ in the
derived category with right multiplication by $\phi_X(\alpha(u))$,
which is the action of $\beta^{-1}(\phi_X(\alpha(u)))$ on
${}_\alpha X_\beta$. This proves~\textup{(i)}.

By associativity and~\eqref{eq:inverse}, $M'\otimes_VY$ is an
inverse of $X\otimes_VM$, which represents $X\Ltensor_VM$. Let $g\in\Gamma$. By
Lemma~\ref{lem:restriction}\textup{(i)}, $X\cong X_1\otimes_{V_1}V$
and $M\cong V\otimes_{V_1}M_1$. Hence the natural maps
\[
 X_g\otimes_{V_1}M_1\longrightarrow (X\otimes_VM)_g
 \longleftarrow X_1\otimes_{V_1}M_g
\]
are isomorphisms. The terms of $X_1$ and $M_1$ are projective over
$V_1$ since $V$ is free on both sides over $V_1$ and the identity
components are direct summands over $V_1$. For $y\in\mathcal{C}(U)_g$
these isomorphisms give
\[
 \ell_y\otimes 1=r_{\phi_X(y)}\otimes 1
 =1\otimes\ell_{\phi_X(y)}=1\otimes r_{\phi_M(\phi_X(y))}
\]
as morphisms from $X_1\otimes_{V_1}M_1$ to $(X\otimes_VM)_g$ in the
derived category of $(U_1,W_1)$-bimodules. The middle equality holds in the
tensor product over $V$. The first and last equalities follow
from Lemma~\ref{lem:centralisers} by tensoring with $M_1$ on
the right and with $X_1$ on the left, respectively. Thus
$\phi_{X\otimes_VM}=\phi_M\circ\phi_X$, which proves~\textup{(ii)}.
\end{proof}

Write $J(\cdot)$ for the Jacobson radical of an algebra and
$J_{\mathrm{gr}}(\cdot)$ for the \emph{graded Jacobson radical} of a graded
algebra, the intersection of its maximal graded left ideals.
Following Marcus and Minu\c{t}\u{a}~\cite[5.3]{MarcusMinuta2021},
write
$\overline{\mathcal{C}}(U)=\mathcal{C}(U)/J_{\mathrm{gr}}(\mathcal{C}(U))$.
A graded algebra isomorphism $\phi_X$ as in Lemma~\ref{lem:centralisers}
induces an isomorphism
$\overline{\phi}_X\colon\overline{\mathcal{C}}(U)\to\overline{\mathcal{C}}(V)$.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:radical}
Let $U$ be a crossed product graded by a finite group $\Gamma$.
Suppose that $\Zent(U_1)$ is local. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The graded Jacobson radical of $\mathcal{C}(U)$ is nilpotent,
and a homogeneous element of $\mathcal{C}(U)$ lies in it if and only if
it is not a unit. Moreover, for $g\in\Gamma$ the dimension of
$\overline{\mathcal{C}}(U)_g$ is $1$ if $\mathcal{C}(U)_g$ contains
a unit and $0$ otherwise.
\item For $T\le\Gamma$,
$J_{\mathrm{gr}}(\mathcal{C}(U_T))=J_{\mathrm{gr}}(\mathcal{C}(U))_T$
and $\overline{\mathcal{C}}(U_T)=\overline{\mathcal{C}}(U)_T$.
\item Two units of $\mathcal{C}(U)$ of the same degree and of orders
prime to $p$ are equal if their images in $\overline{\mathcal{C}}(U)$ agree.
\end{enumerate}
\end{lemma}

\begin{proof}
For block extensions over a valuation ring whose fraction field is
algebraically closed,
Dade~\cite[Lemma~3.3]{Dade1973} proved that the homogeneous elements
of the centraliser that are not units span a two-sided ideal contained
in its Jacobson radical.
For the crossed product $U$, an elementary argument proves \textup{(i)}.
If $u\in\mathcal{C}(U)_g$ is a unit, then
$\mathcal{C}(U)_g=\Zent(U_1)u$ and the nonunits form $J(\Zent(U_1))u$.
In the other components all elements are nonunits.
The sum of these subspaces is an ideal since any factor of an invertible
product in a finite-dimensional algebra is invertible. This proper
graded ideal contains every proper graded left ideal and hence equals
$J_{\mathrm{gr}}(\mathcal{C}(U))$. Since the residue field of
$\Zent(U_1)$ is $k$, the dimensions in \textup{(i)} follow.

Choose $m>0$ such that $J(\Zent(U_1))^m=0$. In a product of
$m|\Gamma|$ homogeneous elements that are not units, let $g_i$ be the degree of the
$i$th factor. Some element of $\Gamma$ occurs at least $m+1$ times
in the list $1,g_1,g_1g_2,\ldots,g_1\cdots g_{m|\Gamma|}$.
The $m$ intervening products are nonunits in $\Zent(U_1)$ and
lie in $J(\Zent(U_1))$. Their product vanishes, which proves
nilpotence and completes the proof of \textup{(i)}.

The inverse of a homogeneous unit of degree~$g$ has degree~$g^{-1}$.
Thus a homogeneous element of $\mathcal{C}(U_T)=\mathcal{C}(U)_T$
is a unit there if and only if it is a unit of $\mathcal{C}(U)$.
By~\textup{(i)}, this proves \textup{(ii)}.
Finally, the ratio of the units in \textup{(iii)} lies in
$1+J(\Zent(U_1))$ and commutes with both units. Hence the units commute
and the order of their ratio divides the least common multiple of their
orders, which is prime to $p$. As $J(\Zent(U_1))$ is nilpotent,
the order of the ratio is also a power of $p$. Thus the ratio is $1$.
\end{proof}

\begin{lemma}\label{lem:units}
Let $G$ be a normal subgroup of a finite group $A$ with $|A:G|$ prime
to $p$, let $b$ be an $A$-invariant block of $kG$, let $L$ be the
set of elements of $A$ that act on $kGb$ by inner automorphisms
and let $g\in A/G$ have order $n$. Then the following hold for
the grading of $kAb$ by the cosets of $G$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The set $L$ is a normal subgroup of $A$ containing $G$, and
$\mathcal{C}(kAb)_g$ contains a unit of $kAb$ if and only if
$g\in L/G$.
\item If $g\in L/G$, then $\mathcal{C}(kAb)_g$ contains a unit $w$ of
$kAb$ with $w^n=b$. Moreover, for every unit $y$ of $kAb$ that lies
in $\mathcal{C}(kAb)_g$, the image of $y$ spans
$\overline{\mathcal{C}}(kAb)_g$.
\item If $g\notin L/G$, then $\overline{\mathcal{C}}(kAb)_g=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Conjugation induces a homomorphism from $A$ to the outer automorphism
group of $kGb$ with kernel $L$. Each $h\in G$ acts on $kGb$ as
conjugation by the unit $hb$. Thus $L$ is a normal subgroup of $A$
containing $G$. Since $b$ is $A$-invariant, for every $x\in A$ the
element $xb$ is a unit of $kAb$ of degree $xG$ with inverse $x^{-1}b$.
Hence $kAb$ is a crossed product. Let $x\in A$ have image $g$.
As $\mathcal{C}(kAb)=(kAb)^G$,
$\mathcal{C}(kAb)_g=(kGb\,x)^G$.
By~\cite[Lemma~6.8.15(ii)]{Linckelmann2018} applied to
$G\trianglelefteq A$ and $b$ over $k$, this component contains a
unit of $(kAb)^G$ if and only if $x\in L$. The inverse of a unit of
$kAb$ fixed by $G$ is fixed by $G$. This proves~\textup{(i)}.

Let $Z=\Zent(kGb)$. Since $b$ is a block, $Z$ is local with residue
field $k$. Thus $Z^\times=k^\times(b+J(Z))$. Choose $m$ such that
$J(Z)^{p^m}=0$. Then $(b+z)^{p^m}=b+z^{p^m}=b$ for $z\in J(Z)$.
Since $n$ divides $|A:G|$, it is prime to $p$. Hence raising to the
$n$th power is an automorphism of the abelian group $b+J(Z)$.
As $k$ is algebraically closed, every unit of $Z$ has an $n$th root
in $Z^\times$.

Suppose that $g\in L/G$. By~\textup{(i)} there is a unit $y$ of $kAb$
in $\mathcal{C}(kAb)_g$. Then $y^n$ and $y^{-n}$ lie in
$\mathcal{C}(kAb)_1=Z$. Choose $s\in Z^\times$ such that $s^n=y^n$.
Since $y$ centralises $kGb$, it commutes with $s$. Thus $w=s^{-1}y$
is a unit in $\mathcal{C}(kAb)_g$ with $w^n=b$. As $Z$ is local, by
Lemma~\ref{lem:radical}\textup{(i)} the image of every unit of
$kAb$ that lies in $\mathcal{C}(kAb)_g$ is nonzero in
$\overline{\mathcal{C}}(kAb)_g$ and spans this space of dimension~$1$.
This proves~\textup{(ii)}. If $g\notin L/G$, then
$\overline{\mathcal{C}}(kAb)_g=0$ by~\textup{(i)} and
Lemma~\ref{lem:radical}\textup{(i)}. This proves~\textup{(iii)}.
\end{proof}

Let $G\trianglelefteq A$ with $|A:G|$ prime to $p$ and let $b$ be
an $A$-invariant block of $kG$ with defect group $D$.
In the definition and lemma that follow, let
$U=kAb$, $V=k\Norm_A(D)b'$ and $\Gamma=A/G$. The algebras $U$ and $V$
are crossed products graded by $\Gamma$, with $U_1=kGb$ and
$V_1=k\Norm_G(D)b'$.

The elements of $\mathcal{C}(U)$ are fixed by $G$ and their images
under $\Br_D$ are fixed by $\Norm_G(D)$. The equality $\Br_D(b)=b'$ therefore
gives a graded algebra homomorphism $\mathcal{C}(U)\to\mathcal{C}(V)$.
It is $\Gamma$-equivariant because each coset of $G$ in $A$ intersects
$\Norm_A(D)$ and $\Br_D$ commutes with conjugation by $\Norm_A(D)$.
The centres of $U_1$ and $V_1$ are local, as $b$ and $b'$ are blocks.
By Lemma~\ref{lem:radical}\textup{(i)}, the graded Jacobson radical
of each centraliser is nilpotent, and a homogeneous element lies in it
if and only if it is not a unit. Since $\Br_D$ preserves nilpotence and
invertibility, it maps $J_{\mathrm{gr}}(\mathcal{C}(U))$ into
$J_{\mathrm{gr}}(\mathcal{C}(V))$ and induces an injection
$\overline{\Br}_D\colon\overline{\mathcal{C}}(U)\to\overline{\mathcal{C}}(V)$.

Dade~\cite[Theorem~10.20]{Dade1973} proved the corresponding
isomorphism of Clifford extensions without a restriction on $|A:G|$.
Marcus and Minu\c{t}\u{a}~\cite[5.3]{MarcusMinuta2021} stated the
isomorphism in terms of the quotients of the centralisers.
Consider the following analogue of~\cite[Definition~5.5]{MarcusMinuta2021}
over $k$ for right modules.

\begin{definition}\label{def:compatible}
For $G$, $A$, $b$ and $D$ as fixed before this definition, a graded derived equivalence between $U$ and $V$ induced by $X$ is
\emph{compatible with the Brauer map} if
$\overline{\phi}_X=\overline{\Br}_D$.
\end{definition}

\begin{lemma}\label{lem:blocks}
Let $G$, $A$, $b$ and $D$ be as fixed before Definition~\ref{def:compatible}. Then the map $\overline{\Br}_D$ is a $\Gamma$-equivariant graded algebra
isomorphism. Moreover, for every complex $X$ inducing a graded derived
equivalence between $U$ and $V$, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The equivalence is compatible with the Brauer map.
\item For every $G\le H\le A$ and every block $e$ of $kH$ covering
$b$, the isomorphism of Lemma~\ref{lem:centralisers} satisfies $\phi_X(e)=\Br_D(e)$.
\item For every $G\le H\le A$ with $H/G$ cyclic and every block $e$
of $kH$ covering $b$, $\phi_X(e)=\Br_D(e)$.
\end{enumerate}
Consequently, if the equivalence induced by $X$ is compatible with
the Brauer map, then so is the equivalence induced by $X_T$ for
every $T\le\Gamma$.
\end{lemma}

\begin{proof}
To prove the surjectivity of $\overline{\Br}_D$ without using Clifford extensions,
count the blocks of $kH$ covering $b$ for certain subgroups $H$ in \textup{(iii)}.
Let $G\le H\le A$. By~\cite[Theorem~6.8.9(i)]{Linckelmann2018},
each block of $kH$ covering $b$ has a defect group $D_1$ with
$D_1\cap G=D$. Since $|H:G|$ is prime to $p$, $D_1\le G$
and hence $D_1=D$. As $H=G\Norm_H(D)$ by the Frattini argument, the index of $\Norm_G(D)$
in $\Norm_H(D)$ is prime to $p$.
By~\cite[Theorem~6.8.9(i)]{Linckelmann2018} applied to
$\Norm_G(D)\trianglelefteq\Norm_H(D)$, each block of $k\Norm_H(D)$
covering $b'$ therefore also has defect group $D$.
For a block $e$ of $kH$ with defect group $D$, the product $eb$ is
either $e$ or $0$ and $\Br_D(eb)=\Br_D(e)b'$.
By Brauer's first main theorem~\cite[Theorem~6.7.6(i),(ii)]{Linckelmann2018}, $e\mapsto\Br_D(e)$ therefore induces
a bijection between the blocks covering $b$ and those covering $b'$.

Let $g\in\Gamma$ have order $n$ and let $T=\langle g\rangle$.
For surjectivity in degree $g$, it suffices to consider the case where
$\overline{\mathcal{C}}(V)_g\ne0$. By Lemma~\ref{lem:units}
applied to $\Norm_G(D)\trianglelefteq\Norm_A(D)$ and $b'$, there is
a unit $v$ in $\mathcal{C}(V)_g$ with $v^n=b'$.

The map $x\otimes g^i\mapsto xv^i$ induces an isomorphism
$V_1\otimes kT\cong V_T$, since $V_{g^i}=V_1v^i$.
As $kT$ is a product of $n$ copies of $k$, the blocks of $V_T$ are
\[
 f_\zeta(v)=\frac{1}{n}\sum_{i=0}^{n-1}\zeta^{-i}v^i
 \qquad\text{for $\zeta\in k$ with $\zeta^n=1$}.
\]
For the inverse image $H$ of $T$ in $A$, the bijection of covering
blocks shows that $U_T=kHb$ also has $n$ blocks.
Their images in $\overline{\mathcal{C}}(U)_T$ are orthogonal nonzero
idempotents by nilpotence of the graded Jacobson radical and hence
are linearly independent. By Lemma~\ref{lem:radical}\textup{(i)},
each of the $n$ components has dimension at most~$1$.
Consequently all have dimension~$1$. Since $\overline{\Br}_D$ is
injective and both $\overline{\mathcal{C}}(U)_g$ and
$\overline{\mathcal{C}}(V)_g$ have dimension~$1$, the map is
surjective in degree~$g$.

Assume \textup{(i)} and let $e$ be a block of $kH$ covering $b$,
where $G\le H\le A$. Then $e=eb$ lies in $\Zent(U_{H/G})$.
By Lemma~\ref{lem:centralisers}, $\phi_X(e)$ is the image of $e$
under the isomorphism of centres induced by $X_{H/G}$.
Both $\phi_X(e)$ and $\Br_D(e)$ are central idempotents of $V_{H/G}$
and by~\textup{(i)} they agree modulo the graded Jacobson radical
of $\mathcal{C}(V)$. The products $\phi_X(e)(1-\Br_D(e))$ and
$\Br_D(e)(1-\phi_X(e))$ are idempotents in this nilpotent ideal
and therefore vanish. Thus $\phi_X(e)=\Br_D(e)$,
which proves \textup{(ii)} and in particular \textup{(iii)}.

Conversely, assume \textup{(iii)}. Let $g\in\Gamma$ have order $n$.
To show that $\overline{\phi}_X$ and $\overline{\Br}_D$ agree in degree~$g$,
it suffices to consider the case that $\overline{\mathcal{C}}(U)_g\ne0$.
By Lemma~\ref{lem:units} applied to $G\trianglelefteq A$ and $b$,
there is a unit $u$ in $\mathcal{C}(U)_g$ with $u^n=b$, and the image
of $u$ spans $\overline{\mathcal{C}}(U)_g$.
For $T=\langle g\rangle$, the map $x\otimes g^i\mapsto xu^i$ induces an isomorphism
$U_1\otimes kT\cong U_T$, since $U_{g^i}=U_1u^i$. As in the case of $V_T$, the blocks of $U_T$ are the idempotents $f_\zeta(u)$. By~\textup{(iii)}, the maps $\phi_X$ and $\Br_D$ agree on
these idempotents and hence on $u=\sum_{\zeta^n=1}\zeta f_\zeta(u)$.
Thus $\overline{\phi}_X$ and $\overline{\Br}_D$ agree in every
degree. This proves \textup{(i)}.

Finally, let $T\le\Gamma$ and let $H$ be its inverse image in $A$.
By Lemma~\ref{lem:restriction}\textup{(iii)}, $X_T$ induces a graded
derived equivalence between $kHb$ and $k\Norm_H(D)b'$.
The map $\phi_{X_T}$ is the restriction of $\phi_X$ by
Lemma~\ref{lem:centralisers}. Hence \textup{(ii)} for $A$ implies \textup{(ii)} for
$H$, which proves the assertion about restriction.
\end{proof}

Let $C$ and $R$ be normal subgroups of $A$ contained in $G$. The reduction to quasisimple groups coarsens a grading by
$A/C$ to one by $A/G$ and replaces $G$ by the stabiliser $G_a$
of a block $a$ of $kR$ covered by $b$.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:coarsening}
Let $C\le G$ be normal subgroups of a finite group $A$ with $|A:C|$ prime to $p$,
let $b$ and $b_C$ be $A$-invariant blocks of $kG$ and $kC$, respectively,
and let $D$ be a defect group of $b_C$. Suppose that $b$ covers $b_C$.
Then $D$ is a defect group of $b$. Moreover, if $kAb_C$ and
$k\Norm_A(D)b_C'$ have an $A/C$-graded derived equivalence compatible
with the Brauer map, then $kAb$ and $k\Norm_A(D)b'$ have such an
equivalence for the grading by $A/G$.
\end{lemma}

\begin{proof}
By~\cite[Theorem~6.8.9(i)]{Linckelmann2018}, $b$ has a defect group
$D_1$ with $D_1\cap C=D$. Since $|G:C|$ is prime to $p$,
$D_1\le C$ and hence $D_1=D$.
As $b'=\Br_D(bb_C)=b'b_C'$, the block $b'$ covers $b_C'$.
Let $X$ induce an $A/C$-graded derived equivalence between $kAb_C$
and $k\Norm_A(D)b_C'$ compatible with the Brauer map, and let $Y$
induce its inverse. Grade $X$ and $Y$ by $A/G$. For $x\in A$,
the component of degree $xG$ is the direct sum of the components
in the coset $xG/C$ of $G/C$ in $A/C$.
The isomorphisms~\eqref{eq:inverse} still hold, and $b$ and $b'$
are central idempotents of degree~$1$.

For the grading by $A/C$, apply Lemma~\ref{lem:blocks}\textup{(ii)}
to the intermediate group $G$ and obtain $\phi_X(b)=\Br_D(b)=b'$. By Lemma~\ref{lem:centralisers},
$\ell_b=r_{b'}$ on $X$ in the derived category of bimodules.
On $bX(1-b')$ these maps are the
identity and the zero map, respectively. It follows that $bX(1-b')$
is acyclic in every homogeneous component, as is $(1-b)Xb'$.
The inverse isomorphism of centres yields the acyclicity of
$b'Y(1-b)$ and $(1-b')Yb$.

In $b(X\otimes_{k\Norm_A(D)b_C'}Y)b$ the summand
$bX(1-b')\otimes_{k\Norm_A(D)b_C'}(1-b')Yb$ is acyclic, since
$bX(1-b')$ is acyclic and $(1-b')Yb$ is bounded with terms
projective as left modules.
The other summand is $bXb'\otimes_{k\Norm_A(D)b'}b'Yb$.
By~\eqref{eq:inverse} it is isomorphic to $kAb$ in the derived
category of graded bimodules. Interchanging $X$ and $Y$ gives
$b'Yb\otimes_{kAb}bXb'\cong k\Norm_A(D)b'$.
Thus $bXb'$ and $b'Yb$ induce inverse graded derived equivalences.
For $G\le H\le A$, $(bXb')_{H/G}=bX_{H/C}b'$.
Let $e$ be a block of $kH$ covering $b$. Since $e$ covers $b_C$,
$\phi_X(e)=\Br_D(e)$ by Lemma~\ref{lem:blocks}\textup{(ii)}.
By Lemma~\ref{lem:centralisers}, $\ell_e=r_{\Br_D(e)}$ on $X_{H/C}$
in the derived category of bimodules. This equality holds on
$bX_{H/C}b'$ since $eb=e$ and $\Br_D(e)b'=\Br_D(e)$.
By Lemma~\ref{lem:blocks} applied to $b$, the equivalence induced
by $bXb'$ is compatible with the Brauer map.
\end{proof}

\begin{lemma}\label{lem:inertia}
Let $R\le G$ be normal subgroups of a finite group $A$ with $|A:G|$ prime to $p$,
let $b$ be an $A$-invariant block of $kG$, let $a$ be a block of
$kR$ covered by $b$, and let $G_a$ and $A_a$ be the stabilisers of $a$
in $G$ and $A$, respectively. Set $d=ab$. Then $d$ is a block of $kG_a$ and
every defect group $D$ of $d$ is a defect group of $b$.
Moreover, for each such $D$, if $kA_a d$ and $k\Norm_{A_a}(D)d'$ have
an $A_a/G_a$-graded derived equivalence compatible with the Brauer map,
then $kAb$ and $k\Norm_A(D)b'$ have such an equivalence for the grading
by $A/G$.
\end{lemma}

\begin{proof}
By~\cite[Proposition~6.8.2(i)]{Linckelmann2018}, the blocks of $kR$
covered by $b$ form one $G$-conjugacy class. Since $b$ is $A$-invariant,
$A=GA_a$. By Fong's first reduction~\cite[Theorem~6.8.3(i),(iii)
and Lemma~6.8.4]{Linckelmann2018}, $d=ab$ is a block of $kG_a$,
every defect group $D$ of $d$ is a defect group of $b$ and the distinct $G$-conjugates of $d$
have sum $b$. Thus $d$ is a full idempotent of $kGb$. For $x\in A\setminus A_a$, the blocks $a$ and ${}^x a$
are orthogonal, and hence so are $d$ and ${}^x d$.
It follows that $A_a$ is the stabiliser of $d$ in $A$ and
$d(kAb)d=kA_a d$.

Since $D$ is a defect group of both $b$ and $d$,
$b'=\Br_D(b)$ and $d'=\Br_D(d)$ and hence $b'd'=\Br_D(bd)=d'$.
Conjugation by $x\in\Norm_A(D)$ gives ${}^x d'=\Br_D({}^x d)$.
This equals $d'$ if $x\in A_a$ and is orthogonal to $d'$ otherwise.
Thus the stabiliser of $d'$ in $\Norm_A(D)$ is $\Norm_{A_a}(D)$.
The sum of the distinct $\Norm_G(D)$-conjugates of $d'$ is a
nonzero central idempotent of $k\Norm_G(D)b'$. Since $b'$ is a block,
this sum equals $b'$. Hence $d'$ is a full idempotent of
$k\Norm_G(D)b'$ and $d'(k\Norm_A(D)b')d'=k\Norm_{A_a}(D)d'$.

Inclusion induces an isomorphism $A_a/G_a\to A/G$.
For the grading by $A/G$, the bimodule $kAbd$ induces
a graded Morita equivalence in the sense of Marcus~\cite[Definition~3.3]{Marcus1998}
between $kAb$ and $kA_a d$.
Likewise $k\Norm_A(D)b'd'$ induces a graded Morita equivalence between
$k\Norm_A(D)b'$ and $k\Norm_{A_a}(D)d'$.
Since $A=GA_a$, the map $H\mapsto H_a=H\cap A_a$ is a bijection
between the subgroups containing $G$ in $A$ and those containing
$G_a$ in $A_a$, with inverse $H_a\mapsto GH_a$.
Let $G\le H\le A$. On restriction to $H/G\cong H_a/G_a$ the bimodules are $kHbd$
and $k\Norm_H(D)b'd'$. The induced isomorphisms of centres are
\begin{align*}
 \Zent(kHb)&\to\Zent(kH_a d),& z&\mapsto zd,\\
 \Zent(k\Norm_H(D)b')&\to\Zent(k\Norm_{H_a}(D)d'),& w&\mapsto wd'.
\end{align*}
In particular, the blocks of $kH_a$ covering $d$ are the products
$ed$ for the blocks $e$ of $kH$ covering $b$, and
$\Br_D(ed)=\Br_D(e)d'$.

Let $X$ induce the given equivalence between $kA_a d$ and
$k\Norm_{A_a}(D)d'$. Then the complex
\[
 X'=kAbd\otimes_{kA_a d}X\otimes_{k\Norm_{A_a}(D)d'}d'k\Norm_A(D)b'
\]
induces a graded derived equivalence between $kAb$ and $k\Norm_A(D)b'$.
By Lemma~\ref{lem:restriction}\textup{(ii)}, restriction commutes with these tensor
products. Since $d$ is $A_a$-invariant with defect group $D$ and
$|A_a:G_a|=|A:G|$ is prime to $p$, Lemma~\ref{lem:blocks} applies
to both $b$ and $d$. By Lemma~\ref{lem:centralisers}, on $\Zent(kHb)$ and on $\Zent(kH_a d)$
the maps $\phi_{X'}$ and $\phi_X$ are the isomorphisms of centres induced by
$X'_{H/G}$ and $X_{H_a/G_a}$, respectively. As induced isomorphisms of centres compose,
$\phi_{X'}(z)d'=\phi_X(zd)$
for $z\in\Zent(kHb)$. Thus condition~\textup{(ii)} of
Lemma~\ref{lem:blocks} for $d$ implies condition~\textup{(ii)}
for $b$, which proves the lemma.
\end{proof}

\section{Split extensions and central products}\label{sec:split}

For a $p'$-group $K$, let $e_K=|K|^{-1}\sum_{u\in K}u$ be the principal block idempotent of $kK$.

\begin{lemma}\label{lem:kernel}
Let $G$ be a normal subgroup of a finite group $A$, let $K\trianglelefteq A$ be a $p'$-subgroup of $G$ centralising every $p$-subgroup of $G$ and let bars denote images modulo $K$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The quotient map induces a bijection between the $p$-subgroups of $G$ and those of $\bar{G}$ preserving inclusions in both directions.
Moreover, for a $p$-subgroup $Q$ of $G$, the inverse image of $\bar{Q}$ is $K\times Q$, with unique Sylow $p$-subgroup $Q\cong\bar{Q}$.
Consequently, the inverse images of $\Norm_{\bar{A}}(\bar{Q})$ and $\Cent_{\bar{A}}(\bar{Q})$ are $\Norm_A(Q)$ and $\Cent_A(Q)$, respectively.
\item The quotient map induces an $A/G$-graded algebra isomorphism $kAe_K\cong k\bar{A}$ with inverse induced by $\bar{x}\mapsto xe_K$.
Moreover, this isomorphism commutes with the Brauer maps at $Q$ and $\bar{Q}$ for every $p$-subgroup $Q$ of $G$.
\item Let $b$ be an $A$-invariant block of $kG$ with defect group $D$ and Brauer correspondent $b'$, and suppose that $be_K=b$.
Then $\bar{b}$ is a block of $k\bar{G}$ with defect group $\bar{D}$ and Brauer correspondent $\overline{b'}$.
Moreover, the quotient map induces graded algebra isomorphisms
\[
 kAb\cong k\bar{A}\bar{b},\qquad
 k\Norm_A(D)b'\cong k\Norm_{\bar{A}}(\bar{D})\overline{b'}
\]
commuting with the Brauer maps at $D$ and $\bar{D}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $Q$ be a Sylow $p$-subgroup of the inverse image of a $p$-subgroup of $\bar{G}$.
Since $K$ has order prime to $p$ and centralises $Q$, the inverse image is $K\times Q$ and the quotient map restricts to an isomorphism from $Q$ onto the given subgroup.
Every $p$-subgroup of this direct product lies in $Q$.
It follows that the bijection preserves inclusions in both directions.
By uniqueness of $Q$, an element of $A$ normalises $Q$ if and only if its image normalises $\bar{Q}$.
Such an element centralises $Q$ if its image centralises $\bar{Q}$, since the quotient map is injective on $Q$.
This proves \textup{(i)}.

Since $K\trianglelefteq A$, the idempotent $e_K$ is central in $kA$.
As $x$ runs over a set of representatives of the cosets of $K$ in $A$, the elements $xe_K$ form a basis of $kAe_K$ and multiply as the cosets do.
The grading is preserved under $\bar{A}/\bar{G}\cong A/G$.
By~\textup{(i)}, all elements of $xK$ centralise $Q$ if $\bar{x}$ centralises $\bar{Q}$ and none do otherwise.
Thus the isomorphism commutes with the Brauer maps as asserted in \textup{(ii)}.

Since $e_K$ is central, the isomorphism $kGe_K\cong k\bar{G}$ in \textup{(ii)} takes $b$ to a block $\bar{b}$.
For each $p$-subgroup $Q$ of $G$, $\Br_{\bar{Q}}(\bar{b})\ne0$ if and only if $\Br_Q(b)\ne0$.
By~\textup{(i)}, $\bar{D}$ is maximal among the $p$-subgroups $\bar{Q}$ of $\bar{G}$ with $\Br_{\bar{Q}}(\bar{b})\ne0$, and hence is a defect group of $\bar{b}$.
Since $\Br_D(be_K)=b'e_K=b'$, $\Br_{\bar{D}}(\bar{b})=\overline{b'}$ by~\textup{(ii)}.
By~\textup{(i)}, the isomorphism in \textup{(ii)} maps $k\Norm_A(D)e_K$ onto $k\Norm_{\bar{A}}(\bar{D})$.
Restricting to the ideals defined by $b$ in $kA$ and by $b'$ in $k\Norm_A(D)$ proves \textup{(iii)}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:split}]
If $b$ satisfies~\eqref{eq:condition}, then taking $A=G\rtimes P$ gives the required equivalence for every $p'$-subgroup $P$ of $\Aut(G)_b$.
Conversely, suppose that the equivalence exists for one representative $P$ of each conjugacy class of maximal $p'$-subgroups of $\Aut(G)_b$.
Every $p'$-subgroup of $\Aut(G)_b$ lies in $\beta P\beta^{-1}$ for some such $P$ and some $\beta\in\Aut(G)_b$.
The isomorphism $G\rtimes P\to G\rtimes \beta P\beta^{-1}$ given by $(x,u)\mapsto(\beta(x),\beta u\beta^{-1})$ carries the Brauer map at $D$ to that at $\beta(D)$ and maps $G\times\{u\}$ onto $G\times\{\beta u\beta^{-1}\}$ for $u\in P$.
Since $\beta$ fixes $b$, there is an element of $G$ conjugating the defect group $\beta(D)$ to $D$.
This conjugation preserves the cosets of $G$ in $G\rtimes\beta P\beta^{-1}$ and takes $\beta(b')$ to $b'$.
For the grading by $P$ via $u\mapsto\beta u\beta^{-1}$, the resulting graded algebra isomorphisms commute with $\Br_D$ on the centralisers and hence with $\overline{\Br}_D$ on the quotients. Lemma~\ref{lem:twist-compose}\textup{(i)} applied to their inverses gives the required equivalence for $\beta P\beta^{-1}$. Since restriction preserves compatibility with the Brauer map by Lemma~\ref{lem:blocks}, such an equivalence exists for every $p'$-subgroup of $\Aut(G)_b$.

Now let $G\trianglelefteq A$ and suppose that $|A:G|$ is prime to $p$ and $b$ is $A$-invariant.
Write $\Gamma=A/G$.
The first step is to construct a group $F$ with normal subgroups $G$ and $K_0$ such that $K_0$ is a $p'$-group centralising $G$ and $F/K_0\cong A$.
An equivalence for a split extension gives one for $F$ after changing the grading group and twisting by a $2$-cocycle with values in $k^\times$.
Lemma~\ref{lem:kernel} then gives the equivalence for $A$.

Let $\omega\colon\Gamma\to\Out(G)$ be induced by conjugation and let $H$ be the inverse image of $\omega(\Gamma)$ in $\Aut(G)$.
Since $H$ is generated by $\Inn(G)$ and the automorphisms induced by $A$, it fixes $b$.
A Sylow $p$-subgroup $Q_0$ of $\Inn(G)$ is a Sylow $p$-subgroup of $H$ because $|H:\Inn(G)|$ divides $|\Gamma|$.
By the Frattini argument, $H=\Inn(G)\Norm_H(Q_0)$.
From now on, let $P$ be a complement to $Q_0$ in $\Norm_H(Q_0)$.
Such a complement exists by the Schur--Zassenhaus theorem since $Q_0$ is a normal Sylow subgroup of $\Norm_H(Q_0)$.
Thus $P$ is a $p'$-subgroup of $\Aut(G)_b$ with image $\omega(\Gamma)$ in $\Out(G)$.
Define the fibre products
\[
 \begin{aligned}
 \Lambda&=\{(\gamma,\delta)\in\Gamma\times P\mid \omega(\gamma)=\delta\Inn(G)\},\\
 F&=\{(t,(\gamma,\delta))\in A\times\Lambda\mid tG=\gamma\}.
 \end{aligned}
\]
The projection $F\to\Lambda$ has kernel $G$ embedded by $g\mapsto(g,1)$.
Thus $F/G\cong\Lambda$ has order prime to $p$.
Since the image of $P$ in $\Out(G)$ is $\omega(\Gamma)$, the projection $F\to A$ is surjective.
Its kernel $K_0$ is a $p'$-subgroup of $1\times\Lambda$ centralising $G$.

To obtain the equivalence for $G\rtimes\Lambda$, let $\Lambda$ act on $G$ by the projection $\eta\colon\Lambda\to P$.
Write $U=k(G\rtimes P)b$ and $V=k\Norm_{G\rtimes P}(D)b'$.
Since $P$ is a $p'$-subgroup of $\Aut(G)_b$, choose a complex $X$ inducing a $P$-graded derived equivalence between $U$ and $V$ compatible with the Brauer map.
Let $Y$ induce its inverse.
For a $P$-graded complex $M$, let $(M^\eta)_l$ be a copy of $M_{\eta(l)}$ for each $l\in\Lambda$.
In $U^\eta$, $V^\eta$, $X^\eta$ and $Y^\eta$, the products and actions in degrees $l$ and $m$ are those in degrees $\eta(l)$ and $\eta(m)$, with values in the copy indexed by $lm$.
Since $(g,l)$ and $(g,\eta(l))$ act alike on $G$, they satisfy the same conditions for normalising or centralising $D$.
Thus $U^\eta=k(G\rtimes\Lambda)b$ and $V^\eta=k\Norm_{G\rtimes\Lambda}(D)b'$, and the Brauer map in degree $l$ is the map in degree $\eta(l)$.

For $x\in(X^\eta)_l$ and $y\in(Y^\eta)_m$, map $x\otimes y$ to the copy of $x\otimes y$ in degree $lm$ of $(X\otimes_V Y)^\eta$.
By the definition of the actions, this map is balanced over $V^\eta$.
It induces an isomorphism of complexes of graded bimodules
$X^\eta\otimes_{V^\eta}Y^\eta\longrightarrow(X\otimes_V Y)^\eta$.
Under the multiplication isomorphisms of Lemma~\ref{lem:restriction}(i), the map in degree $l$ is the identity on $X_1\otimes_{V_1}Y_{\eta(l)}$.
Interchanging $X$ and $Y$ gives the identity on $Y_1\otimes_{U_1}X_{\eta(l)}$.
The terms of $X^\eta$ and $Y^\eta$ are projective as left and as right modules since they are induced from their identity components.
As $M\mapsto M^\eta$ preserves quasi-isomorphisms, $X^\eta$ and $Y^\eta$ induce inverse graded derived equivalences.

Multiplication by elements of degree~$1$ gives the same actions in each copy.
Thus $\mathcal{C}(U^\eta)_l$ and $\mathcal{C}(V^\eta)_l$ are copies of $\mathcal{C}(U)_{\eta(l)}$ and $\mathcal{C}(V)_{\eta(l)}$, respectively.
By Lemma~\ref{lem:centralisers}, $\phi_{X^\eta}$ in degree $l$ is $\phi_X$ in degree $\eta(l)$ since both are determined by the actions on $X_1$.
The inverse of a homogeneous unit of degree $l$ has degree $l^{-1}$.
Products in degrees $l$ and $l^{-1}$ agree in both orders with those in degrees $\eta(l)$ and $\eta(l)^{-1}$.
A homogeneous element is therefore a unit if and only if its copy is a unit.
By Lemma~\ref{lem:radical}(i), the graded Jacobson radicals of $\mathcal{C}(U^\eta)$ and $\mathcal{C}(V^\eta)$ in degree $l$ are the copies of those of $\mathcal{C}(U)$ and $\mathcal{C}(V)$ in degree $\eta(l)$, respectively.
This proves compatibility with the Brauer map for $G\rtimes\Lambda$.

For each $l\in\Lambda$, choose $x_l\in F$ over $l$ inducing $\eta(l)$ on $G$, with $x_1=1$.
This is possible since every element of $F$ over $l$ induces an automorphism of $G$ differing from $\eta(l)$ by an inner automorphism.
Both $x_lx_m$ and $x_{lm}$ lie over $lm$ and induce the same automorphism of $G$.
Thus $c(l,m)=x_lx_mx_{lm}^{-1}$ belongs to $\Zent(G)$.
By associativity, $c$ is a $2$-cocycle for the action of $\Lambda$ on $\Zent(G)$ through $\eta$.
Write its $p$-part $c_p$ additively, with values in $\Osub_p(\Zent(G))$.
As multiplication by $|\Lambda|$ is invertible on $\Osub_p(\Zent(G))$, set $h(l)=|\Lambda|^{-1}\sum_{v\in\Lambda} c_p(l,v)$.
Summing the cocycle identity over the last variable gives $c_p(l,m)=h(l)+{}^l h(m)-h(lm)$.
Let $u_l\in\Osub_p(\Zent(G))$ be the element denoted by $h(l)$ in additive notation.
Since $c(1,v)=1$ for all $v$, $h(1)=0$.
Replacing $x_l$ by $u_l^{-1}x_l$ preserves its action on $G$ and the condition $x_1=1$.
The new $2$-cocycle $c(l,m)=x_lx_mx_{lm}^{-1}$ takes values in $Z_0=\Osub_{p'}(\Zent(G))$.

There is a unique linear character $\chi\colon Z_0\to k^\times$ such that $zb=\chi(z)b$ for $z\in Z_0$, since the primitive idempotents of $kZ_0$ are central in $kG$.
The invariance of $b$ implies that of $\chi$ under $\Lambda$, and applying $\Br_D$ gives $zb'=\chi(z)b'$.
Hence $\alpha(l,m)=\chi(c(l,m))$ is a normalised $2$-cocycle on $\Lambda$ with values in $k^\times$.
The bijection $(g,l)\mapsto gx_l$ from $G\rtimes\Lambda$ to $F$ commutes with left and right multiplication by $G$ and preserves the action on $G$.
It therefore induces linear isomorphisms
\[
 k(G\rtimes\Lambda)b\longrightarrow kFb,\qquad
 k\Norm_{G\rtimes\Lambda}(D)b'\longrightarrow k\Norm_F(D)b'
\]
commuting with $\Br_D$.
Since $x_lx_m=c(l,m)x_{lm}$, both maps become graded algebra isomorphisms if the product of homogeneous elements of degrees $l$ and $m$ in each source is multiplied by $\alpha(l,m)$.

To obtain the equivalence for $F$, also multiply each action on $X^\eta$ and $Y^\eta$ by $\alpha(l,m)$ for factors of degrees $l$ and $m$ in that order.
The cocycle identity gives associativity and shows that the map
$x\otimes y\mapsto\alpha(l,m)(x\otimes y)$ for $x$ of degree $l$ and $y$ of degree $m$ is balanced over $V^\eta$ with multiplication twisted by $\alpha$.
It induces an isomorphism from the tensor product of the twisted complexes to the twist of their tensor product.
For the reverse order, the isomorphism is induced by $y\otimes x\mapsto\alpha(m,l)(y\otimes x)$.
Twisting preserves quasi-isomorphisms.
Since $\alpha(1,l)=\alpha(l,1)=1$, twisting affects neither multiplication by algebra elements of degree~$1$ nor the actions on the identity components of the complexes.
The terms are again projective as left and as right modules by Lemma~\ref{lem:restriction}(i).
By Lemma~\ref{lem:centralisers}, the maps between the centralisers before and after twisting agree on each homogeneous component.
Since $\alpha(l,l^{-1})=\alpha(l^{-1},l)\ne0$, a homogeneous element is a unit after twisting if and only if it was a unit before twisting.
Thus the graded Jacobson radicals of the centralisers are the same by Lemma~\ref{lem:radical}(i).
The graded algebra isomorphisms induced by $(g,l)\mapsto gx_l$ commute with $\Br_D$. By Lemma~\ref{lem:twist-compose}\textup{(i)} applied to their inverses, the twisted complexes induce a $\Lambda$-graded derived equivalence between $kFb$ and $k\Norm_F(D)b'$ compatible with the Brauer map.

Finally, $GK_0=G\times K_0$ and $K_0$ is normal in $F$.
Every $p$-subgroup of $GK_0$ lies in $G$ and its Brauer map fixes $e_{K_0}$.
Since $kK_0 e_{K_0}=ke_{K_0}$, the product $be_{K_0}$ is an $F$-invariant block of $k(GK_0)$ covering $b$, with defect group $D$ and Brauer correspondent $b'e_{K_0}$ in $k(\Norm_G(D)K_0)$.
By Lemma~\ref{lem:coarsening} applied to the normal subgroups $G\le GK_0$ of $F$, there is an $F/GK_0$-graded derived equivalence between $kFbe_{K_0}$ and $k\Norm_F(D)b'e_{K_0}$ compatible with the Brauer map.
The group $K_0$ centralises every $p$-subgroup of $GK_0$ and $(be_{K_0})e_{K_0}=be_{K_0}$.
By Lemma~\ref{lem:kernel}(iii) applied to $GK_0\trianglelefteq F$ and $be_{K_0}$, the projection $F\to A$ induces graded algebra isomorphisms commuting with the Brauer maps. Applying Lemma~\ref{lem:twist-compose}\textup{(i)} to the inverse isomorphisms gives the required equivalence for $kAb$ and $k\Norm_A(D)b'$ under $F/GK_0\cong\Gamma$.
This proves~\eqref{eq:condition} for $b$.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:products}
Let $G$ be a finite group, let $b$ be a block of $kG$ with abelian defect group $D$ and let $S_1,\ldots,S_t$ be the components of $G$.
Suppose that $G=\Zent(G)S_1\cdots S_t$ and that $|\Zent(G)|$ is prime to $p$. For each $1\le i\le t$, suppose that every block of $kS_i$ covered by $b$ has positive defect and satisfies~\eqref{eq:condition}.
Then $b$ satisfies~\eqref{eq:condition}.
\end{proposition}

\begin{proof}
If $t=0$, then $G=\Zent(G)$ has order prime to $p$ and $D=1$.
In this case $b'=b$.
For each $A$ as in~\eqref{eq:condition}, the regular bimodule $kAb$ in cohomological degree~$0$ induces the required equivalence.
Assume that $t\ge1$.
Let $P$ be any $p'$-subgroup of $\Aut(G)_b$. By Theorem~\ref{thm:split}, it suffices to construct a $P$-graded derived equivalence between $k(G\rtimes P)b$ and $k\Norm_{G\rtimes P}(D)b'$ compatible with the Brauer map.
First replace $G$ by a direct product and then combine the equivalences for its factors using wreath products.

Let $Z=\Zent(G)$ and $E=Z\times\prod_{i=1}^t S_i$.
Since distinct components commute elementwise (see, for example,~\cite[6.5.3]{KurzweilStellmacher2004}), each $S_i$ is normal in $G$ and multiplication defines an epimorphism $E\to G$.
For any element of its kernel $K$, the $i$th coordinate is the inverse of the product of the other coordinates and hence belongs to $\Zent(S_i)$.
Each $\Zent(S_i)$ lies in $Z$ since it centralises every component of $G$.
As $|Z|$ is prime to $p$, the kernel $K$ is a $p'$-subgroup of $\Zent(E)$.
Each automorphism of $G$ acts on $Z$ and permutes the components by restriction.
Thus $P$ acts on $E$ and multiplication extends to an epimorphism $E\rtimes P\to G\rtimes P$ with kernel $K$.

By Lemma~\ref{lem:kernel}(ii) for $E\trianglelefteq E\rtimes P$, the multiplication map induces a $P$-equivariant isomorphism $kEe_K\cong kG$.
The blocks of $kE$ are the tensor products of blocks of the factors.
Under this isomorphism, $b$ corresponds to a $P$-invariant block $\widetilde{b}=b_0\otimes\bigotimes_{i=1}^t b_i$ of $kE$ such that $\widetilde{b}e_K=\widetilde{b}$, where $b_0$ is a block of $kZ$ and $b_i$ is a block of $kS_i$.
Applying the map $kE\to kG$ induced by multiplication to $\widetilde{b}b_i=\widetilde{b}$ gives $bb_i=b$.
In particular, $b_i$ is the unique block of $kS_i$ covered by $b$.

In each $P$-orbit $\Omega$ on $\{1,\ldots,t\}$, choose $s\in\Omega$ and a defect group $D_s$ of $b_s$.
For $i\in\Omega$, take $r_i\in P$ such that $r_i s=i$, with $r_s=1$.
Since $r_i$ maps $S_s$ onto $S_i$ and takes $b_s$ to $b_i$, the group $D_i=r_i(D_s)$ is a defect group of $b_i$.
The centraliser in $E$ of a subgroup is the product of the centralisers of its projections.
Thus the Brauer map at a $p$-subgroup of $E$ acts on $\widetilde{b}$ by the Brauer maps at the projections.
If the image of $\widetilde{b}$ is nonzero, then each projection lies in a conjugate of the corresponding defect group.
Consequently, $\widetilde{D}=\prod_i D_i$ is a defect group of $\widetilde{b}$ and its Brauer correspondent is $\widetilde{b}'=b_0\otimes\bigotimes_i b_i'$, where $b_i'=\Br_{D_i}(b_i)$.
By Lemma~\ref{lem:kernel}(i) and (iii) applied to $E\trianglelefteq E\rtimes P$ and $\widetilde{b}$, multiplication maps $\widetilde{D}$ isomorphically onto a conjugate of $D$.
Since conjugation by an element of $G$ preserves the grading and intertwines the Brauer maps, one may take this image for $D$.

For each orbit $\Omega$, write $P_s$ for the stabiliser of $s$ in $P$ and $\Sigma_\Omega$ for the image of $P$ in the symmetric group on $\Omega$.
Let $H_s=S_s\rtimes P_s$ and $N_s=\Norm_{H_s}(D_s)$.
Since $P_s$ fixes $b_s$, the Frattini argument gives $H_s=S_sN_s$ and hence the projection $H_s\to P_s$ maps $N_s$ onto $P_s$.
As $\widetilde{D}\cong D$ is abelian, $D_s$ is abelian.
Applying~\eqref{eq:condition} to $b_s$ in $H_s$ gives a $P_s$-graded derived equivalence between $kH_sb_s$ and $kN_sb_s'$ compatible with the Brauer map.

For any group $L$, write $L^\Omega$ for the direct product of copies of $L$ indexed by $\Omega$.
The action of $\Sigma_\Omega$ on $L^\Omega$ is given by $({}^\sigma h)_i=h_{\sigma^{-1}(i)}$ for $h\in L^\Omega$ and $\sigma\in\Sigma_\Omega$.
Using the maps $r_i$, regard $E$ as the normal subgroup $Z\times\prod_\Omega S_s^\Omega$ of
\[
 W=(Z\rtimes P)\times\prod_\Omega(H_s^\Omega\rtimes\Sigma_\Omega),\qquad
 W/E\cong P\times\prod_\Omega(P_s^\Omega\rtimes\Sigma_\Omega).
\]
Since $P$, $P_s$ and $\Sigma_\Omega$ are $p'$-groups, $|W:E|$ is prime to $p$.
Moreover, $W$ fixes $\widetilde{b}$ because $P$ fixes $b_0$, the group $P_s$ fixes $b_s$ and $r_i$ takes $b_s$ to $b_i$ for each $i\in\Omega$.
For $\delta\in P$ and $i\in\Omega$, the isomorphism $S_{\delta^{-1}i}\to S_i$ induced by $\delta$ corresponds under $r_{\delta^{-1}i}$ and $r_i$ to the automorphism of $S_s$ induced by
$\delta_i=r_i^{-1}\delta r_{\delta^{-1}i}\in P_s$.
Since $(\delta\delta')_i=\delta_i\delta'_{\delta^{-1}i}$ for $\delta,\delta'\in P$, there is an embedding
\[
 P\longrightarrow W/E,\qquad
 \delta\longmapsto\bigl(\delta,((\delta_i)_{i\in\Omega},\delta|_\Omega)_\Omega\bigr).
\]
Let $P_0$ be the image of $P$ in $W/E$.
The complements $P$ in $Z\rtimes P$ and $P_s$ in $H_s$ give a splitting of $W\to W/E$ under which the image of $\delta$ acts on $E$ as $\delta$.
Thus the inverse image of $P_0$ in $W$ is isomorphic to $E\rtimes P$.
Each permutation in $\Sigma_\Omega$ preserves $D_s^\Omega$, and a tuple in $H_s^\Omega$ normalises $D_s^\Omega$ precisely when each coordinate normalises $D_s$.
Hence
\[
 \Norm_W(\widetilde{D})=(Z\rtimes P)\times\prod_\Omega(N_s^\Omega\rtimes\Sigma_\Omega).
\]
Intersecting the inverse image of $P_0$ in $W$ with $\Norm_W(\widetilde{D})$ gives the normaliser of $\widetilde{D}$ in $E\rtimes P$.

For $H_s^\Omega\rtimes\Sigma_\Omega$, adapt the construction of Marcus and Minu\c{t}\u{a}~\cite[Theorem~3.7(2)]{MarcusMinuta2021} to the permutation group $\Sigma_\Omega$ as in~\cite[Theorem~4.3(b)]{Marcus1996} and to coefficients in $k$.
Follow the proof of~\cite[Theorem~5.8]{MarcusMinuta2021} to check compatibility with the Brauer map. Since $D_s\ne1$, $\Cent_{H_s^\Omega\rtimes\Sigma_\Omega}(D_s^\Omega)=\Cent_{H_s}(D_s)^\Omega$ as in Remark~\ref{rem:literature}.

Fix an orbit $\Omega$ of length $n$ and order its elements.
Write $\Sigma=\Sigma_\Omega$, $U=kH_sb_s$ and $V=kN_sb_s'$.
Let $X$ induce the $P_s$-graded derived equivalence between $U$ and $V$ obtained from~\eqref{eq:condition} and let $Y$ induce its inverse.
Since $\Sigma$ fixes $b_s^{\otimes n}$ and $(b_s')^{\otimes n}$, the block algebras have the following descriptions as skew group algebras
\[
 \begin{aligned}
 k(H_s^\Omega\rtimes\Sigma)b_s^{\otimes n}&=U^{\otimes n}\rtimes\Sigma,\\
 k(N_s^\Omega\rtimes\Sigma)(b_s')^{\otimes n}&=V^{\otimes n}\rtimes\Sigma.
 \end{aligned}
\]

On $X^{\otimes n}$ and $Y^{\otimes n}$, use the action of the symmetric group on $\Omega$ described by Marcus~\cite[Lemma~4.1(b)]{Marcus1996}.
The explicit sign allows a check of equivariance under reordering of the tensor factors.
For $x$ and $y$ of cohomological degrees $i$ and $j$, an adjacent transposition sends $x\otimes y$ to $(-1)^{ij}y\otimes x$.
Applying the differential of the tensor product before or after the transposition gives
$(-1)^{ij}dy\otimes x+(-1)^{ij+j}y\otimes dx$.
Two factors are interchanged an odd number of times precisely when the permutation reverses their order.
Thus for fixed cohomological degrees the sign depends only on the permutation, and composing the transpositions gives an action by chain maps.
Restrict this action to $\Sigma$.

Write $x\sigma$ for $x\otimes\sigma$ in $X^{\otimes n}\otimes k\Sigma$, and similarly $u\sigma$ in $U^{\otimes n}\rtimes\Sigma$ and $v\sigma$ in $V^{\otimes n}\rtimes\Sigma$.
For $u\in U^{\otimes n}$ and $v\in V^{\otimes n}$, the actions are
\[
 (u\sigma)(x\tau)(v\rho)=(u\,{}^\sigma x\,{}^{\sigma\tau}v)\sigma\tau\rho
 \qquad(\sigma,\tau,\rho\in\Sigma).
\]
Since $u$ and $v$ have cohomological degree~$0$, $\,{}^\sigma(uxv)={}^\sigma u\,{}^\sigma x\,{}^\sigma v$.
This equality and the bimodule structure of $X^{\otimes n}$ show that the left and right actions commute.
If $x$ has degree $g\in P_s^\Omega$, then $x\tau$ has degree $(g,\tau)$ in $P_s^\Omega\rtimes\Sigma$.
By Lemma~\ref{lem:restriction}(i) for the grading by $\Sigma$, the complex is induced on either side from $X^{\otimes n}$ and hence its terms are projective as left and as right modules.
Define the actions on $Y^{\otimes n}\otimes k\Sigma$ by interchanging $U$ and $V$.

In the tensor product over $V^{\otimes n}\rtimes\Sigma$, moving $\sigma$ to the second factor gives an isomorphism of complexes of graded bimodules onto
\[
 \bigl(X^{\otimes n}\otimes_{V^{\otimes n}}Y^{\otimes n}\bigr)\otimes k\Sigma,
 \qquad x\sigma\otimes y\tau\longmapsto (x\otimes{}^\sigma y)\sigma\tau .
\]
The inverse sends $(x\otimes y)\tau$ to $x1_\Sigma\otimes y\tau$.
Reordering the factors with the signs for adjacent transpositions gives a $\Sigma$-equivariant isomorphism
$X^{\otimes n}\otimes_{V^{\otimes n}}Y^{\otimes n}\cong (X\otimes_V Y)^{\otimes n}$.
The action of $\Sigma$ on $X^{\otimes n}$ and $Y^{\otimes n}$ before reordering permutes the $2n$ factors in the same way as the action on $(X\otimes_V Y)^{\otimes n}$ afterwards.
Since $X\otimes_V Y\cong U$ in the derived category of graded bimodules, there is a complex $M$ of graded bimodules with quasi-isomorphisms $M\to X\otimes_V Y$ and $M\to U$.
Their $n$th tensor powers commute with the action of $\Sigma$ and are quasi-isomorphisms because tensor products over $k$ preserve quasi-isomorphisms.
Tensoring with $k\Sigma$ now gives an isomorphism between the tensor product over $V^{\otimes n}\rtimes\Sigma$ and $U^{\otimes n}\rtimes\Sigma$ in the derived category of graded bimodules.
Interchanging $X$ with $Y$ and $U$ with $V$ yields such an isomorphism between the tensor product in the reverse order and $V^{\otimes n}\rtimes\Sigma$.
In each direction take the tensor product of the complexes for the orbits with the regular bimodule $k(Z\rtimes P)b_0$ in cohomological degree~$0$. The resulting complexes induce inverse graded derived equivalences between $kW\widetilde{b}$ and $k\Norm_W(\widetilde{D})\widetilde{b}'$.

To check compatibility with the Brauer map, let $g\in W/E$ move an index $i$ in the orbit $\Omega$.
Since $D_s\ne1$, every representative of $g$ moves a nonidentity element of the factor of $\widetilde{D}$ indexed by $i$ to a different factor of $E$.
Thus $\Br_{\widetilde{D}}$ vanishes on $\mathcal{C}(kW\widetilde{b})_g$.
This component contains no unit, since $\Br_{\widetilde{D}}$ preserves invertibility.
Hence $\overline{\mathcal{C}}(kW\widetilde{b})_g=0$ by Lemma~\ref{lem:radical}(i).

Let $T$ be the subgroup of $W/E$ fixing every index. By Lemma~\ref{lem:restriction}(iii), restriction to $T$ gives complexes inducing inverse graded derived equivalences between
\[
 k\Bigl((Z\rtimes P)\times\prod_\Omega H_s^\Omega\Bigr)\widetilde{b}\qquad\text{and}\qquad k\Bigl((Z\rtimes P)\times\prod_\Omega N_s^\Omega\Bigr)\widetilde{b}'.
\]
The restricted complexes are tensor products over $k$. By Lemma~\ref{lem:centralisers}, the isomorphism of centralisers induced by the restriction of a complex to $T$ is the restriction of the isomorphism induced by the complex.
On either side the centraliser is the tensor product of the centralisers for the factors.
Commutation with the elements of degree~$1$ of any factor can be checked coefficient by coefficient in a basis of the tensor product of the other factors.
For each factor, let $y$ be an element of degree $h$ in the centraliser on the left and let $w$ be its image under the induced isomorphism.
By Lemma~\ref{lem:centralisers}, left multiplication by $y$ and right multiplication by $w$ agree as morphisms from the identity component of the complex to its component of degree $h$ in the derived category of bimodules.
Since tensor products over $k$ preserve quasi-isomorphisms, these equalities can be tensored.
No sign occurs because the multipliers have cohomological degree~$0$.
Thus the induced isomorphism of centralisers is the tensor product of the isomorphisms for the factors.
The Brauer map also acts factor by factor.

By Lemma~\ref{lem:radical}(ii), taking the graded Jacobson radical commutes with restriction to $T$, and by part~(i) the graded Jacobson radical of the centraliser for each factor is nilpotent.
Its tensor product with the other centralisers is a nilpotent graded ideal and hence lies in the graded Jacobson radical of the product.
On a pure tensor, replace the isomorphism for each factor in turn by the Brauer map.
For $k(Z\rtimes P)b_0$, the Brauer map is taken at the trivial defect group. By compatibility on each factor, each difference lies in one of these ideals.
Consequently, the isomorphism induced by the equivalence and $\Br_{\widetilde{D}}$ agree modulo the graded Jacobson radical of the centraliser on the right.
This agreement and the vanishing of $\overline{\mathcal{C}}(kW\widetilde{b})_g$ for $g\notin T$ show that the equivalence for $W$ is compatible with the Brauer map.

By Lemma~\ref{lem:blocks}, restriction to $P_0$ gives a graded derived equivalence for $E\rtimes P$ compatible with the Brauer map.
Since $\widetilde{b}e_K=\widetilde{b}$, the required equivalence for $G\rtimes P$ follows by applying Lemma~\ref{lem:twist-compose}\textup{(i)} to the inverses of the isomorphisms in Lemma~\ref{lem:kernel}\textup{(iii)} for $E\trianglelefteq E\rtimes P$ and $\widetilde{b}$.
This proves the proposition.
\end{proof}

\section{Cancellation for graded derived equivalences}\label{sec:tensor}

Throughout this section a finite group $\Gamma$ acts by $k$-algebra
automorphisms on a finite-dimensional commutative local $k$-algebra $\mathcal{R}$.
Since $k$ is algebraically closed, the residue field of $\mathcal{R}$ is $k$.
In the skew group algebra
$\mathcal{R}\rtimes\Gamma$ the product of $rg$ and $sh$ is $r\,{}^g s\,(gh)$
for $r,s\in \mathcal{R}$ and $g,h\in\Gamma$.
For a $\Gamma$-graded algebra $U$, let
$\widetilde{U}=\bigoplus_{g\in\Gamma}\mathcal{R}g\otimes_k U_g$
be the \emph{diagonal subalgebra} of $(\mathcal{R}\rtimes\Gamma)\otimes_k U$
in the terminology of Marcus~\cite[p.~714]{Marcus1998}.
In this section write $r\otimes u$ for $rg\otimes u$ in degree $g$.
The same convention applies to graded modules. Multiplication is given by
\[
 (r\otimes u)(s\otimes w)=r\,{}^g s\otimes uw
 \qquad (r,s\in \mathcal{R},\ u\in U_g,\ w\in U_h).
\]
If $U$ is a crossed product, then $\widetilde{U}$ is a crossed product
since $1\otimes u$ is a unit for every homogeneous unit $u$ of $U$.
For $g$ acting as the identity on $\mathcal{R}$ and $u\in\mathcal{C}(U)_g$,
the element $1\otimes u$ centralises $\mathcal{R}\otimes_k U_1$ and hence
lies in $\mathcal{C}(\widetilde{U})_g$.

Given a graded $(U,V)$-bimodule $X$, the subspace
$\widetilde{X}=\bigoplus_{g\in\Gamma}\mathcal{R}g\otimes_k X_g$ of
$(\mathcal{R}\rtimes\Gamma)\otimes_k X$ is a
$(\widetilde{U},\widetilde{V})$-bimodule with actions
\[
 (r\otimes u_g)(s\otimes x_h)=r\,{}^g s\otimes u_gx_h,\qquad
 (s\otimes x_h)(r\otimes v_g)=s\,{}^h r\otimes x_hv_g .
\]
For a graded right $V$-module $N$ the second formula defines the
right $\widetilde{V}$-action on
$\widetilde{N}=\bigoplus_{g\in\Gamma}\mathcal{R}g\otimes_k N_g$.
If $X$ is a complex or a differential graded algebra whose
differential $d$ preserves the $\Gamma$-grading, then
$\widetilde{X}$ has differential $1\otimes d$.

The aim is to deduce a graded derived equivalence
between crossed products $U$ and $V$ from one between $\widetilde{U}$ and $\widetilde{V}$.
Proposition~\ref{prop:cancellation} also requires certain homogeneous
elements to have given images under the map $\phi_X$ of
Lemma~\ref{lem:centralisers}. This proposition enters the proof of
Theorem~\ref{thm:reduction}.

\begin{lemma}\label{lem:coefficients}
Under the hypotheses on $\Gamma$ and $\mathcal{R}$ at the beginning of this
section, let $U$ and $V$ be crossed products graded by $\Gamma$ and let $X$ and $Y$
induce inverse graded derived equivalences between $U$ and $V$.
Then $\widetilde{X}$ and $\widetilde{Y}$ induce inverse graded derived
equivalences between $\widetilde{U}$ and $\widetilde{V}$.
Moreover, if $g\in\Gamma$ acts as the identity on $\mathcal{R}$ and
$u\in\mathcal{C}(U)_g$, then the isomorphisms of Lemma~\ref{lem:centralisers} satisfy
$\phi_{\widetilde{X}}(1\otimes u)=1\otimes\phi_X(u)$.
\end{lemma}
\begin{proof}
Tensoring each component with $\mathcal{R}$ over $k$ is exact.
Hence $X\mapsto\widetilde{X}$ preserves quasi-isomorphisms.
By the characterisation in Lemma~\ref{lem:centralisers}, $\phi_X$
depends only on the isomorphism class of $X$ in the derived category
of graded bimodules.
Hence one may take $X$ and $Y$ with terms projective as left and
as right modules by Lemma~\ref{lem:projective}.
The map $u\mapsto 1\otimes u$ on homogeneous elements extends to
an injective graded algebra homomorphism $U\to\widetilde{U}$, and likewise for $V$.
On the left, $\widetilde{X}\cong\widetilde{U}\otimes_U X$
by multiplication. On the right the isomorphism
$X\otimes_V\widetilde{V}\to\widetilde{X}$ sends
$x_h\otimes(r\otimes v)$ to $\,{}^h r\otimes x_hv$.
Thus the terms of $\widetilde{X}$ and $\widetilde{Y}$ are projective
as left and as right modules.

There is an isomorphism
\[
 \widetilde{X}\otimes_{\widetilde{V}}\widetilde{Y}
 \longrightarrow \widetilde{X\otimes_V Y},\qquad
 (r\otimes x_g)\otimes(s\otimes y_h)
 \longmapsto r\,{}^g s\otimes(x_g\otimes y_h).
\]
The map is balanced since $\,{}^g({}^h s)={}^{gh}s$. Its inverse
sends $r\otimes(x\otimes y)$ to $(r\otimes x)\otimes(1\otimes y)$.
Hence $\widetilde{X}\otimes_{\widetilde{V}}\widetilde{Y}\cong
\widetilde{U}$ in the derived category of graded bimodules.
Interchanging $X$ and $Y$ yields
$\widetilde{Y}\otimes_{\widetilde{U}}\widetilde{X}\cong\widetilde{V}$.

Suppose that $g$ acts as the identity on $\mathcal{R}$.
Then $\widetilde{X}_1=\mathcal{R}\otimes_k X_1$ and
$\widetilde{X}_g=\mathcal{R}\otimes_k X_g$ as
$(\mathcal{R}\otimes_k U_1,\mathcal{R}\otimes_k V_1)$-bimodules.
By Lemma~\ref{lem:centralisers}, left multiplication by $u$ and right
multiplication by $\phi_X(u)$ agree as morphisms $X_1\to X_g$ in the
derived category of $(U_1,V_1)$-bimodules.
Tensoring with $\mathcal{R}$ over $k$ proves the corresponding equality for
$1\otimes u$ and $1\otimes\phi_X(u)$ on $\widetilde{X}_1$.
By Lemma~\ref{lem:centralisers} applied to $\widetilde{X}$,
$\phi_{\widetilde{X}}(1\otimes u)=1\otimes\phi_X(u)$.
\end{proof}

The left and right actions of $\mathcal{R}$ on the identity component of a
complex inducing a graded derived equivalence between $\widetilde{U}$
and $\widetilde{V}$ need not agree. For example, when $\Gamma=1$
and $U=V=k$, twisting the right action on the regular bimodule by
a nontrivial $k$-algebra automorphism of $\mathcal{R}$ induces such an equivalence.
The proof of Proposition~\ref{prop:cancellation} requires cancellation of $\mathcal{R}$ in a graded
algebra isomorphism involving the endomorphism algebra of a tilting complex as defined before Lemma~\ref{lem:tilting-reduction}.

\begin{lemma}\label{lem:graded-isomorphism}
Under the hypotheses on $\Gamma$ and $\mathcal{R}$ at the beginning of this
section, let $U$ and $V$ be $\Gamma$-graded algebras and let $g_1,\ldots,g_m\in\Gamma$.
For $1\le i\le m$ let $u_i\in U_{g_i}$ and $v_i\in V_{g_i}$.
Suppose that there is a graded algebra isomorphism
$\widetilde{U}\to\widetilde{V}$ sending $1\otimes u_i$
to $1\otimes v_i$ for every $i$. Then there is a graded algebra
isomorphism $U\to V$ sending $u_i$ to $v_i$ for every $i$.
\end{lemma}
\begin{proof}
In this proof, algebra homomorphisms preserve identity elements.
First replace $k$ by a finite field $\mathbb{F}$.
Instead of assuming that $\mathcal{R}$ is local with residue field $\mathbb{F}$, it suffices here to assume the existence of a
$\Gamma$-invariant $\mathbb{F}$-algebra homomorphism $\mathcal{R}\to \mathbb{F}$.
For each finite-dimensional graded $\mathbb{F}$-algebra $L$ and elements
$l_i\in L_{g_i}$, induction on $\dim_{\mathbb{F}} L$ shows that the
numbers of surjective graded algebra homomorphisms $U\to L$ and $V\to L$ taking $u_i$
and $v_i$, respectively, to $l_i$ are equal.

Given a graded algebra homomorphism $\widetilde{U}\to L$ sending
each $1\otimes u_i$ to $l_i$, let $L'$ be the image of $1\otimes U$.
Such a homomorphism is determined by a pair $(f,\alpha)$, where
$f\colon U\to L'$ is a surjective graded algebra homomorphism with
$f(u_i)=l_i$ for all $i$, and $\alpha\colon \mathcal{R}\to L_1$ is an algebra homomorphism
such that $w\alpha(s)=\alpha({}^g s)w$ for all $g\in\Gamma$,
$w\in L'_g$ and $s\in \mathcal{R}$. Conversely, each such pair defines a
homomorphism by $r\otimes x\mapsto\alpha(r)f(x)$.

Sum over all graded subalgebras $L'$ of $L$ containing $1_L$ and the $l_i$.
For each $L'$ the number of choices of $\alpha$ is independent of $f$
and is positive because of the composite $\mathcal{R}\to \mathbb{F}\to L_1$.
By the given isomorphism $\widetilde{U}\to\widetilde{V}$ the
total numbers of homomorphisms for $U$ and $V$ agree.
For every proper $L'$ the numbers of surjections onto $L'$ agree
by induction. Hence the contributions for $L'=L$ are equal.
After division by the common positive number of choices of $\alpha$,
the numbers of such surjections onto $L$ are equal.
For $L=V$ and $l_i=v_i$ the identity of $V$ is counted, whence
there is a surjection $U\to V$. As $\widetilde{U}\cong\widetilde{V}$,
the dimensions of $U$ and $V$ are equal and the surjection is an
isomorphism.

Now consider the case of $k$. The residue map $\mathcal{R}\to k$
is $\Gamma$-invariant. In homogeneous bases write the conditions for
mutually inverse graded algebra homomorphisms $f\colon U\to V$
and $f'\colon V\to U$ such that $f(u_i)=v_i$ for all $i$ as
polynomial equations. If there is no solution over $k$, then $1$ is
a polynomial combination of the defining polynomials by Hilbert's
Nullstellensatz, since $k$ is algebraically closed.

Choose a finitely generated $\mathbb{F}_p$-subalgebra of $k$
containing the coefficients of this combination, the structure
constants of $\mathcal{R}$, $U$ and $V$, the coordinates of their identity elements
and those of $u_i$ and $v_i$. It must also contain the entries
of the matrices of the action of $\Gamma$ on $\mathcal{R}$, of the residue map
and of the given isomorphism $\widetilde{U}\to\widetilde{V}$ and its
inverse. The residue field at a maximal ideal of this subalgebra is
finitely generated as an $\mathbb{F}_p$-algebra and hence finite by
the Nullstellensatz. Reduction modulo this ideal preserves the algebra axioms, the action of $\Gamma$, the invariant homomorphism to the field and the
graded algebra isomorphism taking each $1\otimes u_i$ to $1\otimes v_i$.
By the finite field case, the polynomial equations have a solution
over this field. This contradicts the identity expressing $1$ after
reduction.
\end{proof}

For a $k$-algebra $\mathcal{B}$ let $\Kb(\proj\text{-}\mathcal{B})$ be the
homotopy category of bounded complexes of finitely generated projective
right $\mathcal{B}$-modules.
For complexes $M$ and $N$ of right $\mathcal{B}$-modules the complex
$\Hom_{\mathcal{B}}^\bullet(M,N)$ has term
$\prod_j\Hom_{\mathcal{B}}(M^j,N^{j+n})$ in degree $n$ and differential
$f\mapsto d_Nf-(-1)^n f d_M$.
The definition below uses the terminology of Rickard~\cite[p.~451]{Rickard1989} and the
generation condition of Keller~\cite[\S 8.3.2]{Keller1998}. A
\emph{tilting complex} over $\mathcal{B}$ is an object $M$ of
$\Kb(\proj\text{-}\mathcal{B})$ such that
$H^n\Hom_{\mathcal{B}}^\bullet(M,M)=0$ for $n\ne0$ and $M$ generates
this category under shifts, cones, finite sums and direct summands.

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:tilting-reduction}
Let $\mathcal{R}$ be a finite-dimensional commutative local $k$-algebra,
let $\mathcal{B}$ be a $k$-algebra, let $M$ be a tilting complex over
$\mathcal{R}\otimes_k\mathcal{B}$ and set $\overline{M}=M/MJ(\mathcal{R})$.
Then $\overline{M}$ is a tilting complex over $\mathcal{B}$ and
$M\cong \mathcal{R}\otimes_k\overline{M}$ as complexes of right
$\mathcal{R}\otimes_k\mathcal{B}$-modules.
\end{lemma}
\begin{proof}
Write $J=J(\mathcal{R})$. The terms of $M$ are projective over $\mathcal{R}$.
Since $M^i$ is projective over $\mathcal{R}\otimes_k\mathcal{B}$, each
$\Hom_{\mathcal{R}\otimes_k\mathcal{B}}(M^i,M^j)$ is a direct summand over $\mathcal{R}$ of
a finite sum of copies of $M^j$. Thus $M$ and
$\Hom_{\mathcal{R}\otimes_k\mathcal{B}}^\bullet(M,M)$ are termwise free over $\mathcal{R}$.
If an entry in the matrix of a differential in the endomorphism complex
is a unit, a change of bases splits off an identity map between
copies of $\mathcal{R}$ in consecutive degrees. Repeat until the matrices
of the differentials have entries in $J$. If any terms remain,
then cohomology is nonzero in the highest degree by Nakayama's lemma
and in the lowest degree since the socle of the first term lies in
the kernel of the differential. As $M$ is tilting, the remaining
complex is concentrated in degree~$0$.

In particular, the endomorphism algebra of $M$ in the homotopy
category is free over $\mathcal{R}$, as is $\mathcal{R}\otimes_k\mathcal{B}$.
The higher $\operatorname{Tor}$ groups of both algebras with $k$
over $\mathcal{R}$ vanish.
If the direct summands of finite sums of copies of $M$ generate
the homotopy category as a triangulated category, then the complex
$\overline{M}=M\otimes_{\mathcal{R}} k$ is tilting over $\mathcal{B}$
by~\cite[Theorem~2.1]{Rickard1991} applied to $M$ and to the
$\mathcal{R}$-algebra $k$ with its tilting complex $k$ in degree~$0$.

It remains to prove that $\overline{M}$ is tilting under the stated generation condition.
By projectivity of the terms of $M$, reduction modulo $J$ of the
endomorphism complex yields that of $\overline{M}$.
The summands split off over $\mathcal{R}$ remain contractible, whence
$H^n\Hom_{\mathcal{B}}^\bullet(\overline{M},\overline{M})=0$ for $n\ne0$.
Reduction preserves shifts, cones, finite sums and direct summands
and takes $\mathcal{R}\otimes_k\mathcal{B}$ to $\mathcal{B}$.
Thus $\overline{M}$ generates $\Kb(\proj\text{-}\mathcal{B})$.

By projectivity choose $\mathcal{R}\otimes_k\mathcal{B}$-linear maps
$f\colon \mathcal{R}\otimes_k\overline{M}\to M$ in each degree inducing
the identity modulo $J$. Suppose that $df-fd$ has image in $MJ^q$
for some $q\ge1$. As $M$ is termwise free over $\mathcal{R}$, there is an
isomorphism $MJ^q/MJ^{q+1}\cong(J^q/J^{q+1})\otimes_k\overline{M}$.
The relation $d(df-fd)+(df-fd)d=0$ makes $df-fd$ modulo $MJ^{q+1}$
a cocycle of degree~$1$ in
$(J^q/J^{q+1})\otimes_k\Hom_{\mathcal{B}}^\bullet(\overline{M},\overline{M})$.
Since $\overline{M}$ is tilting, the cocycle is a coboundary.
Projectivity allows one to subtract from $f$ maps into $MJ^q$ whose
differential modulo $MJ^{q+1}$ is the given cocycle.
As $J$ is nilpotent, this gives a chain map inducing the identity
modulo $J$. Its components are isomorphisms by Nakayama's lemma
and equality of the ranks over $\mathcal{R}$.
Hence $M\cong \mathcal{R}\otimes_k\overline{M}$ as complexes.
\end{proof}

For a complex $N$ of graded right $V$-modules let
$\mathcal{H}=\Hom_V^\bullet(N,N)$ be the differential graded algebra of all right
$V$-linear maps, with product $ff'=f\circ f'$.
In each cohomological degree the maps of degree $g$ in $\Gamma$
send $N_h$ into $N_{gh}$ for every $h$.
Projecting $f(x_h)$ to $N_{gh}$ for $x_h\in N_h$ defines the
component of $f$ of degree $g$. This component is $V$-linear since
right multiplication by $V_j$ takes $N_h$ to $N_{hj}$ and
$N_{gh}$ to $N_{ghj}$. As $\Gamma$ is finite, each map is the sum
of its components. The differential preserves this grading.
For left modules, Marcus~\cite[Theorem~2.4]{Marcus2003} proved
that a tilting complex of graded $V$-modules yields
a complex of graded bimodules inducing a derived equivalence
between $V$ and the opposite of the endomorphism algebra of the tilting complex.
The grading is forgotten both to decide whether the complex is tilting and to form its endomorphism algebra in the derived category of left $V$-modules.
The next step is to construct a complex inducing a given action of $U$ on $N$ in
the derived category of right $V$-modules.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:graded-action}
Let $U$ and $V$ be crossed products graded by a finite group $\Gamma$, let $N$ be a
complex of graded right $V$-modules that is a tilting complex over $V$
and let $\vartheta\colon U\to H^0\Hom_V^\bullet(N,N)$
be a graded algebra isomorphism. Then there exist a complex $X$ of graded
$(U,V)$-bimodules inducing a graded derived equivalence between $U$ and $V$,
and an isomorphism $X\cong N$ in the derived category of graded right
$V$-modules. Moreover, under this isomorphism the left action of
each $u\in U$ on $X$ corresponds to $\vartheta(u)$ in the derived
category of right $V$-modules.
\end{lemma}
\begin{proof}
Following Marcus~\cite[proof of Theorem~2.4]{Marcus2003}, adapt the construction of
Keller~\cite[\S 8.3.1]{Keller1998} to the $\Gamma$-grading. The proof allows unbounded complexes
and terms of arbitrary dimension in tensor products and Hom complexes.
Let $\mathcal{E}$ be the differential
graded subalgebra of $\mathcal{H}=\Hom_V^\bullet(N,N)$ with
$\mathcal{E}^0=\ker(d\colon\mathcal{H}^0\to\mathcal{H}^1)$,
$\mathcal{E}^n=\mathcal{H}^n$ for $n<0$ and
$\mathcal{E}^n=0$ for $n>0$. Since $N$ is tilting, projection to
$H^0\mathcal{H}$ followed by $\vartheta^{-1}$ gives a quasi-isomorphism
$\varepsilon\colon\mathcal{E}\to U$ of differential graded algebras
preserving the $\Gamma$-grading.
Regard $U$ as an $\mathcal{E}$-bimodule via $\varepsilon$.

For $Z\in\{\mathcal{E},U\}$ let
$\operatorname{Bar}(Z,\mathcal{E},N)$ be the \emph{bar complex}
\[
 \bigoplus_{\ell\ge0}(Z\otimes_k\mathcal{E}^{\otimes\ell}
           \otimes_k N)[\ell].
\]
On the summand of length $\ell$ the differential is $(-1)^\ell$ times
the differential of the tensor product plus, for $\ell>0$, the alternating sum
of the $\ell+1$ maps multiplying adjacent factors from left to right.
The first map has sign $+1$ and the two outer maps use the module actions.
The left action of $z\in\mathcal{E}^j$ on this summand has sign
$(-1)^{\ell j}$.

Set $X'=\operatorname{Bar}(U,\mathcal{E},N)$.
The augmentation and $\varepsilon$ induce maps
\[
 N\longleftarrow\operatorname{Bar}(\mathcal{E},\mathcal{E},N)
 \longrightarrow X'.
\]
The augmentation is the action on $\mathcal{E}\otimes_k N$ and
zero in positive lengths. With $N$ in length~$-1$ and differential
$-d_N$, inserting the unit on the left contracts the augmented
complex of right $V$-modules.
Filter both bar complexes by the summands of length at most $\ell$.
On successive quotients the map
$\operatorname{Bar}(\mathcal{E},\mathcal{E},N)\to X'$ is
$\varepsilon$ tensored over $k$ with
$\mathcal{E}^{\otimes\ell}\otimes_k N$ and shifted by $[\ell]$.
It is a quasi-isomorphism on these quotients, and only finitely many
lengths occur in each cohomological degree since $\mathcal{E}$ is
concentrated in nonpositive degrees and $N$ is bounded.
Thus both maps are quasi-isomorphisms. They preserve the grading
and commute with the $\mathcal{E}$-action. Hence the action of
$z\in\mathcal{E}^0$ on $N$ corresponds to that of $\varepsilon(z)$
on $X'$ in the derived category of right $V$-modules.

The bar complex $X'$ is bounded above with finite-dimensional terms,
free as left $U$-modules and projective as right $V$-modules.
Set $Y'=\Hom_V^\bullet(X',V)$, where $(vfu)(x)=vf(ux)$ and a map
of degree $g$ in $\Gamma$ sends $X'_h$ into $V_{gh}$.
The terms of $Y'$ are finite-dimensional since $V$ is concentrated
in degree~$0$. By the projectivity of the terms of $X'$,
the complex $Y'$ computes $\mathbf{R}\Hom_V(X',V)$ and the ordinary tensor
products $X'\otimes_V Y'$ and $Y'\otimes_U X'$ compute the
derived tensor products.

Under $X'\cong N$ the map on $H^0$ induced by the left action is
$\vartheta$. Since $N$ is tilting, the action is a quasi-isomorphism
$U\to\Hom_V^\bullet(X',X')$.
As bounded above complexes of projective right $V$-modules,
$X'$ and $N$ are homotopy equivalent.
The map $X'\otimes_V Y'\to\Hom_V^\bullet(X',X')$ sending
$x\otimes f$ to $x'\mapsto x f(x')$ is natural in the two copies
of $X'$. Tensor products and Hom complexes preserve homotopy
equivalences in each variable. Since the corresponding map for $N$
is an isomorphism, the map for $X'$ is a quasi-isomorphism.
Thus $X'\Ltensor_V Y'\cong U$.
The evaluation map $\mathbf{R}\Hom_V(X',L)\Ltensor_U X'\to L$
is an isomorphism for $L=X'$ by the quasi-isomorphism
$U\to\Hom_V^\bullet(X',X')$. By naturality and exactness this holds
for $L=V$ since $X'\cong N$ generates the perfect complexes.
Thus $Y'\Ltensor_U X'\cong V$. Both isomorphisms hold in the
derived categories of graded bimodules, since the maps preserve
the gradings and the bimodule actions, and since quasi-isomorphisms
can be checked on the underlying complexes.

Dualising the homotopy equivalence between $X'$ and $N$ over $V$
shows that $Y'$ is homotopy equivalent to $\Hom_V^\bullet(N,V)$.
Hence both $X'$ and $Y'$ have bounded finite-dimensional cohomology.
By Lemma~\ref{lem:projective} applied to $X'$ and $Y'$,
there are bounded complexes $X$ and $Y$ of finitely generated
graded bimodules that are projective as left and as right modules.
In the derived categories of graded bimodules, $X\cong X'$ and
$Y\cong Y'$. Under $X\cong X'\cong N$ the left action of
$u$ still corresponds to $\vartheta(u)$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}\label{prop:cancellation}
Under the hypotheses on $\Gamma$ and $\mathcal{R}$ at the beginning of this
section, let $U$ and $V$ be crossed products graded by $\Gamma$ and let
$g_1,\ldots,g_m$ be elements of $\Gamma$ acting as the identity on $\mathcal{R}$.
For $1\le i\le m$ let $u_i\in\mathcal{C}(U)_{g_i}$ and $v_i\in\mathcal{C}(V)_{g_i}$.
Suppose that there is a complex $M$ inducing a graded derived equivalence
between $\widetilde{U}$ and $\widetilde{V}$ such that the isomorphism of
Lemma~\ref{lem:centralisers} satisfies $\phi_M(1\otimes u_i)=1\otimes v_i$ for all $i$.
Then there exists a complex $X$ inducing a graded derived equivalence
between $U$ and $V$ such that $\phi_X(u_i)=v_i$ for all $i$.
\end{proposition}
\begin{proof}
Choose $M$ with terms projective as left and as right
modules by Lemma~\ref{lem:projective}.
By Lemma~\ref{lem:restriction}\textup{(iii)}, $M_1$ induces
a derived equivalence
between $\mathcal{R}\otimes_k U_1$ and $\mathcal{R}\otimes_k V_1$.
The terms of $M_1$ are projective over $\widetilde{V}_1$ since
$M_1$ is a direct summand of $M$ over $\widetilde{V}_1$ and
$\widetilde{V}$ is free as a right $\widetilde{V}_1$-module.
Likewise choose an inverse of $M$ with terms projective as right modules.
Hence the equivalence restricts to the perfect complexes and takes
the regular module $\widetilde{U}_1$ to $M_1$.
Thus $M_1$ is a tilting complex over $\widetilde{V}_1$,
as in the proof of~\cite[Theorem~6.4]{Rickard1989}.
By Lemma~\ref{lem:tilting-reduction},
$M_1\cong \mathcal{R}\otimes_k N_1$ for the tilting complex
$N_1=M_1/M_1J(\mathcal{R})$ over $V_1$.

For $g\in\Gamma$, multiplication induces an isomorphism
$M_1\otimes_{\widetilde{V}_1}\widetilde{V}_g\cong M_g$
by Lemma~\ref{lem:restriction}\textup{(i)}.
Left multiplication by a unit of $\widetilde{U}_g$ is an
isomorphism $M_1\cong M_g$ of complexes of right
$\widetilde{V}_1$-modules. Since $J(\mathcal{R})$ is $\Gamma$-invariant,
$J(\mathcal{R})\widetilde{V}_g=\widetilde{V}_gJ(\mathcal{R})$.
Reduction modulo $J(\mathcal{R})$ therefore yields
$N_1\cong N_1\otimes_{V_1}V_g$ for every $g\in\Gamma$.

Marcus~\cite[Proposition~2.1(a)]{Marcus2005} proved that a $\Gamma$-invariant
bounded complex of finitely generated projective left $V_1$-modules is tilting
if and only if the induced complex is tilting over $V$.
The calculation for right modules will
determine the images of the $u_i$.
Set $N=N_1\otimes_{V_1}V$ and $\mathcal{H}=\Hom_V^\bullet(N,N)$.
Restriction to $N_1$ induces an isomorphism
$\mathcal{H}_g\cong\Hom_{V_1}^\bullet(N_1,N_1\otimes_{V_1}V_g)$.
Thus $H^n\mathcal{H}=0$ for $n\ne0$.
Induction takes $V_1$ to $V$ and $N_1$ to $N$, whence $N$ is
tilting over $V$.

Since each homogeneous component of $\widetilde{V}$ contains a unit,
$M$ and $\widetilde{N}$ are induced from their identity components.
Thus $M_1\cong \mathcal{R}\otimes_k N_1$ extends to an isomorphism
$M\cong\widetilde{N}$ of complexes of graded right $\widetilde{V}$-modules.
The left action on $M$ induces a graded algebra isomorphism
$\widetilde{U}\to H^0\Hom_{\widetilde{V}}^\bullet(M,M)$.
To see this, apply the equivalence induced by $M_1$ in each degree
$g$ to obtain
\[
 \widetilde{U}_g\cong
 \Hom_{\widetilde{U}_1}(\widetilde{U}_1,\widetilde{U}_g)
 \cong H^0\Hom_{\widetilde{V}_1}^\bullet(M_1,M_g).
\]
The maps $M_1\to M_g$ and their homotopies extend uniquely by right
$\widetilde{V}$-linearity, and products in $\widetilde{U}$
correspond to composites of the extended maps.

Define $\Psi\colon\widetilde{\mathcal{H}}\to
\Hom_{\widetilde{V}}^\bullet(\widetilde{N},\widetilde{N})$ by
\[
 \Psi(r\otimes f_g)(s\otimes x_h)=r\,{}^g s\otimes f_g(x_h)
 \qquad (f_g\in\mathcal{H}_g,\ x_h\in N_h).
\]
In each cohomological degree a right $\widetilde{V}$-linear map of
degree $g$ in $\Gamma$ is determined by its restriction to $1\otimes N_1$.
Since $\widetilde{N}$ is induced from $\mathcal{R}\otimes_k N_1$, every
$V_1$-linear map from $N_1$ to $\mathcal{R}\otimes_k N_g$ of that cohomological
degree extends uniquely by right $\widetilde{V}$-linearity.
Expanding in a basis of $\mathcal{R}$ over $k$ yields one map $N_1\to N_g$
for each basis element. Each such map extends uniquely to an element
of $\mathcal{H}_g$. Hence $\Psi$ is bijective.
It commutes with the differentials and takes products to composites.
Since $H^0(\widetilde{\mathcal{H}})=\widetilde{H^0\mathcal{H}}$,
this gives a graded algebra isomorphism
$\widetilde{U}\to\widetilde{H^0\mathcal{H}}$.

For each $i$ define $\mu_i$ on $N$ by
$\mu_i(x\otimes v)=x\otimes v_i v$ for $x\in N_1$ and $v\in V$.
This is a right $V$-linear chain map since $v_i$ centralises $V_1$.
Write $\overline{\mu}_i$ for its class in $H^0\mathcal{H}$.
By Lemma~\ref{lem:centralisers} the maps $M_1\to M_{g_i}$ given by
left multiplication by $1\otimes u_i$ and right multiplication by
$1\otimes v_i$ agree in the derived category of right
$\widetilde{V}_1$-modules. The isomorphism $M\cong\widetilde{N}$
commutes with right multiplication by $1\otimes v_i$.
On $\mathcal{R}\otimes_k N_1$ this multiplication agrees with
$\Psi(1\otimes\mu_i)$ since $g_i$ acts as the identity on $\mathcal{R}$.
Hence the isomorphism $\widetilde{U}\to\widetilde{H^0\mathcal{H}}$
sends $1\otimes u_i$ to $1\otimes\overline{\mu}_i$.
By Lemma~\ref{lem:graded-isomorphism} there is a graded algebra
isomorphism $\vartheta\colon U\to H^0\mathcal{H}$ sending
$u_i$ to $\overline{\mu}_i$ for every $i$.

Choose $X$ and the isomorphism $X\cong N$ as in
Lemma~\ref{lem:graded-action} for this $\vartheta$.
Under this isomorphism the left action of $u_i$ corresponds to
$\overline{\mu}_i$. Restrict to right $V_1$-modules, precompose
with the inclusion of the identity component and postcompose with
the projection onto the component of degree $g_i$.
The isomorphism $X\cong N$ commutes with these inclusions and projections
and with right multiplication by $v_i$ on these components,
since every morphism of graded right $V$-modules does.
On $N_1$ the map $\mu_i$ is right multiplication by $v_i$.
Thus left multiplication by $u_i$ and right multiplication by $v_i$
agree as morphisms $X_1\to X_{g_i}$ in the derived category of right
$V_1$-modules.

They also agree in the derived category of $(U_1,V_1)$-bimodules.
To see this, tensor on the right over $V_1$ with the inverse of
$X_1$. This equivalence commutes with forgetting the left action.
By Lemma~\ref{lem:restriction}\textup{(i)},
$X_{g_i}\cong U_{g_i}\otimes_{U_1}X_1$.
Thus the equivalence takes $X_1$ and $X_{g_i}$ to $U_1$ and $U_{g_i}$, respectively.
Every morphism in the derived category between modules concentrated
in degree~$0$ is a module homomorphism.
Forgetting the left action is injective on the space of bimodule
homomorphisms $U_1\to U_{g_i}$. By Lemma~\ref{lem:centralisers},
$\phi_X(u_i)=v_i$ for all $i$.
\end{proof}

\section{Source algebras and central \texorpdfstring{$p$}{p}-subgroups}\label{sec:central}

Recall the Brauer quotient. Let $Q$ be a finite $p$-group. A \emph{$Q$-algebra} is a finite-dimensional $k$-algebra $\mathcal{A}$ with an action of $Q$ by algebra automorphisms, written $a\mapsto{}^ua$ for $u\in Q$. For subgroups $Q_1\le Q_2$ of $Q$, let $\mathcal{A}^{Q_2}$ be the subalgebra of elements of $\mathcal{A}$ fixed by $Q_2$. The relative trace map $\operatorname{Tr}_{Q_1}^{Q_2}\colon\mathcal{A}^{Q_1}\to\mathcal{A}^{Q_2}$ sends $a$ to $\sum_u{}^ua$, where $u$ runs over representatives of the cosets $uQ_1$ in $Q_2$, and its image $\mathcal{A}^{Q_2}_{Q_1}$ is an ideal of $\mathcal{A}^{Q_2}$. The \emph{Brauer quotient} of $\mathcal{A}$ is the algebra
\[
\mathcal{A}(Q)=\mathcal{A}^Q\Big/\sum_{Q_1<Q}\mathcal{A}^Q_{Q_1},
\]
where $Q_1$ runs over the proper subgroups of $Q$, and $\Br_Q^{\mathcal{A}}\colon\mathcal{A}^Q\to\mathcal{A}(Q)$ is the quotient map (see, for example,~\cite[\S 11]{Thevenaz1995}).

Throughout the rest of this section, $G$ is a normal subgroup of a finite group $A$ with $|A:G|$ prime to $p$, and $b$ is an $A$-invariant block of $kG$ with abelian defect group $D$. Keep the notation $\Gamma=A/G$, $b'$, $f$, $\Norm_G(D,f)$, $U=kAb$ and $V=k\Norm_A(D)b'$ of Section~\ref{sec:intro}, and let $\Norm_A(D,f)$ be the stabiliser of $f$ in $\Norm_A(D)$. For Theorem~\ref{thm:central}\textup{(ii)}, consider a $p$-subgroup $Q$ of $\Zent(G)$ normal in $A$. The construction gives a subgroup $F$ of $D$ containing $Q$ and two $\Gamma$-graded crossed products $\overline{U}$ and $\overline{V}$. Up to graded algebra isomorphism, $U$ and $V$ are the diagonal subalgebras of $(kF\rtimes\Gamma)\otimes_k\overline{U}$ and $(kF\rtimes\Gamma)\otimes_k\overline{V}$. The proof cancels $k(F/Q)$ from the equivalence in the hypothesis by Proposition~\ref{prop:cancellation} and then applies Lemma~\ref{lem:coefficients} with $kF$ to obtain the required equivalence.

Let $H$ be a finite group and $e$ a block of $kH$. Following~\cite[Definitions~6.3.1 and~6.3.2]{Linckelmann2018}, a \emph{Brauer pair} on $kH$ is a pair $(Q,e_Q)$ of a $p$-subgroup $Q$ of $H$ and a block $e_Q$ of $k\Cent_H(Q)$, and it is an \emph{$e$-Brauer pair} if $\Br_Q(e)e_Q=e_Q$. Brauer pairs on $kH$ are partially ordered by inclusion. By~\cite[Theorem~6.3.3]{Linckelmann2018}, for a Brauer pair $(Q,e_Q)$ on $kH$ and a subgroup $Q_1$ of $Q$ there is a unique block $e_{Q_1}$ of $k\Cent_H(Q_1)$ such that $(Q_1,e_{Q_1})\le(Q,e_Q)$. The maximal $e$-Brauer pairs are $H$-conjugate and have the defect groups of $e$ as their first entries by~\cite[Theorem~6.3.7]{Linckelmann2018}.

Let $k_0$ be the algebraic closure of $\mathbb{F}_p$ in $k$. For a block $e$ of $k_0H$, the algebra $\Zent(k_0H)e$ is local with residue field $k_0$. The class sums form bases of $\Zent(k_0H)$ and $\Zent(kH)$, and hence $\Zent(kH)e=k\otimes_{k_0}\Zent(k_0H)e$. This algebra is local since $k\otimes_{k_0}J(\Zent(k_0H)e)$ is a nilpotent ideal with quotient $k$. Thus the blocks of $kH$ are those of $k_0H$. For each such $e$, the composite $\Zent(kH)\to\Zent(kH)e\to k$ of multiplication by $e$ and the residue map extends the corresponding composite for $k_0H$. The Brauer maps, the algebra homomorphisms induced by quotient maps and the map on class sums used for block induction in~\cite[p.~87]{Navarro1998} are defined over $k_0$. Hence extension of scalars preserves defect groups, Brauer pairs, induced blocks and the relations between block idempotents and their images in quotient groups. In particular, the results on blocks and defect groups cited here from Navarro~\cite{Navarro1998} hold over $k$.

As $\Br_D(b)f=f$, the pair $(D,f)$ is a $b$-Brauer pair. By~\cite[Theorem~6.3.7]{Linckelmann2018}, the first entry of a maximal $b$-Brauer pair containing $(D,f)$ is a defect group of $b$ containing $D$. This defect group is $D$. Hence the pair is $(D,f)$ by~\cite[Theorem~6.3.3]{Linckelmann2018}. Since $k$ is algebraically closed, the index $|\Norm_G(D,f):D\Cent_G(D)|$ is prime to $p$ by~\cite[Theorem~6.7.6(v)]{Linckelmann2018}. As $D\le\Cent_G(D)$, the group $E=\Norm_G(D,f)/\Cent_G(D)$ has order prime to $p$. It acts on $D$ by conjugation. Let $F=\Cent_D(E)$ be the subgroup of fixed points of $E$ in $D$, and let $[D,E]$ be the subgroup generated by the elements ${}^xu\,u^{-1}$ with $x\in\Norm_G(D,f)$ and $u\in D$. As $D$ is abelian and $|E|$ is prime to $p$, $D=[D,E]\times F$ (see, for example,~\cite[8.4.2]{KurzweilStellmacher2004}).

As noted in Section~\ref{sec:intro}, $A=G\Norm_A(D)$, and $b'$ is $\Norm_A(D)$-invariant and the sum of the distinct $\Norm_G(D)$-conjugates of $f$. Thus $\Norm_A(D)$ permutes these conjugates, and $\Norm_A(D)=\Norm_G(D)\Norm_A(D,f)$ by the Frattini argument. Consequently $A=G\Norm_A(D,f)$, and inclusion induces an isomorphism $\Norm_A(D,f)/\Norm_G(D,f)\cong\Gamma$, since $G\cap\Norm_A(D,f)=\Norm_G(D,f)$. The group $\Norm_A(D,f)$ normalises $\Norm_G(D,f)$ and $\Cent_G(D)$. It therefore stabilises $F$ and $[D,E]$, and its normal subgroup $\Norm_G(D,f)$ acts trivially on $F$. Through the isomorphism $\Norm_A(D,f)/\Norm_G(D,f)\cong\Gamma$, conjugation by $\Norm_A(D,f)$ becomes an action of $\Gamma$ on $F$, written $t\mapsto{}^gt$, which extends linearly to $kF$.

Since $F\le D$ and $D$ is abelian, $D\le\Cent_G(F)$. For $x\in(kG)^D$, the element $\Br_F(x)$ lies in $(k\Cent_G(F))^D$, and $\Br_D(\Br_F(x))=\Br_D(x)$, as Brauer maps are projections and $\Cent_G(D)\le\Cent_G(F)$. By~\cite[Theorem~4.14]{Navarro1998} applied to $\Cent_G(F)$ with $p$-subgroup $D$ and subgroup $\Cent_G(D)$, the block $f$ induces a block $c$ of $k\Cent_G(F)$, and $c$ is the unique block with $\Br_D(c)f=f$.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:watanabe}
For $G$, $A$, $b$, $D$ and $f$ as fixed before this lemma, there is a unique map $j\colon F\to\Zent(kGb)$ with $\Br_F(j(t))c=tc$ for $t\in F$. Moreover, $j$ is a homomorphism into the group of units of $\Zent(kGb)$, and the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $j(t)=tb$ for $t\in F\cap\Zent(G)$.
\item $aj(t)a^{-1}=j({}^at)$ for $a\in\Norm_A(D,f)$ and $t\in F$.
\item $\Br_D(j(t))f=tf$ for $t\in F$.
\item $yj(t)=j({}^gt)y$ for $g\in\Gamma$, $y\in U_g$ and $t\in F$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $z\in\Zent(kGb)$ and $x\in\Cent_G(F)$, $x\Br_F(z)x^{-1}=\Br_F(xzx^{-1})=\Br_F(z)$, and hence $\Br_F(z)$ is central in $k\Cent_G(F)$. In particular, $\Br_F(b)$ is a central idempotent of $k\Cent_G(F)$, and $\Br_F(b)c$ is $0$ or $c$. Since $\Br_D(\Br_F(b)c)f=\Br_D(b)\Br_D(c)f=f$, $\Br_F(b)c=c$. Therefore the map $\gamma\colon\Zent(kGb)\to\Zent(k\Cent_G(F)c)$ sending $z$ to $\Br_F(z)c$ is an algebra homomorphism.

To see that $\gamma$ is bijective, note that by~\cite[Corollary~6.3.10]{Linckelmann2018} applied to the maximal $b$-Brauer pair $(D,f)$, the group $\Zent(D)=D$ is a defect group of $f$. Moreover, $f$ induces $b$ by~\cite[Theorem~4.14]{Navarro1998} applied to $G$ with $p$-subgroup $D$ and subgroup $\Cent_G(D)$. The stabiliser of $f$ in $\Norm_G(D)$ is $\Norm_G(D,f)$, the subgroup of $D$ fixed by $\Norm_G(D,f)$ is $F$, and $f$ induces $c$ in $\Cent_G(F)$. Watanabe~\cite[Theorem~2(ii)]{Watanabe1989} proved that $\gamma$ is an isomorphism when $k=k_0$. As $b$, $f$ and $c$ lie in the group algebras over $k_0$, the map $\gamma$ is obtained by extension of scalars from the corresponding map over $k_0$, and is therefore an isomorphism. Consequently $j(t)=\gamma^{-1}(tc)$ is the unique element of $\Zent(kGb)$ with $\Br_F(j(t))c=tc$. The map $j$ is a homomorphism into the group of units, since $t\mapsto tc$ is a homomorphism from $F$ to the group of units of $\Zent(k\Cent_G(F)c)$.

Let $t\in F\cap\Zent(G)$. Then $tb\in\Zent(kGb)$ and $\gamma(tb)=t\Br_F(b)c=tc$. This proves~(i).

Let $a\in\Norm_A(D,f)$. Conjugation by $a$ fixes $b$ and $f$, normalises $F$, $\Cent_G(F)$ and $\Cent_G(D)$, and commutes with $\Br_F$ and $\Br_D$. Hence ${}^ac$ is a block of $k\Cent_G(F)$ with $\Br_D({}^ac)f=f$, and therefore ${}^ac=c$. It follows that $aza^{-1}\in\Zent(kGb)$ and $\gamma(aza^{-1})=a\gamma(z)a^{-1}$ for $z\in\Zent(kGb)$. In particular, $\gamma(aj(t)a^{-1})=a\,tc\,a^{-1}={}^at\,c=\gamma(j({}^at))$, and~(ii) holds since $\gamma$ is injective. For $t\in F$,
\[
\Br_D(j(t))f=\Br_D\bigl(\Br_F(j(t))\bigr)\Br_D(c)f=\Br_D\bigl(\Br_F(j(t))c\bigr)f=\Br_D(tc)f=tf,
\]
because $t\in\Cent_G(D)$. This proves~(iii).

Let $g\in\Gamma$, and let $a\in\Norm_A(D,f)$ have image $g$. As every $h\in G$ and $z\in\Zent(kGb)$ satisfy $hzh^{-1}=(hb)z(h^{-1}b)=z$, it follows from~(ii) that $xj(t)x^{-1}=j({}^gt)$ for $x\in aG$ and $t\in F$. This proves~(iv) since the elements $xb$ with $x\in aG$ span $U_g$.
\end{proof}

Since $\Br_D(b)f=f$ and $b$ is a sum of primitive idempotents of $(kGb)^D$, there is a primitive idempotent $i$ of $(kGb)^D$ with $\Br_D(i)f\ne0$. Fix such an idempotent $i$. Following~\cite[Definition~6.4.1]{Linckelmann2018}, $i$ is a \emph{source idempotent} of $b$, and $S=ikGi$ is the corresponding \emph{source algebra}. Conjugation by $D$ makes $S$ a $D$-algebra with $S^{D_1}=i(kG)^{D_1}i$ for $D_1\le D$. The existence of a tensor decomposition of $S$ with factor $kF$ is attributed to Okuyama in~\cite[p.~158]{Watanabe2010}. Watanabe~\cite[Theorem~2 and its proof]{Watanabe2009} constructed such a decomposition in which the map $kF\to S$ sends $t\in F$ to $j(t)i$. This property of the map is shown only in the proof, which uses a source algebra of $c$. The proof of Proposition~\ref{prop:source} therefore applies $\Br_D$ to the elements $j(t)i-ti$ with $t\in F$.

\begin{proposition}\label{prop:source}
For $G$, $b$, $D$, $f$ and $i$ as fixed before this proposition, there is a $D$-stable subalgebra $S_0$ of $S$ with identity $i$ such that the linear map $\Xi\colon S_0\otimes_kkF\to S$ with $\Xi(s\otimes t)=sj(t)i$ for $s\in S_0$ and $t\in F$ is an algebra isomorphism.
\end{proposition}

\begin{proof}
First construct $S_0$ by a theorem of Puig~\cite[Theorem~1.8]{Puig2000}. Let $\mathcal{O}$ be a complete discrete valuation ring of characteristic zero with residue field $k$, for example the ring of Witt vectors of $k$. Reduction modulo $J(\mathcal{O})$ maps $(\mathcal{O}G)^D$ onto $(kG)^D$, because the sums of the $D$-orbits in $G$ form bases of both algebras. By lifting idempotents, there are a block $b_{\mathcal{O}}$ of $\mathcal{O}G$ with image $b$ and a primitive idempotent $i_{\mathcal{O}}$ of $(\mathcal{O}Gb_{\mathcal{O}})^D$ with image $i$. Since $\Br_D(i)f\ne0$, the conjugacy class $\delta$ of $i_{\mathcal{O}}$ under the units of $(\mathcal{O}Gb_{\mathcal{O}})^D$ is a \emph{local point} of $D$ on $\mathcal{O}Gb_{\mathcal{O}}$ as in~\cite[1.5]{Puig2000}. The corresponding \emph{local pointed group} $D_\delta$ determines the maximal $b$-Brauer pair $(D,f)$.

By~\cite[1.7.3]{Puig2000}, the \emph{hyperfocal subgroup} of $D_\delta$ is generated by the subgroups $[x,D_1]$, where $(D_1,e_1)$ runs over the $b$-Brauer pairs contained in $(D,f)$ and $x$ over the $p'$-elements of $\Norm_G(D_1,e_1)$. Let $(D_1,e_1)$ be such a pair and $x\in\Norm_G(D_1,e_1)$. Then conjugation by $x$ on $D_1$ is a morphism of the fusion system of $b$ on $D$ defined by $(D,f)$ as in~\cite[Definition~8.5.1]{Linckelmann2018}. The automorphisms of $D$ in this fusion system are induced by the elements of $\Norm_G(D,f)$. Since $k$ is algebraically closed, it is a splitting field for $f$, and so the Sylow and extension axioms hold by~\cite[Theorem~8.5.2]{Linckelmann2018}. As $D$ is abelian, every morphism of this fusion system extends to an automorphism of $D$ in the system by~\cite[Proposition~8.1.14]{Linckelmann2018}. Hence there is $y\in\Norm_G(D,f)$ with ${}^xu={}^yu$ for $u\in D_1$. Thus ${}^xu\,u^{-1}\in[D,E]$ for $u\in D_1$, and $[x,D_1]\le[D,E]$.

Consequently $[D,E]$ is a normal subgroup of $D$ containing the hyperfocal subgroup of $D_\delta$, and $F$ is a set of representatives of $D/[D,E]$. By~\cite[Theorem~1.8]{Puig2000}, the algebra $S_{\mathcal{O}}=i_{\mathcal{O}}\mathcal{O}Gi_{\mathcal{O}}$ has a $D$-stable $\mathcal{O}$-subalgebra $S_{0,\mathcal{O}}$ with identity $i_{\mathcal{O}}$ such that $S_{\mathcal{O}}=\bigoplus_{v\in F}S_{0,\mathcal{O}}\,vi_{\mathcal{O}}$. Reduction modulo $J(\mathcal{O})$ maps $S_{\mathcal{O}}$ onto $S$ with kernel $J(\mathcal{O})S_{\mathcal{O}}$. Therefore the image $S_0$ of $S_{0,\mathcal{O}}$ in $S$ is a $D$-stable subalgebra with identity $i$, and $S=\bigoplus_{v\in F}S_0\,vi$.

Next express the elements $j(t)i$ in this decomposition. For $x\in S$ write $x=\sum_{v\in F}\mu_v(x)vi$ with $\mu_v(x)\in S_0$. This defines linear maps $\mu_v\colon S\to S_0$ for $v\in F$. Since $D$ is abelian and fixes $i$, ${}^d(svi)=({}^ds)vi$ for $d\in D$, $s\in S_0$ and $v\in F$. Hence $\mu_v$ commutes with the action of $D$. In particular, $\mu_v$ maps $S^{D_1}$ to $S_0^{D_1}$ and commutes with $\operatorname{Tr}_{D_1}^D$ for $D_1\le D$, and $\mu_v(\ker\Br_D^S)\subseteq\ker\Br_D^{S_0}$.

For $t\in F$ the element $j(t)i$ lies in $S^D$, because $j(t)$ is central in $kGb$ and $i$ is fixed by $D$. Let $m_{t,v}=\mu_v(j(t)i)\in S_0^D$. The algebra $i(kG)^Di$ is local, as $i$ is primitive in $(kGb)^D$, and $\Br_D$ maps it onto $\Br_D(i)k\Cent_G(D)\Br_D(i)$. Hence $\Br_D(i)$ is primitive in $k\Cent_G(D)$, and $\Br_D(i)f=\Br_D(i)$. It follows from Lemma~\ref{lem:watanabe}(iii) that
\[
\Br_D(j(t)i-ti)=\bigl(\Br_D(j(t))f-tf\bigr)\Br_D(i)=0.
\]
By~\cite[(2.5)]{AlperinBroue1979}, the element $j(t)i-ti$ is a sum of elements $\operatorname{Tr}_{D_1}^D(x_{D_1})$ with $D_1<D$ and $x_{D_1}\in(kG)^{D_1}$. Since $j(t)i-ti=i(j(t)i-ti)i$ and $i\operatorname{Tr}_{D_1}^D(x_{D_1})i=\operatorname{Tr}_{D_1}^D(ix_{D_1}i)$, the element $j(t)i-ti$ lies in $\ker\Br_D^S$. The element $\mu_v(ti)$ is $i$ for $v=t$ and $0$ for $v\ne t$. Therefore $m_{t,t}-i$ and the elements $m_{t,v}$ with $v\ne t$ lie in $\ker\Br_D^{S_0}$.

It remains to show that the matrix $(m_{t,v})_{t,v\in F}$ is invertible. $\ker\Br_D^S\subseteq\ker\Br_D$, because $S^{D_1}\subseteq(kG)^{D_1}$ for $D_1\le D$. Since $\Br_D(i)\ne0$, the ideal $\ker\Br_D^S$ of the local algebra $S^D=i(kG)^Di$ does not contain $i$, and hence $\ker\Br_D^S\subseteq J(S^D)$. As $\ker\Br_D^{S_0}\subseteq\ker\Br_D^S$, every element of the ideal $\ker\Br_D^{S_0}$ of $S_0^D$ is nilpotent, and therefore $\ker\Br_D^{S_0}\subseteq J(S_0^D)$. It follows that $(m_{t,v})$ is congruent to the identity matrix modulo the matrices with entries in $J(S_0^D)$, which form the Jacobson radical of the algebra of matrices over $S_0^D$ indexed by $F\times F$. Consequently $(m_{t,v})$ is invertible. For $s_t\in S_0$,
\[
\Xi\Bigl(\sum_{t\in F}s_t\otimes t\Bigr)=\sum_{v\in F}\Bigl(\sum_{t\in F}s_tm_{t,v}\Bigr)vi,
\]
and $\Xi$ is bijective because $(m_{t,v})$ is invertible. Finally, $\Xi(i\otimes1)=i$, and the elements $j(t)i$ are central in $S$ with $j(t)i\,j(t')i=j(tt')i$ for $t,t'\in F$. Hence $\Xi$ is an algebra homomorphism.
\end{proof}

Let $\iota\colon kF\to\Zent(kGb)$ be the linear extension of $j$. By Lemma~\ref{lem:watanabe}, $\iota$ is an algebra homomorphism with $\iota(1)=b$. Fan and K\"ulshammer~\cite[Proposition~2.1]{FanKulshammer2007} stated a result on tensor decompositions over a complete discrete valuation ring and noted that it also holds over other rings. They applied it in~\cite[Theorem~2.2]{FanKulshammer2007} when $F\le\Zent(G)$. The next lemma follows from their proposition over $k$ for the subalgebra $\iota(kF)$ of $\Zent(kGb)$, the idempotent $i$ and the subalgebra $S_0$ of $S$.

\begin{lemma}\label{lem:full-block}
For $G$, $b$ and $\iota$ as fixed before this lemma, there is a subalgebra $\mathcal{B}$ of $kGb$ containing $b$ such that the map $\mathcal{B}\otimes_kkF\to kGb$ sending $x\otimes r$ to $x\iota(r)$ is an algebra isomorphism.
\end{lemma}

\begin{proof}
By~\cite[Theorem~6.4.6]{Linckelmann2018}, the functor sending a left $kGb$-module $N$ to the left $S$-module $iN$ is an equivalence of categories. Hence $iN\ne0$ for every simple left $kGb$-module $N$, and $kGb\,i\,kGb=kGb$. For $s\in S_0$ and $r\in kF$, $\Xi(s\otimes r)=\iota(r)s$, as $s=si$ and $\iota(r)$ is central in $kGb$. Taking $s=i$ shows that $\iota$ is injective because $\Xi$ is. As $F$ is a $p$-group, the subalgebra $\iota(kF)\cong kF$ of $\Zent(kGb)$ is split local, with residue field $k$ and identity $b$. By Proposition~\ref{prop:source}, multiplication is an algebra isomorphism from $\iota(kF)\otimes_kS_0$ onto $S$. Hence one may apply~\cite[Proposition~2.1]{FanKulshammer2007} over $k$ and obtain a subalgebra $\mathcal{B}$ of $kGb$ containing $b$ such that the multiplication map from $\iota(kF)\otimes_k\mathcal{B}$ to $kGb$ is bijective. As $\iota$ is injective and $\iota(kF)$ is central, $\mathcal{B}$ has the required property.
\end{proof}

In this paragraph and in Lemmas~\ref{lem:reconstruction} and~\ref{lem:constant-lifts}, let $\Gamma$ be a finite group acting on a finite-dimensional commutative local $k$-algebra $\mathcal{R}$ by algebra automorphisms $r\mapsto{}^gr$. For a $\Gamma$-graded algebra $W$, use the notation of Section~\ref{sec:tensor} for the diagonal subalgebra $\widetilde{W}$ of $(\mathcal{R}\rtimes\Gamma)\otimes_kW$ and its elements. Let $\varepsilon\colon\mathcal{R}\to k$ be the residue map. The map $\varepsilon_W\colon\widetilde{W}\to W$ sending $r\otimes x$ to $\varepsilon(r)x$ is a surjective $\Gamma$-graded algebra homomorphism, because $\varepsilon({}^gs)=\varepsilon(s)$ for $s\in\mathcal{R}$, and its kernel has components $J(\mathcal{R})\otimes_kW_g$.

\begin{lemma}\label{lem:reconstruction}
Let $\mathcal{R}$ be a finite-dimensional commutative local $k$-algebra on which a finite group $\Gamma$ of order prime to $p$ acts by algebra automorphisms, let $W$ be a $\Gamma$-graded crossed product and let $\rho\colon\mathcal{R}\to\Zent(W_1)$ be an algebra homomorphism. Suppose that the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $g\in\Gamma$, every unit $u$ of $W$ in $W_g$ and every $r\in\mathcal{R}$, $u\rho(r)u^{-1}=\rho({}^gr)$.
\item There is a subalgebra $\mathcal{B}$ of $W_1$ containing $1$ such that the map $\mathcal{B}\otimes_k\mathcal{R}\to W_1$ sending $x\otimes r$ to $x\rho(r)$ is bijective.
\end{enumerate}
Set $\overline{W}=W/\rho(J(\mathcal{R}))W$. Then $\overline{W}$ is a $\Gamma$-graded crossed product, and there is a $\Gamma$-graded algebra isomorphism $\Theta\colon\widetilde{\overline{W}}\to W$ such that $\Theta(r\otimes1)=\rho(r)$ for $r\in\mathcal{R}$ and the composite of $\Theta$ with the quotient map $W\to\overline{W}$ is $\varepsilon_{\overline{W}}$.
\end{lemma}

\begin{proof}
Let $I=\rho(J(\mathcal{R}))W_1$. As $\rho(J(\mathcal{R}))$ is central in $W_1$ and nilpotent, $I$ is a nilpotent ideal of $W_1$ with $I^m=\rho(J(\mathcal{R})^m)W_1$ for $m\ge1$. Since $u\rho(J(\mathcal{R}))u^{-1}=\rho(J(\mathcal{R}))$ for every homogeneous unit $u$ of $W$, the subspace $\rho(J(\mathcal{R}))W$ is a graded ideal of $W$ with component $I$ in degree $1$, and $\overline{W}$ is a $\Gamma$-graded crossed product. Write $\overline{w}$ for the image in $\overline{W}$ of $w\in W$.

First, it suffices to find an automorphism of $W_1$ and units of $W$ satisfying two identities. The bijection $\mathcal{B}\otimes_k\mathcal{R}\to W_1$ maps $\mathcal{B}\otimes_kJ(\mathcal{R})$ onto $I$. Hence $w\mapsto\overline{w}$ maps $\mathcal{B}$ isomorphically onto $\overline{W}_1$ and thus gives an algebra isomorphism
\[
\Theta_1\colon\mathcal{R}\otimes_k\overline{W}_1\to W_1,\qquad r\otimes\overline{y}\mapsto\rho(r)y\quad(y\in\mathcal{B}),
\]
with $\Theta_1(r\otimes1)=\rho(r)$ and $\overline{\Theta_1(a)}=\varepsilon_{\overline{W}}(a)$ for $a\in\mathcal{R}\otimes_k\overline{W}_1=\widetilde{\overline{W}}_1$. Fix units $u_g\in W_g$ with $u_1=1$, let $\omega(g,h)=u_gu_hu_{gh}^{-1}\in W_1$ for $g,h\in\Gamma$, and let $\overline{\omega}(g,h)$ be its image in $\overline{W}_1$. Let $\sigma_g$ be the automorphism $w\mapsto u_gwu_g^{-1}$ of $W_1$, let $\overline{\sigma}_g$ be conjugation by $1\otimes\overline{u}_g$ on $\mathcal{R}\otimes_k\overline{W}_1$, and let $\tau_g=\Theta_1\overline{\sigma}_g\Theta_1^{-1}$.

Suppose that $\psi_0$ is an automorphism of $W_1$ with $\psi_0(\rho(r))=\rho(r)$ for $r\in\mathcal{R}$ and $\psi_0(w)-w\in I$ for $w\in W_1$, and that $x_g\in W_g$ are units with $\overline{x}_g=\overline{u}_g$ such that $\vartheta=\psi_0\Theta_1$ satisfies
\begin{equation}\label{eq:two-identities}
x_g\,\vartheta(a)\,x_g^{-1}=\vartheta\bigl(\overline{\sigma}_g(a)\bigr),\qquad x_gx_h=\vartheta\bigl(1\otimes\overline{\omega}(g,h)\bigr)x_{gh}
\end{equation}
for $g,h\in\Gamma$ and $a\in\mathcal{R}\otimes_k\overline{W}_1$. Every element of $\widetilde{\overline{W}}_g$ is $a(1\otimes\overline{u}_g)$ for a unique $a\in\mathcal{R}\otimes_k\overline{W}_1$. Define $\Theta(a(1\otimes\overline{u}_g))=\vartheta(a)x_g$. This map is bijective on each component, since $W_g=W_1x_g$. For $a,a'\in\mathcal{R}\otimes_k\overline{W}_1$,
\[
a(1\otimes\overline{u}_g)\,a'(1\otimes\overline{u}_h)=a\,\overline{\sigma}_g(a')\bigl(1\otimes\overline{\omega}(g,h)\bigr)(1\otimes\overline{u}_{gh}),
\]
and by~\eqref{eq:two-identities}, $\vartheta(a)x_g\vartheta(a')x_h=\vartheta\bigl(a\,\overline{\sigma}_g(a')(1\otimes\overline{\omega}(g,h))\bigr)x_{gh}$. Hence $\Theta$ is a $\Gamma$-graded algebra isomorphism. Taking $g=h=1$ in the second identity of~\eqref{eq:two-identities} gives $x_1=1$, and therefore $\Theta(r\otimes1)=\psi_0(\rho(r))=\rho(r)$. Moreover, the image of $\Theta(a(1\otimes\overline{u}_g))$ in $\overline{W}$ is $\varepsilon_{\overline{W}}(a)\overline{u}_g=\varepsilon_{\overline{W}}(a(1\otimes\overline{u}_g))$.

The next step is to find $\psi_0$ and units $v_g$ satisfying the first identity. Let $\mathcal{K}$ be the group of automorphisms $\psi$ of $W_1$ with $\psi(\rho(r))=\rho(r)$ for $r\in\mathcal{R}$ and $\psi(w)-w\in I$ for $w\in W_1$. For a unit $y$ of $W_1$ let $\operatorname{Ad}(y)$ be the automorphism $w\mapsto ywy^{-1}$ of $W_1$, and let $\mathcal{L}$ be the subgroup of $\mathcal{K}$ of the automorphisms $\operatorname{Ad}(y)$ with $y\in1+I$. If $\psi\in\mathcal{K}$ and $y$ is a unit of $W_1$, then
\[
\psi\operatorname{Ad}(y)\psi^{-1}=\operatorname{Ad}(\psi(y)),\qquad\operatorname{Ad}(y)\psi\operatorname{Ad}(y)^{-1}=\operatorname{Ad}(y\psi(y^{-1}))\psi,\qquad y\psi(y^{-1})\in1+I.
\]
Hence $\mathcal{L}$ is normal in $\mathcal{K}$, and $\operatorname{Ad}(y)$ normalises $\mathcal{K}$ and acts trivially on $\overline{\mathcal{K}}=\mathcal{K}/\mathcal{L}$. The automorphism $\sigma_g$ maps $\rho(r)$ to $\rho({}^gr)$ and $I$ onto $I$. Therefore $\sigma_g$ normalises $\mathcal{K}$ and $\mathcal{L}$, and since $\sigma_g\sigma_h=\operatorname{Ad}(\omega(g,h))\sigma_{gh}$, the formula $(\psi\mathcal{L})^g=\sigma_g^{-1}\psi\sigma_g\mathcal{L}$ defines a right action of $\Gamma$ on $\overline{\mathcal{K}}$ by automorphisms.

The automorphism $\tau_g$ maps $\rho(r)=\Theta_1(r\otimes1)$ to $\Theta_1({}^gr\otimes1)=\rho({}^gr)$, and it induces conjugation by $\overline{u}_g$ on $W_1/I=\overline{W}_1$, as $\sigma_g$ does. Hence $\alpha_g=\sigma_g^{-1}\tau_g$ lies in $\mathcal{K}$. Moreover, $\tau_g\tau_h=\operatorname{Ad}(y)\tau_{gh}$ for $y=\Theta_1(1\otimes\overline{\omega}(g,h))$, and $\omega(g,h)y^{-1}$ lies in $1+I$. These relations give
\[
\alpha_{gh}=\sigma_h^{-1}\operatorname{Ad}\bigl(\sigma_g^{-1}(\omega(g,h)y^{-1})\bigr)\alpha_g\sigma_h\,\alpha_h,
\]
and hence $\alpha_{gh}\mathcal{L}=(\alpha_g\mathcal{L})^h\,\alpha_h\mathcal{L}$ for $g,h\in\Gamma$.

For $m\ge1$ let $\mathcal{K}_m$ be the normal subgroup of $\mathcal{K}$ of the elements $\psi$ with $\psi(w)-w\in I^m$ for all $w\in W_1$. Every $\psi\in\mathcal{K}$ satisfies $\psi(\rho(r)w)-\rho(r)w=\rho(r)(\psi(w)-w)\in I^{m+1}$ for $w\in W_1$ and $r\in J(\mathcal{R})^m$, and hence $\psi(v)-v\in I^{m+1}$ for $v\in I^m$. Sending $\psi\in\mathcal{K}_m$ to the linear map $w\mapsto\psi(w)-w+I^{m+1}$ therefore defines a homomorphism into the additive group of linear maps $W_1\to I^m/I^{m+1}$. Its kernel is $\mathcal{K}_{m+1}$. Consequently the images $\overline{\mathcal{K}}_m$ of the groups $\mathcal{K}_m$ in $\overline{\mathcal{K}}$ form a chain of normal subgroups stable under $\Gamma$, with $\overline{\mathcal{K}}_1=\overline{\mathcal{K}}$ and $\overline{\mathcal{K}}_m=1$ if $I^m=0$. The quotients $\overline{\mathcal{K}}_m/\overline{\mathcal{K}}_{m+1}$ are abelian of exponent dividing $p$.

Let $n=|\Gamma|$, which is prime to $p$, and let $\beta_g\in\overline{\mathcal{K}}_m$ for $g\in\Gamma$ be elements with $\beta_{gh}=\beta_g^h\beta_h$ for $g,h\in\Gamma$. As $\overline{\mathcal{K}}_m/\overline{\mathcal{K}}_{m+1}$ is abelian of exponent dividing $p$, there is $\beta\in\overline{\mathcal{K}}_m$ with $\beta^n\equiv\prod_{g\in\Gamma}\beta_g$ modulo $\overline{\mathcal{K}}_{m+1}$. Taking the product of the identities $\beta_{gh}=\beta_g^h\beta_h$ over $g\in\Gamma$ gives $\beta^n\equiv(\beta^h)^n\beta_h^n$ modulo $\overline{\mathcal{K}}_{m+1}$, and hence $\beta^h\beta_h\beta^{-1}\in\overline{\mathcal{K}}_{m+1}$ for $h\in\Gamma$. The elements $\beta^g\beta_g\beta^{-1}$ satisfy the same identity as the elements $\beta_g$. Starting from $\beta_g=\alpha_g\mathcal{L}$ and repeating this step gives $\psi_0\in\mathcal{K}$ with $(\psi_0\mathcal{L})^g\,\alpha_g\mathcal{L}\,(\psi_0\mathcal{L})^{-1}=\mathcal{L}$ for all $g\in\Gamma$, that is, $\sigma_g^{-1}\psi_0\tau_g\psi_0^{-1}\in\mathcal{L}$. Thus $\psi_0\tau_g\psi_0^{-1}=\sigma_g\operatorname{Ad}(y_g)$ for some $y_g\in1+I$. Let $v_g=u_gy_g$ and $\vartheta=\psi_0\Theta_1$. Then $\overline{v}_g=\overline{u}_g$, and for $a\in\mathcal{R}\otimes_k\overline{W}_1$,
\[
v_g\,\vartheta(a)\,v_g^{-1}=\psi_0\tau_g\psi_0^{-1}\vartheta(a)=\psi_0\tau_g\Theta_1(a)=\vartheta\bigl(\overline{\sigma}_g(a)\bigr).
\]

Finally, multiply the units $v_g$ by units of $\Zent(W_1)$ to obtain the second identity of~\eqref{eq:two-identities}. Let $\mathcal{Z}$ be the group of units of $\Zent(W_1)$ lying in $1+I$. Its elements have order a power of $p$, since $I$ is nilpotent, and $\Gamma$ acts on $\mathcal{Z}$ by ${}^gz=v_gzv_g^{-1}$. For $g,h\in\Gamma$ let
\[
\omega_1(g,h)=v_gv_hv_{gh}^{-1},\qquad\omega_2(g,h)=\vartheta\bigl(1\otimes\overline{\omega}(g,h)\bigr),\qquad\zeta(g,h)=\omega_2(g,h)^{-1}\omega_1(g,h).
\]
By the first identity, conjugation by $\omega_1(g,h)$ on $W_1$ equals $\vartheta\overline{\sigma}_g\overline{\sigma}_h\overline{\sigma}_{gh}^{-1}\vartheta^{-1}$, which is conjugation by $\omega_2(g,h)$. Hence $\zeta(g,h)$ is central in $W_1$. It lies in $1+I$, because $\omega_1(g,h)$ and $\omega_2(g,h)$ both have image $\overline{\omega}(g,h)$ in $\overline{W}_1$. By associativity in $W$,
\[
\omega_1(g,h)\,\omega_1(gh,l)=v_g\,\omega_1(h,l)v_g^{-1}\,\omega_1(g,hl)\qquad(g,h,l\in\Gamma).
\]
The same relation holds for $\omega_2$, as follows by applying $\vartheta$ to the corresponding relation for $\overline{\omega}$ in $\widetilde{\overline{W}}$ and using the first identity. As $\omega_1=\omega_2\zeta$ with $\zeta$ central, it follows that
\[
{}^g\zeta(h,l)\,\zeta(g,hl)=\zeta(g,h)\,\zeta(gh,l)\qquad(g,h,l\in\Gamma).
\]
Let $\xi(g)=\prod_{l\in\Gamma}\zeta(g,l)$. Taking the product of these identities over $l\in\Gamma$ gives ${}^g\xi(h)\,\xi(g)=\zeta(g,h)^n\xi(gh)$. Because $n$ is prime to $p$, the map $z\mapsto z^n$ is an automorphism of $\mathcal{Z}$ commuting with the action of $\Gamma$. Hence there are elements $\eta(g)\in\mathcal{Z}$ with $\eta(g)^n=\xi(g)$, and they satisfy $\zeta(g,h)={}^g\eta(h)\,\eta(g)\,\eta(gh)^{-1}$. The units $x_g=\eta(g)^{-1}v_g$ satisfy $\overline{x}_g=\overline{u}_g$ and the first identity of~\eqref{eq:two-identities}, as $\eta(g)$ is central in $W_1$. They also satisfy the second identity, because
\[
x_gx_h=\eta(g)^{-1}\,{}^g\eta(h)^{-1}\,\omega_2(g,h)\,\zeta(g,h)\,v_{gh}=\omega_2(g,h)\,\eta(gh)^{-1}v_{gh}=\omega_2(g,h)\,x_{gh}.
\]
This completes the proof.
\end{proof}

\begin{lemma}\label{lem:constant-lifts}
Let $\mathcal{R}$ be a finite-dimensional commutative local $k$-algebra on which a finite group $\Gamma$ acts by algebra automorphisms, let $W$ be a $\Gamma$-graded crossed product and let $g\in\Gamma$ act as the identity on $\mathcal{R}$. Suppose that $y$ is a unit of $\widetilde{W}$ of degree $g$ that commutes with $\widetilde{W}_1$ and satisfies $y^n=1$ for an integer $n$ prime to $p$. Then $y=1\otimes\varepsilon_W(y)$.
\end{lemma}

\begin{proof}
Let $x=\varepsilon_W(y)$. Since $\varepsilon_W$ is a surjective graded algebra homomorphism, $x$ is a unit of $W$ of degree $g$ commuting with $W_1$, and $x^n=1$. As $g$ acts as the identity on $\mathcal{R}$, the element $1\otimes x$ commutes with $\widetilde{W}_1=\mathcal{R}\otimes_kW_1$, and $(1\otimes x)^n=1$. Hence $z=y(1\otimes x)^{-1}$ lies in $\widetilde{W}_1$, commutes with $\widetilde{W}_1$ and with $1\otimes x$, and satisfies $\varepsilon_W(z)=1$. It follows that $z^n=y^n(1\otimes x)^{-n}=1$. Moreover, $z-1$ lies in the nilpotent ideal $J(\mathcal{R})\otimes_kW_1$ of $\widetilde{W}_1$. Hence $z^{p^m}=1+(z-1)^{p^m}=1$ for sufficiently large $m$. As $n$ is prime to $p$, it follows that $z=1$, that is, $y=1\otimes x$.
\end{proof}

\begin{theorem}\label{thm:central}
Let $G$ be a normal subgroup of a finite group $A$ with $|A:G|$ prime to $p$, and let $b$ be an $A$-invariant block of $kG$ with abelian defect group $D$ and Brauer correspondent $b'$. Suppose that $Q$ is a $p$-subgroup of $\Zent(G)$ normal in $A$, and let $\pi\colon kA\to k(A/Q)$ be the algebra homomorphism induced by the quotient map $A\to A/Q$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The idempotent $\pi(b)$ is an $A/Q$-invariant block of $k(G/Q)$ with defect group $D/Q$, and $\Norm_{A/Q}(D/Q)=\Norm_A(D)/Q$. Moreover, $\Br_{D/Q}(\pi(x))=\pi(\Br_D(x))$ for $x\in(kA)^D$, and $\pi(b')$ is the Brauer correspondent of $\pi(b)$.
\item Suppose that there is an $(A/Q)/(G/Q)$-graded derived equivalence between $k(A/Q)\pi(b)$ and $k\Norm_{A/Q}(D/Q)\pi(b')$ compatible with the Brauer map. Then there is an $A/G$-graded derived equivalence between $kAb$ and $k\Norm_A(D)b'$ compatible with the Brauer map.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) By~\cite[Theorem~6.2.6(i)]{Linckelmann2018}, the normal $p$-subgroup $Q$ of $G$ lies in $D$. Hence $\Norm_{A/Q}(D/Q)=\Norm_A(D)/Q$ and $\Norm_{G/Q}(D/Q)=\Norm_G(D)/Q$. As $Q$ is central in $G$, the kernel $J(kQ)kG$ of $\pi$ on $kG$ is a nilpotent ideal, and $\pi$ maps the blocks of $kG$ to nonzero orthogonal central idempotents of $k(G/Q)$ with sum $1$. Following~\cite[pp.~198--199]{Navarro1998}, a block $e$ of $kG$ \emph{dominates} the blocks of $k(G/Q)$ whose sum is $\pi(e)$. By~\cite[Theorem~9.10]{Navarro1998} applied to $G$ and $Q$ with $G/\Cent_G(Q)=1$, exactly one block of $k(G/Q)$ is dominated by $b$, and this block has defect group $D/Q$. Hence $\pi(b)$ is that block, and it is $A/Q$-invariant because $b$ is $A$-invariant.

Let $x=\sum_{a\in A}x_aa\in(kA)^D$. If $aQ\in\Cent_{A/Q}(D/Q)$, then $D$ acts on the coset $aQ$ by conjugation, the coefficients $x_{a'}$ are constant on the $D$-orbits in $aQ$, and the orbits of length greater than $1$ have length divisible by $p$. Hence the coefficient of $aQ$ in $\pi(x)$ is the sum of the coefficients $x_{a'}$ with $a'\in aQ\cap\Cent_A(D)$. As the cosets $aQ$ outside $\Cent_{A/Q}(D/Q)$ do not intersect $\Cent_A(D)$, this proves $\Br_{D/Q}(\pi(x))=\pi(\Br_D(x))$. In particular, $\Br_{D/Q}(\pi(b))=\pi(\Br_D(b))=\pi(b')$. Thus $\pi(b')$ is the Brauer correspondent of $\pi(b)$. This proves~(i).

(ii) First describe $U$, $V$, $\pi(U)$ and $\pi(V)$ by means of $kF$. Since $Q\le D\cap\Zent(G)$, the group $\Norm_G(D,f)$ centralises $Q$, and hence $Q\le F$. As $Q$ is normal in $A$, the action of $\Gamma$ on $F$ stabilises $Q$, and $\Gamma$ acts on $k(F/Q)=kF/J(kQ)kF$. For a $\Gamma$-graded algebra $W$, write $\Delta((kF\rtimes\Gamma)\otimes_kW)$ and $\Delta((k(F/Q)\rtimes\Gamma)\otimes_kW)$ for the algebra $\widetilde{W}$ with $\mathcal{R}=kF$ and with $\mathcal{R}=k(F/Q)$. The hypotheses of this section hold for $\Norm_G(D)$, $\Norm_A(D)$ and $b'$ in place of $G$, $A$ and $b$, with the same $f$, $E$, $F$ and action of $\Gamma$ on $F$, because $\Br_D(b')=b'$ and $\Norm_{\Norm_G(D)}(D,f)=\Norm_G(D,f)$. Let $\iota'\colon kF\to\Zent(k\Norm_G(D)b')$ be the map $\iota$ for $b'$ in place of $b$.

By Lemma~\ref{lem:watanabe}\textup{(iv)}, $u\iota(r)u^{-1}=\iota({}^gr)$ for $g\in\Gamma$, every unit $u$ of $U$ of degree $g$ and $r\in kF$. Likewise $u\iota'(r)u^{-1}=\iota'({}^gr)$ for every unit $u$ of $V$ of degree $g$. Set $\overline{U}=U/\iota(J(kF))U$ and $\overline{V}=V/\iota'(J(kF))V$. By Lemmas~\ref{lem:full-block} and~\ref{lem:reconstruction} with $\mathcal{R}=kF$, the algebras $\overline{U}$ and $\overline{V}$ are $\Gamma$-graded crossed products. Moreover, there are $\Gamma$-graded algebra isomorphisms
\[
\Theta_U\colon\Delta((kF\rtimes\Gamma)\otimes_k\overline{U})\to U,\qquad\Theta_V\colon\Delta((kF\rtimes\Gamma)\otimes_k\overline{V})\to V
\]
with $\Theta_U(r\otimes1)=\iota(r)$ and $\Theta_V(r\otimes1)=\iota'(r)$ for $r\in kF$, and such that the composite of $\Theta_U$ with the quotient map $U\to\overline{U}$ is $\varepsilon_{\overline{U}}$ and the composite of $\Theta_V$ with the quotient map $V\to\overline{V}$ is $\varepsilon_{\overline{V}}$.

By Lemma~\ref{lem:watanabe}(i), $\iota(q)=qb$ and $\iota'(q)=qb'$ for $q\in Q$. Hence the kernel $J(kQ)U$ of $\pi$ on $U$ equals $\iota(J(kQ))U$, and $\Theta_U^{-1}$ maps it onto the ideal of $\Delta((kF\rtimes\Gamma)\otimes_k\overline{U})$ with components $J(kQ)kF\otimes_k\overline{U}_g$. Consequently $\Theta_U$ induces a $\Gamma$-graded algebra isomorphism $\Theta_U^\pi\colon\Delta((k(F/Q)\rtimes\Gamma)\otimes_k\overline{U})\to\pi(U)$ with $\Theta_U^\pi(\pi(r)\otimes x)=\pi(\Theta_U(r\otimes x))$ for $r\in kF$, $g\in\Gamma$ and $x\in\overline{U}_g$. Likewise, $\Theta_V$ induces a $\Gamma$-graded algebra isomorphism $\Theta_V^\pi\colon\Delta((k(F/Q)\rtimes\Gamma)\otimes_k\overline{V})\to\pi(V)$. By part~(i), $\pi(U)=k(A/Q)\pi(b)$ and $\pi(V)=k\Norm_{A/Q}(D/Q)\pi(b')$, graded by $\Gamma$ via the isomorphism $(A/Q)/(G/Q)\to\Gamma$ sending $(aQ)(G/Q)$ to $aG$.

Next choose units of order prime to $p$ in homogeneous components of $\mathcal{C}(U)$ and $\mathcal{C}(V)$. Let $L$ be the subgroup of elements of $A$ acting on $kGb$ by inner automorphisms, as in Lemma~\ref{lem:units}. For each $g\in L/G$ write $n_g$ for the order of $g$. Then $n_g$ is prime to $p$ since it divides $|A:G|$. By Lemma~\ref{lem:units}\textup{(ii)}, there is a unit $w_g$ of $U$ in $\mathcal{C}(U)_g$ with $w_g^{n_g}=b$. As noted before Definition~\ref{def:compatible}, $\Br_D$ restricts to a $\Gamma$-graded algebra homomorphism from $\mathcal{C}(U)$ to $\mathcal{C}(V)$ sending $b$ to $b'$. Hence $z_g=\Br_D(w_g)$ is a unit in $\mathcal{C}(V)_g$ with $z_g^{n_g}=b'$.

The element $g$ acts as the identity on $kF$, since $\iota({}^gr)=w_g\iota(r)w_g^{-1}=\iota(r)$ for $r\in kF$ and $\iota$ is injective by Lemma~\ref{lem:full-block}. Let $\overline{w}_g\in\overline{U}_g$ and $\overline{z}_g\in\overline{V}_g$ be the images of $w_g$ and $z_g$. Then $\overline{w}_g$ and $\overline{z}_g$ are units in $\mathcal{C}(\overline{U})_g$ and $\mathcal{C}(\overline{V})_g$, as the quotient maps are surjective graded algebra homomorphisms. The elements $\Theta_U^{-1}(w_g)$ and $\Theta_V^{-1}(z_g)$ have degree $g$ and $n_g$th power $1$, and they commute with $\Theta_U^{-1}(U_1)$ and $\Theta_V^{-1}(V_1)$, respectively. $\varepsilon_{\overline{U}}(\Theta_U^{-1}(w_g))=\overline{w}_g$ and $\varepsilon_{\overline{V}}(\Theta_V^{-1}(z_g))=\overline{z}_g$. By Lemma~\ref{lem:constant-lifts} with $\mathcal{R}=kF$ applied to $\Theta_U^{-1}(w_g)$ and $\Theta_V^{-1}(z_g)$, $w_g=\Theta_U(1\otimes\overline{w}_g)$ and $z_g=\Theta_V(1\otimes\overline{z}_g)$. In particular, $\pi(w_g)=\Theta_U^\pi(1\otimes\overline{w}_g)$ and $\pi(z_g)=\Theta_V^\pi(1\otimes\overline{z}_g)$.

Let $N$ be a complex inducing an $(A/Q)/(G/Q)$-graded derived equivalence between $\pi(U)$ and $\pi(V)$ compatible with the Brauer map, and let $g\in L/G$. As $\phi_N$ is a graded algebra isomorphism, $\phi_N(\pi(w_g))$ is a unit in $\mathcal{C}(\pi(V))_g$ whose $n_g$th power is $\pi(b')$. By part~(i), $\Br_{D/Q}(\pi(w_g))=\pi(z_g)$. Since $\overline{\phi}_N=\overline{\Br}_{D/Q}$, the units $\phi_N(\pi(w_g))$ and $\pi(z_g)$ have the same image in $\overline{\mathcal{C}}(\pi(V))$. The centre of $\pi(V)_1=k\Norm_{G/Q}(D/Q)\pi(b')$ is local, as $\pi(b')$ is a block. By Lemma~\ref{lem:radical}(iii), $\phi_N(\pi(w_g))=\pi(z_g)$.

By Lemma~\ref{lem:twist-compose}\textup{(i)}, the complex $M={}_{\Theta_U^\pi}N_{\Theta_V^\pi}$ induces a $\Gamma$-graded derived equivalence between $\Delta((k(F/Q)\rtimes\Gamma)\otimes_k\overline{U})$ and $\Delta((k(F/Q)\rtimes\Gamma)\otimes_k\overline{V})$, and $\phi_M=(\Theta_V^\pi)^{-1}\circ\phi_N\circ\Theta_U^\pi$. As $\phi_N(\pi(w_g))=\pi(z_g)$, $\pi(w_g)=\Theta_U^\pi(1\otimes\overline{w}_g)$ and $\pi(z_g)=\Theta_V^\pi(1\otimes\overline{z}_g)$, $\phi_M(1\otimes\overline{w}_g)=1\otimes\overline{z}_g$ for $g\in L/G$. Each $g\in L/G$ acts as the identity on $k(F/Q)$, because it does on $kF$. Apply Proposition~\ref{prop:cancellation} with $\mathcal{R}=k(F/Q)$ to the units $\overline{w}_g$ and $\overline{z}_g$ for $g\in L/G$. Thus there is a complex $X_0$ inducing a $\Gamma$-graded derived equivalence between $\overline{U}$ and $\overline{V}$ with $\phi_{X_0}(\overline{w}_g)=\overline{z}_g$ for $g\in L/G$.

By Lemma~\ref{lem:coefficients} with $\mathcal{R}=kF$, the complex $\widetilde{X_0}=\Delta((kF\rtimes\Gamma)\otimes_kX_0)$ induces one between $\Delta((kF\rtimes\Gamma)\otimes_k\overline{U})$ and $\Delta((kF\rtimes\Gamma)\otimes_k\overline{V})$. Moreover, $\phi_{\widetilde{X_0}}(1\otimes\overline{w}_g)=1\otimes\overline{z}_g$ for $g\in L/G$. By Lemma~\ref{lem:twist-compose}\textup{(i)}, the complex $X={}_{\Theta_U^{-1}}\bigl(\widetilde{X_0}\bigr)_{\Theta_V^{-1}}$ induces a $\Gamma$-graded derived equivalence between $U$ and $V$, and $\phi_X=\Theta_V\circ\phi_{\widetilde{X_0}}\circ\Theta_U^{-1}$. Hence $\phi_X(w_g)=z_g=\Br_D(w_g)$ for $g\in L/G$.

It remains to show that $\overline{\phi}_X=\overline{\Br}_D$. Since $\phi_X(w_g)=\Br_D(w_g)$ for $g\in L/G$, the maps $\overline{\phi}_X$ and $\overline{\Br}_D$ agree on the images of the elements $w_g$. These images span $\overline{\mathcal{C}}(U)$ by Lemma~\ref{lem:units}\textup{(ii)} and~\textup{(iii)}. Hence $\overline{\phi}_X=\overline{\Br}_D$, and the equivalence induced by $X$ is compatible with the Brauer map.
\end{proof}

\section{Normal subgroups of index a power of \texorpdfstring{$p$}{p}}\label{sec:power}

Throughout this section, let $C$ and $G$ be normal subgroups of a finite group $A$ with $C\le G$. Suppose that $G/C$ is a $p$-group and that $|A:G|$ is prime to $p$. Write $\Gamma=A/G$. Let $b$ be a block of $kG$ with abelian defect group $D$ and let $b_C$ be an $A$-invariant block of $kC$ covered by $b$. By the Schur--Zassenhaus theorem, $G/C$ has a complement $K/C$ in $A/C$. Inclusion induces an isomorphism $K/C\to\Gamma$.

By~\cite[Proposition~6.8.11]{Linckelmann2018}, $b=b_C$ and $G=CD$, and $D_0=D\cap C$ is a defect group of $b_C$. Thus $b$ is $A$-invariant and $b_C'=\Br_{D_0}(b_C)$. By Dedekind's modular law, $H=D(H\cap C)$ for every subgroup $H$ of $G$ containing $D$. Let $Q_1\le Q\le D$ and $x\in(kA)^Q$. Since $D$ is abelian, $Q$ normalises $\Cent_A(Q_1)$ and fixes $\Br_{Q_1}(x)$. As Brauer maps are projections and $\Cent_A(Q)\le\Cent_A(Q_1)$, $\Br_Q(\Br_{Q_1}(x))=\Br_Q(x)$.

Fix a maximal $b$-Brauer pair $(D,f)$. The hypotheses of Section~\ref{sec:central} hold for $G$, $A$, $b$, $D$ and $f$. Use the action of $\Gamma$ on $F$ and the notation $E=\Norm_G(D,f)/\Cent_G(D)$, $[D,E]$ and $F=\Cent_D(E)=\Cent_D(\Norm_G(D,f))$ defined there. For a block $e$ of the group algebra of a finite group, every $e$-Brauer pair whose first entry is a defect group of $e$ is maximal by~\cite[Theorems~6.3.3 and~6.3.7]{Linckelmann2018}. Let $f_0$ be the block of $k\Cent_G(D_0)$ with $(D_0,f_0)\le(D,f)$, and let $F_0=\Cent_{D_0}(\Norm_C(D_0,f_0))$. For $H\in\{C,G,A,K\}$ write $\widehat{H}=\Norm_H(D_0)$. Denote by $\widehat{b}$ the idempotent $b_C'$ of $k\widehat{G}$. Proposition~\ref{prop:power} gives an equivalence as in condition~\eqref{eq:condition} for $b$ and $A$ from such equivalences for $b_C$ and $K$ and for $\widehat{b}$ and $\widehat{A}$.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:power-pairs}
Let $C$, $G$, $A$, $b$, $b_C$, $K$ and $(D,f)$ be as fixed at the beginning of this section. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The block $f_0$ is $D$-invariant with $\Br_D(f_0)f=f$, lies in $k\Cent_C(D_0)$ and is a block of this algebra. Moreover, $(D_0,f_0)$ is a maximal $b_C$-Brauer pair.
\item $\Norm_G(D_0,f_0)=\Norm_G(D,f)\Cent_G(D_0)=D\Norm_C(D_0,f_0)$. Moreover, $F_0=F\cap D_0$, $D=FD_0$ and $G=CF$, and inclusion induces an isomorphism $F/F_0\to G/C$.
\item $K=C\Norm_K(D_0,f_0)$, and the group $\Norm_A(D,f)$ normalises $D_0$, $F$ and $F_0$ and fixes $f_0$. Moreover, if $a\in\Norm_A(D,f)$ and $a_1\in\Norm_K(D_0,f_0)$ have the same image in $\Gamma$, then $ata^{-1}=a_1ta_1^{-1}$ for $t\in F_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Koshitani and K\"ulshammer~\cite{KoshitaniKulshammer1996} showed in the proof of their theorem that $f_0$ lies in $k\Cent_C(D_0)$ and covers a $\Cent_G(D_0)$-invariant block of $k\Cent_C(D_0)$ that forms a maximal $b_C$-Brauer pair with $D_0$. Eaton and Livesey~\cite[Proposition~2.5 and its proof]{EatonLivesey2024} noted that these facts hold without assuming that $G$ splits over $C$, and derived the equalities for $\Norm_G(D_0,f_0)$ in~(ii). The first equality follows from results of Alperin and Brou\'e~\cite[Propositions~4.21 and~4.24]{AlperinBroue1979}, and the argument proceeds as in the proof of~\cite[Proposition~4.16]{AlperinBroue1979}. Since parts~(i) and~(ii) contain further assertions, the proof below treats the whole lemma, using relative traces for~(i). By~\cite[Proposition~6.3.4]{Linckelmann2018} applied to the normal subgroup $D_0$ of $D$, the block $f_0$ is $D$-invariant and $\Br_D(f_0)f=f$. As $D\le\Cent_G(D_0)$, $\Cent_G(D_0)=D\Cent_C(D_0)$, and so $\Cent_G(D_0)/\Cent_C(D_0)$ is a $p$-group. Let $f_1$ be a block of $k\Cent_C(D_0)$ with $f_0f_1\ne0$, and let $H$ be its stabiliser in $\Cent_G(D_0)$. By~\cite[Proposition~6.8.11]{Linckelmann2018}, $f_0$ is the sum of the distinct $\Cent_G(D_0)$-conjugates of $f_1$. As $\Cent_G(D_0)=DH$, $f_0=\operatorname{Tr}_{H\cap D}^D(f_1)$. If $H\cap D<D$, then $\Br_D(f_0)=0$ by~\cite[(2.5)]{AlperinBroue1979}, contrary to $\Br_D(f_0)f=f$. Hence $H=\Cent_G(D_0)$, and $f_0=f_1$. By~\cite[Proposition~6.3.6]{Linckelmann2018}, $(D_0,f_0)$ is a $b$-Brauer pair, that is, $\Br_{D_0}(b_C)f_0=f_0$. Thus $(D_0,f_0)$ is a $b_C$-Brauer pair, maximal as $D_0$ is a defect group of $b_C$. This proves~(i).

The group $\Cent_G(D_0)$ normalises $D_0=D\cap C$ and fixes $f_0$, and so does $\Norm_G(D,f)$ by the uniqueness in~\cite[Theorem~6.3.3]{Linckelmann2018}. Hence $\Norm_G(D,f)\Cent_G(D_0)\le\Norm_G(D_0,f_0)$. By~\cite[Corollary~6.3.12]{Linckelmann2018}, $D$ is a defect group of $f_0$ as a block of $k\Cent_G(D_0)$. As $\Cent_{\Cent_G(D_0)}(D)=\Cent_G(D)$ and $\Br_D(f_0)f=f$, the pair $(D,f)$ is a maximal $f_0$-Brauer pair on $k\Cent_G(D_0)$. Let $x\in\Norm_G(D_0,f_0)$. Since $x$ normalises $\Cent_G(D_0)$ and fixes $f_0$, the pair ${}^x(D,f)$ is also a maximal $f_0$-Brauer pair. By~\cite[Theorem~6.3.7]{Linckelmann2018}, there is $z\in\Cent_G(D_0)$ with ${}^{zx}(D,f)=(D,f)$. It follows that $x\in\Cent_G(D_0)\Norm_G(D,f)$. Thus $\Norm_G(D_0,f_0)=\Norm_G(D,f)\Cent_G(D_0)$, and $\Norm_G(D_0,f_0)=D\Norm_C(D_0,f_0)$ as $D\le\Cent_G(D_0)$. Since $D$ and $\Cent_G(D_0)$ centralise $D_0$, the groups $\Norm_G(D,f)$ and $\Norm_C(D_0,f_0)$ induce the same automorphisms of $D_0$ as $\Norm_G(D_0,f_0)$. Hence $F\cap D_0=\Cent_{D_0}(\Norm_G(D,f))=F_0$. As noted in Section~\ref{sec:central}, $D=[D,E]\times F$. Moreover, $[D,E]\le D\cap C=D_0$, since $G/C\cong D/D_0$ is abelian. Thus $D=FD_0$ and $G=CD=CF$. Finally, $F\cap C=F\cap D_0=F_0$, and inclusion induces an isomorphism $F/F_0\to FC/C=G/C$. This proves~(ii).

By~(i) and~\cite[Theorem~6.3.7]{Linckelmann2018}, the maximal $b_C$-Brauer pairs are the $C$-conjugates of $(D_0,f_0)$. As $K$ normalises $C$ and fixes $b_C$, it permutes these pairs, and so $K=C\Norm_K(D_0,f_0)$ by the Frattini argument. An element $a$ of $\Norm_A(D,f)$ normalises $C$, $D$ and $\Norm_G(D,f)=G\cap\Norm_A(D,f)$, and hence $D_0$, $F$ and $F_0=F\cap D_0$. It fixes $f_0$ by the uniqueness in~\cite[Theorem~6.3.3]{Linckelmann2018}, as conjugation by $a$ preserves Brauer pairs on $kG$ and their inclusion. Let $a_1\in\Norm_K(D_0,f_0)$ have the same image in $\Gamma$ as $a$. Then $h=a_1a^{-1}$ lies in $\Norm_G(D_0,f_0)$, which is $D\Norm_C(D_0,f_0)$ by~(ii) and centralises $F_0$. As $ata^{-1}\in F_0$ for $t\in F_0$, $a_1ta_1^{-1}=h\,ata^{-1}\,h^{-1}=ata^{-1}$. This proves~(iii).
\end{proof}

\Needspace{25\baselineskip}
\begin{lemma}\label{lem:power-normaliser}
Let $C$, $G$, $A$, $b$, $b_C$, $K$ and $(D,f)$ be as fixed at the beginning of this section. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\widehat{G}=D\widehat{C}$, and $\widehat{C}$ and $\widehat{G}$ are normal in $\widehat{A}$. Moreover, inclusion induces isomorphisms from $\widehat{A}/\widehat{G}$ and $\widehat{K}/\widehat{C}$ onto $\Gamma$. Consequently, $\widehat{K}/\widehat{C}$ is a complement of $\widehat{G}/\widehat{C}$ in $\widehat{A}/\widehat{C}$.
\item The idempotent $\widehat{b}$ is an $\widehat{A}$-invariant block of $k\widehat{G}$ with defect group $D$ and maximal $\widehat{b}$-Brauer pair $(D,f)$, and $b'=\Br_D(\widehat{b})$ is its Brauer correspondent in $\Norm_{\widehat{G}}(D)=\Norm_G(D)$. Moreover, $\Norm_{\widehat{A}}(D)=\Norm_A(D)$ and $\Norm_{\widehat{A}}(D,f)=\Norm_A(D,f)$.
\item The group $\widehat{G}/\widehat{C}$ is a $p$-group, $|\widehat{A}:\widehat{G}|$ is prime to $p$, and $b_C'$ is an $\widehat{A}$-invariant block of $k\widehat{C}$ covered by $\widehat{b}$. Moreover, $D\cap\widehat{C}=D_0$, $\Cent_D(\Norm_{\widehat{G}}(D,f))=F$, $\Cent_{D_0}(\Norm_{\widehat{C}}(D_0,f_0))=F_0$ and $(D_0,f_0)\le(D,f)$ as Brauer pairs on $k\widehat{G}$.
\end{enumerate}
\end{lemma}

\begin{proof}
As $D\le\widehat{G}$, $\widehat{G}=D\widehat{C}$. The groups $\widehat{C}=C\cap\widehat{A}$ and $\widehat{G}=G\cap\widehat{A}$ are normal in $\widehat{A}$, and $\Norm_A(D)$ normalises $D\cap C=D_0$. Since $A=G\Norm_A(D)$, $A=G\widehat{A}$, and $K=C\Norm_K(D_0,f_0)=C\widehat{K}$ by Lemma~\ref{lem:power-pairs}\textup{(iii)}. The inclusions of $\widehat{A}$ and $\widehat{K}$ in $A$ therefore induce the isomorphisms in~(i) because $\widehat{A}\cap G=\widehat{G}$ and $\widehat{K}\cap G=\widehat{C}$. In particular, $\widehat{A}=\widehat{G}\,\widehat{K}$ and $\widehat{G}\cap\widehat{K}=\widehat{C}$. Thus $\widehat{K}/\widehat{C}$ is a complement of $\widehat{G}/\widehat{C}$ in $\widehat{A}/\widehat{C}$. This proves~(i).

The group $\widehat{A}$ normalises $C$ and $D_0$ and fixes $b_C$, and conjugation by $\widehat{A}$ commutes with $\Br_{D_0}$. Hence $b_C'$ is $\widehat{A}$-invariant. As $\widehat{G}/\widehat{C}\cong D/D_0$ is a $p$-group by~(i), it follows from~\cite[Proposition~6.8.11]{Linckelmann2018} that $\widehat{b}$ is a block of $k\widehat{G}$ and that a defect group $Q$ of $\widehat{b}$ satisfies $\widehat{G}=\widehat{C}Q$, with $Q\cap\widehat{C}$ a defect group of $b_C'$. Since $D_0$ is a defect group of $b_C'$, $|Q|=|D_0||\widehat{G}:\widehat{C}|=|D|$. Moreover, $\Br_D(\widehat{b})=\Br_D(\Br_{D_0}(b))=\Br_D(b)=b'$ is nonzero. By~\cite[Theorem~6.2.1(ii)]{Linckelmann2018}, $D$ is therefore contained in a defect group of $\widehat{b}$, which is $D$ itself because $|Q|=|D|$. Since $\Norm_A(D)$ normalises $D_0$, $\Norm_{\widehat{A}}(D)=\Norm_A(D)$, $\Norm_{\widehat{A}}(D,f)=\Norm_A(D,f)$ and $\Norm_{\widehat{G}}(D)=\Norm_G(D)$, and $b'=\Br_D(\widehat{b})$ is the Brauer correspondent of $\widehat{b}$. As $\Cent_{\widehat{G}}(D)=\Cent_G(D)$ and $\Br_D(\widehat{b})f=\Br_D(b)f=f$, the pair $(D,f)$ is a $\widehat{b}$-Brauer pair, maximal as $D$ is a defect group of $\widehat{b}$. This proves~(ii).

As $\widehat{G}=D\widehat{C}$ and $|\widehat{A}:\widehat{G}|=|\Gamma|$ by~(i), the group $\widehat{G}/\widehat{C}$ is a $p$-group and $|\widehat{A}:\widehat{G}|$ is prime to $p$. By~(ii), the idempotent $b_C'=\widehat{b}$ is $\widehat{A}$-invariant, and $\widehat{b}$ covers the block $b_C'$ of $k\widehat{C}$, as $\widehat{b}b_C'=b_C'\ne0$. Moreover, $D\cap\widehat{C}=D\cap C=D_0$. As $\Cent_{\widehat{G}}(D_0)=\Cent_G(D_0)$ and $\Cent_{\widehat{G}}(D)=\Cent_G(D)$, the block $f_0$ of $k\Cent_{\widehat{G}}(D_0)$ is $D$-invariant with $\Br_D(f_0)f=f$, and so $(D_0,f_0)\le(D,f)$ on $k\widehat{G}$ by the criterion of~\cite[Proposition~6.3.4]{Linckelmann2018} for the normal subgroup $D_0$ of $D$. Finally, $\Norm_{\widehat{G}}(D,f)=\Norm_G(D,f)$ and $\Norm_{\widehat{C}}(D_0,f_0)=\Norm_C(D_0,f_0)$, as $\Norm_G(D)\le\widehat{G}$ and $\Norm_C(D_0,f_0)\le\Norm_C(D_0)=\widehat{C}$. Hence $\Cent_D(\Norm_{\widehat{G}}(D,f))=F$ and $\Cent_{D_0}(\Norm_{\widehat{C}}(D_0,f_0))=F_0$. This proves~(iii).
\end{proof}

By Lemma~\ref{lem:power-pairs}\textup{(i)}, the results of Section~\ref{sec:central} also apply to the block $b_C$ of $kC$ and the maximal $b_C$-Brauer pair $(D_0,f_0)$, with $K$, $K/C$ and $F_0$ in place of $A$, $\Gamma$ and $F$, respectively. Let $c$ be the unique block of $k\Cent_G(F)$ with $\Br_D(c)f=f$ and let $c_0$ be the unique block of $k\Cent_C(F_0)$ with $\Br_{D_0}(c_0)f_0=f_0$. By Lemma~\ref{lem:power-pairs}\textup{(iii)}, $F_0$ is $\Gamma$-invariant, and the action of $\Gamma$ on $F_0$ defined in Section~\ref{sec:central} through $\Norm_K(D_0,f_0)$ is the restriction of the action on $F$. For a $\Gamma$-graded algebra $W$ and $\mathcal{R}\in\{kF,kF_0\}$, write $\Delta((\mathcal{R}\rtimes\Gamma)\otimes_kW)$ for the diagonal subalgebra $\widetilde{W}$ and use the notation of Section~\ref{sec:tensor} for its elements. Denote by $\Delta((\mathcal{R}\rtimes\Gamma)\otimes_kX)$ the complex $\widetilde{X}$ attached to a complex $X$ of $\Gamma$-graded bimodules. Since the actions agree on $F_0$, the diagonal subalgebra for $kF_0$ is contained in that for $kF$. Through the isomorphism $K/C\to\Gamma$, the algebra $kKb_C$ is a $\Gamma$-graded subalgebra of $kAb$.

\begin{lemma}\label{lem:power-centre}
Let $C$, $G$, $A$, $b$, $b_C$, $K$ and $(D,f)$ be as fixed before this lemma, and let $j\colon F\to\Zent(kGb)$ and $j_0\colon F_0\to\Zent(kCb_C)$ be the maps of Lemma~\ref{lem:watanabe} for $b$ and for $b_C$, with linear extensions $\iota\colon kF\to\Zent(kGb)$ and $\iota_0\colon kF_0\to\Zent(kCb_C)$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $t\in F$, the unit $j(t)$ lies in $t\,kCb_C$. Moreover, $j(t)=j_0(t)$ for $t\in F_0$.
\item Let $W$ be a $\Gamma$-graded crossed product and let $\theta\colon\Delta((kF_0\rtimes\Gamma)\otimes_kW)\to kKb_C$ be a $\Gamma$-graded algebra isomorphism. Suppose that $\theta(r\otimes1)=\iota_0(r)$ for $r\in kF_0$, and let $\Theta\colon\Delta((kF\rtimes\Gamma)\otimes_kW)\to kAb$ be the linear map with $\Theta(r\otimes w)=\iota(r)\theta(1\otimes w)$ for $r\in kF$ and homogeneous $w\in W$. Then $\Theta$ is a $\Gamma$-graded algebra isomorphism extending $\theta$.
\end{enumerate}
\end{lemma}

\begin{proof}
When $D_0$ has a complement $R$ in $D$, Koshitani and K\"ulshammer~\cite{KoshitaniKulshammer1996} showed that $kGb\cong kR\otimes_kkCb_C$. The proof adapts their argument, with $F$ in place of $R$, to show that $j(t)\in t\,kCb_C$ for $t\in F$. By Lemma~\ref{lem:power-pairs}\textup{(ii)}, $G=CF$. Hence $\Cent_G(F)=F\Cent_C(F)$ by Dedekind's modular law. As the blocks of $k\Cent_C(F)$ sum to $1$, there is such a block $e$ with $ce\ne0$. Since $F$ is central in $\Cent_G(F)$, the block $e$ is $\Cent_G(F)$-invariant. The quotient $\Cent_G(F)/\Cent_C(F)$ is a $p$-group. Thus $c=e\in k\Cent_C(F)$ by~\cite[Proposition~6.8.11]{Linckelmann2018}. The algebra $kG$ is the direct sum of the subspaces $x\,kC$, with $x$ running over representatives of the cosets of $C$ in $G$. Since $G/C$ is abelian, conjugation by elements of $G$ preserves each of these subspaces, and so does multiplication by $b=b_C\in kC$. Hence the components of an element of $\Zent(kGb)$ in these subspaces lie in $\Zent(kGb)$. Let $t\in F$, and let $z$ be the component of $j(t)$ in $t\,kC$. Taking components in $t\,kC$ in the equality $\Br_F(j(t))c=tc$ of Lemma~\ref{lem:watanabe} gives $\Br_F(z)c=tc$, as $c\in kC$ and $\Br_F$ maps the fixed points of $F$ in $x\,kC$ into $x\,kC$. Since $z\in\Zent(kGb)$, it follows from the uniqueness of $j(t)$ that $j(t)=z=zb\in t\,kCb_C$.

Now let $t\in F_0$. An element $d\in D$ normalises $C$, centralises $F_0$ and fixes $b_C$ and $f_0$. Hence $dc_0d^{-1}=c_0$ and $dj_0(t)d^{-1}=j_0(t)$, by the uniqueness of $c_0$ and of $j_0$. As $G=CD$ and $j_0(t)\in\Zent(kCb_C)$, the element $j_0(t)$ commutes with every element of $G$. It therefore lies in $\Zent(kGb)$. Since $D\le\Cent_G(F_0)$, $\Cent_G(F_0)=D\Cent_C(F_0)$, and so $c_0$ is $\Cent_G(F_0)$-invariant. In particular, the idempotent $\Br_F(c_0)$ commutes with every element of $\Cent_G(F)\le\Cent_G(F_0)$, and $\Br_F(c_0)c$ is $c$ or $0$. Applying $\Br_D$ to $\Br_{D_0}(c_0)f_0=f_0$ and multiplying by $f$ gives $\Br_D(c_0)f=f$, since $\Br_D(f_0)f=f$. Hence $\Br_D(\Br_F(c_0)c)f=\Br_D(c_0)\Br_D(c)f=f$, and therefore $\Br_F(c_0)c=c$. It follows that
\[
 \Br_F(j_0(t))c=\Br_F(j_0(t)c_0)c=\Br_F\bigl(\Br_{F_0}(j_0(t))c_0\bigr)c=\Br_F(tc_0)c=tc.
\]
By the uniqueness in Lemma~\ref{lem:watanabe}, $j_0(t)=j(t)$. This proves~(i).

The map $\Theta$ is $\Gamma$-graded, and $\Theta(r\otimes w)=\iota_0(r)\theta(1\otimes w)=\theta(r\otimes w)$ for $r\in kF_0$ by~(i). Let $g,h\in\Gamma$, $u\in W_g$, $v\in W_h$ and $r,r_1\in kF$. By Lemma~\ref{lem:watanabe}\textup{(iv)} applied to $\theta(1\otimes u)\in(kAb)_g$,
\[
 \Theta(r\otimes u)\Theta(r_1\otimes v)=\iota(r)\theta(1\otimes u)\iota(r_1)\theta(1\otimes v)=\iota(r\,{}^gr_1)\theta(1\otimes uv)=\Theta\bigl((r\otimes u)(r_1\otimes v)\bigr).
\]
Let $\Sigma$ be a set of representatives of the cosets of $F_0$ in $F$. By Lemma~\ref{lem:power-pairs}\textup{(ii)}, $\Sigma$ is also a set of representatives of the cosets of $C$ in $G$, and so $kGb=\bigoplus_{s\in\Sigma}s\,kCb_C$. For $s\in\Sigma$, the map $\Theta$ sends $s\,kF_0\otimes W_1$ bijectively onto $j(s)\theta(kF_0\otimes W_1)=j(s)kCb_C$, which is $s\,kCb_C$ by~(i), as $j(s)$ is a unit. Since $kF\otimes W_1=\bigoplus_{s\in\Sigma}s\,kF_0\otimes W_1$, the map $\Theta$ is bijective in degree~$1$. For $g\in\Gamma$, let $u\in W_g$ be a unit. Then $\Theta(1\otimes u)=\theta(1\otimes u)$ is a unit of $kAb$ of degree $g$, and $\Delta((kF\rtimes\Gamma)\otimes_kW)_g=\Delta((kF\rtimes\Gamma)\otimes_kW)_1(1\otimes u)$ and $(kAb)_g=kGb\,\Theta(1\otimes u)$. Hence $\Theta$ is bijective in degree $g$. This proves~(ii).
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:power}
Let $C$, $G$, $A$, $b$, $b_C$, $D$ and $K$ be as fixed at the beginning of this section. Suppose that there is a $K/C$-graded derived equivalence between $kKb_C$ and $k\widehat{K}b_C'$ compatible with the Brauer map and that there is an $\widehat{A}/\widehat{G}$-graded derived equivalence between $k\widehat{A}\,\widehat{b}$ and $k\Norm_A(D)b'$ compatible with the Brauer map. Then there is an $A/G$-graded derived equivalence between $kAb$ and $k\Norm_A(D)b'$ compatible with the Brauer map.
\end{proposition}

\begin{proof}
Let $X$ and $M$ induce graded derived equivalences as in the hypothesis. Through the isomorphism $K/C\to\Gamma$ and the isomorphisms of Lemma~\ref{lem:power-normaliser}\textup{(i)}, regard $X$, $M$ and the algebras $kKb_C$, $k\widehat{K}b_C'$, $k\widehat{A}\,\widehat{b}$ and $k\Norm_A(D)b'$ as $\Gamma$-graded. By Lemma~\ref{lem:power-normaliser}\textup{(ii)}, $\Norm_{\widehat{A}}(D)=\Norm_A(D)$ and $b'$ is the Brauer correspondent of $\widehat{b}$.

The first step is to show that $kKb_C$, $k\widehat{K}b_C'$, $kAb$ and $k\widehat{A}\,\widehat{b}$ are isomorphic to diagonal subalgebras. By Lemma~\ref{lem:power-normaliser}, the hypotheses of this section hold for $\widehat{C}\le\widehat{G}$ in $\widehat{A}$ with blocks $b_C'$ and $\widehat{b}$ and complement $\widehat{K}/\widehat{C}$. The maximal $\widehat{b}$-Brauer pair $(D,f)$ gives the same $f_0$, $F$ and $F_0$. The action of $\Gamma$ on $F$ is also the same since $\Norm_{\widehat{A}}(D,f)=\Norm_A(D,f)$. Thus Lemma~\ref{lem:power-centre} applies to these normalisers. Let $\widehat{\iota}_0\colon kF_0\to\Zent(k\widehat{C}b_C')$ be the map $\iota_0$ for $\widehat{C}$, $\widehat{K}$ and $b_C'$. By Lemma~\ref{lem:watanabe}\textup{(iv)} for $b_C$ and for $b_C'$, $u\iota_0(r)u^{-1}=\iota_0({}^gr)$ and $v\widehat{\iota}_0(r)v^{-1}=\widehat{\iota}_0({}^gr)$ for $g\in\Gamma$, every unit $u$ of $kKb_C$ of degree $g$, every unit $v$ of $k\widehat{K}b_C'$ of degree $g$ and $r\in kF_0$. Hence, by Lemmas~\ref{lem:full-block} and~\ref{lem:reconstruction} applied to $b_C$ and to $b_C'$ with $\mathcal{R}=kF_0$, the algebras
\[
 \overline{U}=kKb_C/\iota_0(J(kF_0))kKb_C\qquad\text{and}\qquad\overline{V}=k\widehat{K}b_C'/\widehat{\iota}_0(J(kF_0))k\widehat{K}b_C'
\]
are $\Gamma$-graded crossed products, and there are $\Gamma$-graded algebra isomorphisms $\theta\colon\Delta((kF_0\rtimes\Gamma)\otimes_k\overline{U})\to kKb_C$ and $\widehat{\theta}\colon\Delta((kF_0\rtimes\Gamma)\otimes_k\overline{V})\to k\widehat{K}b_C'$ such that $\theta(r\otimes1)=\iota_0(r)$ and $\widehat{\theta}(r\otimes1)=\widehat{\iota}_0(r)$ for $r\in kF_0$. The isomorphisms $\theta$ and $\widehat{\theta}$ extend to $\Gamma$-graded algebra isomorphisms $\Theta\colon\Delta((kF\rtimes\Gamma)\otimes_k\overline{U})\to kAb$ and $\widehat{\Theta}\colon\Delta((kF\rtimes\Gamma)\otimes_k\overline{V})\to k\widehat{A}\,\widehat{b}$ by Lemma~\ref{lem:power-centre}\textup{(ii)} for $b$ and for $\widehat{b}$.

Next choose units of order prime to $p$ in homogeneous components of $\mathcal{C}(kAb)$. Let $L$ be the subgroup of elements of $A$ acting on $kGb$ by inner automorphisms, as in Lemma~\ref{lem:units}. For each $g\in L/G$ write $n_g$ for the order of $g$. Then $n_g$ is prime to $p$ since it divides $|A:G|$. By Lemma~\ref{lem:units}\textup{(ii)}, there is a unit $w_g\in\mathcal{C}(kAb)_g$ with $w_g^{n_g}=b$.

By Lemma~\ref{lem:watanabe}\textup{(iv)} and since $w_g$ centralises $kGb$, $\iota({}^gr)=w_g\iota(r)w_g^{-1}=\iota(r)$ for $r\in kF$. As $\iota$ is injective by Lemma~\ref{lem:full-block}, $g$ acts as the identity on $kF$ and on $kF_0$. The element $\Theta^{-1}(w_g)$ is a unit of degree $g$ commuting with $\Delta((kF\rtimes\Gamma)\otimes_k\overline{U})_1=\Theta^{-1}(kGb)$, and $\Theta^{-1}(w_g)^{n_g}=1$. By Lemma~\ref{lem:constant-lifts} with $\mathcal{R}=kF$, $\Theta^{-1}(w_g)=1\otimes\overline{w}_g$ for some $\overline{w}_g\in\overline{U}_g$. Then $\overline{w}_g^{n_g}=1$, and $\overline{w}_g\in\mathcal{C}(\overline{U})_g$ since $1\otimes\overline{w}_g$ commutes with $1\otimes\overline{U}_1$. As $\Theta$ extends $\theta$, the element $w_g=\theta(1\otimes\overline{w}_g)$ lies in $kKb_C$, and $w_g\in\mathcal{C}(kKb_C)_g$ as $kCb_C\subseteq kGb$.

As noted before Definition~\ref{def:compatible}, the elements of $\mathcal{C}(kAb)$ are fixed by $G$. In particular, $w_g$ is $D$-invariant, and $z_g=\Br_{D_0}(w_g)$ is the projection of $w_g$ onto $k\Cent_K(D_0)\subseteq k\widehat{K}$. This projection maps the span of each coset of $C$ in $K$ into itself, and the elements of $\widehat{K}$ in the coset of $C$ with image $g$ form the coset of $\widehat{C}$ with image $g$. Thus $z_g$ is homogeneous of degree $g$ in $k\widehat{K}$ and in $k\widehat{A}$. As $\Br_{D_0}$ is multiplicative on $(kA)^{D_0}$ and commutes with conjugation by $\widehat{A}$, $z_g^{n_g}=\Br_{D_0}(b)=b_C'$, $z_g=z_gb_C'$ and $hz_gh^{-1}=z_g$ for $h\in\widehat{G}$. Hence $z_g$ is a unit of $k\widehat{K}b_C'$ centralising $k\widehat{G}\,\widehat{b}$, and $z_g\in\mathcal{C}(k\widehat{K}b_C')_g\cap\mathcal{C}(k\widehat{A}\,\widehat{b})_g$. The element $\widehat{\theta}^{-1}(z_g)$ is a unit of degree $g$ commuting with $\Delta((kF_0\rtimes\Gamma)\otimes_k\overline{V})_1=\widehat{\theta}^{-1}(k\widehat{C}b_C')$, and its $n_g$th power is $1$. As $g$ acts as the identity on $kF_0$, $\widehat{\theta}^{-1}(z_g)=1\otimes\overline{z}_g$ for some $\overline{z}_g\in\overline{V}_g$ by Lemma~\ref{lem:constant-lifts} with $\mathcal{R}=kF_0$. Then $\overline{z}_g^{n_g}=1$, and $\overline{z}_g\in\mathcal{C}(\overline{V})_g$ since $1\otimes\overline{z}_g$ commutes with $1\otimes\overline{V}_1$. Moreover, $z_g=\widehat{\Theta}(1\otimes\overline{z}_g)$, as $\widehat{\Theta}$ extends $\widehat{\theta}$.

It remains to show that $\phi_X(w_g)=z_g$. As the equivalence induced by $X$ is compatible with the Brauer map, $\phi_X(w_g)$ and $\Br_{D_0}(w_g)=z_g$ have the same image in $\overline{\mathcal{C}}(k\widehat{K}b_C')$. Since $\phi_X$ is a graded algebra isomorphism mapping $b_C$ to $b_C'$, both are units in $\mathcal{C}(k\widehat{K}b_C')_g$ with $n_g$th power $b_C'$, and so their orders are prime to $p$. The centre of $k\widehat{C}b_C'$ is local, as $b_C'$ is a block of $k\widehat{C}$. By Lemma~\ref{lem:radical}\textup{(iii)}, $\phi_X(w_g)=z_g$.

Finally, cancel $kF_0$, apply Lemma~\ref{lem:coefficients} with $\mathcal{R}=kF$ and compose with $M$. By Lemma~\ref{lem:twist-compose}\textup{(i)}, the complex ${}_\theta X_{\widehat{\theta}}$ induces a $\Gamma$-graded derived equivalence between $\Delta((kF_0\rtimes\Gamma)\otimes_k\overline{U})$ and $\Delta((kF_0\rtimes\Gamma)\otimes_k\overline{V})$, and $\phi_{{}_\theta X_{\widehat{\theta}}}(1\otimes\overline{w}_g)=\widehat{\theta}^{-1}(\phi_X(w_g))=1\otimes\overline{z}_g$ for $g\in L/G$. Applying Proposition~\ref{prop:cancellation} with $\mathcal{R}=kF_0$ to the units $\overline{w}_g$ and $\overline{z}_g$ with $g\in L/G$ gives a complex $X_0$ inducing one between $\overline{U}$ and $\overline{V}$ such that $\phi_{X_0}(\overline{w}_g)=\overline{z}_g$ for $g\in L/G$. Lemma~\ref{lem:coefficients} with $\mathcal{R}=kF$ shows that the complex $\Delta((kF\rtimes\Gamma)\otimes_kX_0)$ induces a $\Gamma$-graded derived equivalence between $\Delta((kF\rtimes\Gamma)\otimes_k\overline{U})$ and $\Delta((kF\rtimes\Gamma)\otimes_k\overline{V})$ whose isomorphism of centralisers maps $1\otimes\overline{w}_g$ to $1\otimes\overline{z}_g$ for $g\in L/G$. By Lemma~\ref{lem:twist-compose}\textup{(i)}, the complex $N={}_{\Theta^{-1}}\bigl(\Delta((kF\rtimes\Gamma)\otimes_kX_0)\bigr)_{\widehat{\Theta}^{-1}}$ therefore induces one between $kAb$ and $k\widehat{A}\,\widehat{b}$ with $\phi_N(w_g)=\widehat{\Theta}(1\otimes\overline{z}_g)=z_g$ for $g\in L/G$.

Lemma~\ref{lem:twist-compose}\textup{(ii)} shows that the complex $Z=N\Ltensor_{k\widehat{A}\,\widehat{b}}M$ induces a $\Gamma$-graded derived equivalence between $kAb$ and $k\Norm_A(D)b'$ with $\phi_Z(w_g)=\phi_M(z_g)$ for $g\in L/G$. As the equivalence induced by $M$ is compatible with the Brauer map, $\phi_M(z_g)$ and $\Br_D(z_g)$ have the same image in $\overline{\mathcal{C}}(k\Norm_A(D)b')$. Since $w_g$ is $D$-invariant, $\Br_D(z_g)=\Br_D(\Br_{D_0}(w_g))=\Br_D(w_g)$. Thus $\overline{\phi}_Z$ and $\overline{\Br}_D$ agree on the images of the elements $w_g$ with $g\in L/G$. These images span $\overline{\mathcal{C}}(kAb)$ by Lemma~\ref{lem:units}\textup{(ii)} and~\textup{(iii)}. Hence $\overline{\phi}_Z=\overline{\Br}_D$, and the equivalence induced by $Z$ is compatible with the Brauer map.
\end{proof}

\section{Normal subgroups and blocks of defect zero}\label{sec:zero}

The proof of Theorem~\ref{thm:reduction} replaces a group
by a central extension of a quotient. Let $A$ be a finite group and
$G$ a normal subgroup of $A$ of index prime to $p$, and let $b$ be an
$A$-invariant block of $kG$ with defect group $D$.
Write $\Gamma=A/G$. For $R\trianglelefteq A$ contained in $G$ and a
central extension $\pi\colon\widetilde{A}\to A/R$, the composite of
$\pi$ with $A/R\to A/G$ induces the $\Gamma$-grading of
$k\widetilde{A}$ and of its subgroup algebras.

\begin{proposition}\label{prop:zero}
Let $G$, $A$, $b$ and $D$ be as fixed before this proposition, let $R$ be a normal subgroup of $A$ contained in $G$ and let $a$ be
an $A$-invariant block of $kR$ of defect zero covered by $b$.
Then there exists a central extension $\pi\colon\widetilde{A}\to A/R$
by a cyclic $p'$-group such that the following hold for the inverse
image $\widetilde{G}$ of $G/R$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item
$|\widetilde{G}:\Zent(\widetilde{G})|\le |G:\Zent(G)R|$.
\item There exist an $\widetilde{A}$-invariant block $\widetilde{b}$
of $k\widetilde{G}$ and a defect group $\widetilde{D}\cong D$
of $\widetilde{b}$ such that if $k\widetilde{A}\,\widetilde{b}$ and
$k\Norm_{\widetilde{A}}(\widetilde{D})\widetilde{b}'$ have a
$\Gamma$-graded derived equivalence compatible with the Brauer map,
then so do $kAb$ and $k\Norm_A(D)b'$.
\end{enumerate}
\end{proposition}

\begin{proof}
First construct $\widetilde{A}$ and prove~(i).
For~(ii), construct graded algebra isomorphisms from $kAb$ and $k\Norm_A(D)b'$
onto matrix algebras over $k\widetilde{A}\,\widetilde{b}$ and
$k\Norm_{\widetilde{A}}(\widetilde{D})\widetilde{b}'$. It then suffices to check that these
isomorphisms commute with the Brauer maps.

Since $b$ covers $a$ and $a$ is $A$-invariant, $ab=b$.
By~\cite[Theorem~6.8.9(i)]{Linckelmann2018}, some defect group of $b$
intersects $R$ trivially. As the defect groups of $b$ are $G$-conjugate
and $R$ is normal in $G$, $D\cap R=1$.
Set $S=kRa$. Since $a$ has defect zero, $S$ is simple by~\cite[Theorem~6.6.1]{Linckelmann2018} and hence a
full matrix algebra over the algebraically closed field $k$.
Write $S=\End_k(\mathcal{V})$ for a $k$-vector space $\mathcal{V}$ on which $S$ acts
on the left, and let $\tau(r)=ra$ for $r\in R$.

Take a set of representatives, containing $1$, of the cosets of $R$ in $A$. By the
Skolem--Noether theorem, for each representative $t$ there exists
$s_t\in S^\times$ such that $tmt^{-1}=s_tms_t^{-1}$ for all $m\in S$.
Take $s_1=1$. To obtain a finite central extension, rescale
each $s_t$ with $t\ne1$ to have determinant~$1$, which is possible
since $k$ is algebraically closed. Set $s_{rt}=\tau(r)s_t$
for $r\in R$. Then $s_x$ induces conjugation by $x$ on $S$ for every
$x\in A$. As $s_t\tau(r)s_t^{-1}=\tau(trt^{-1})$,
$s_{rx}=\tau(r)s_x$ and $s_{xr}=s_x\tau(r)$ for $r\in R$ and $x\in A$.

By the Fong--Reynolds reduction for a block of defect
zero~\cite[Theorem~6.8.13]{Linckelmann2018} applied to $a$ and
the elements $s_x$, there is a normalised $2$-cocycle $c$ on $A/R$
with values in $k^\times$ such that $s_xs_y=c(xR,yR)s_{xy}$ for
$x,y\in A$.
Moreover, there is an $A/R$-graded algebra isomorphism
\[
 kAa\longrightarrow S\otimes_k k_{c^{-1}}(A/R),\qquad
 xa\longmapsto s_x\otimes v_{xR}.
\]
The twisted group algebra has basis $(v_{xR})_{xR\in A/R}$ with
$v_{xR}v_{yR}=c(xR,yR)^{-1}v_{xyR}$.
Taking determinants in $s_xs_y=c(xR,yR)s_{xy}$ and using
$\det(s_{rt})=\det(\tau(r))$ gives
$c(xR,yR)^{\dim_k \mathcal{V}}\in\det(\tau(R))$. Thus the values of $c$ are
roots of unity of order dividing $(\dim_k \mathcal{V})|\det(\tau(R))|$.
They therefore generate a finite cyclic subgroup $\mu$ of $k^\times$.
Its order is prime to $p$ since $k^\times$ has no element of order $p$.

Let $\widetilde{A}$ be the group with underlying set $\mu\times(A/R)$
and multiplication
\[
 (w,xR)(w',yR)=(ww'c(xR,yR),xyR)
 \qquad(w,w'\in \mu,\ x,y\in A).
\]
The projection $\pi\colon\widetilde{A}\to A/R$ has central kernel
$\mu$ via $w\mapsto(w,R)$. Let $\widetilde{G}=\pi^{-1}(G/R)$ and let
\[
 A^*=\{(x,\widetilde{x})\in A\times\widetilde{A}
             \mid xR=\pi(\widetilde{x})\}.
\]
The map $\rho\colon A^*\to S^\times$ defined by
$\rho(x,(w,xR))=ws_x$ is a group homomorphism.
It is faithful on the kernel of the first projection $A^*\to A$, also
denoted by $\mu$ via $w\mapsto(1,(w,R))$.

The map $R\to A^*$ given by $r\mapsto(r,(1,R))$ is an embedding
with $\rho(r,(1,R))=\tau(r)$ for $r\in R$.
For $z\in\Zent(G)$, every $z^*=(z,\widetilde{z})\in A^*$
centralises this copy of $R$. Since $\tau(R)$ spans $S$, the element
$\rho(z^*)$ is a scalar. The commutator of $z^*$
with any element of $A^*$ whose first coordinate lies in $G$ belongs to $\mu\cap\ker(\rho)=1$.
The second projection $A^*\to\widetilde{A}$ maps the elements with first coordinate in $G$ onto $\widetilde{G}$,
and it maps those with first coordinate in $\Zent(G)$ onto
$\pi^{-1}(\Zent(G)R/R)$. Hence
$\pi^{-1}(\Zent(G)R/R)$ is central in $\widetilde{G}$ and has
index $|G:\Zent(G)R|$ in $\widetilde{G}$. This proves~(i).

For~(ii), let $e$ be the block of $k\mu$ such that $(w,R)e=w^{-1}e$ for all $w\in\mu$. The elements $(1,xR)e$ for
$xR\in A/R$ form a basis of $k\widetilde{A}e$ since $k\mu e=ke$.
As $(1,xR)e(1,yR)e=c(xR,yR)^{-1}(1,xyR)e$, the map
$v_{xR}\mapsto(1,xR)e$ induces an $A/R$-graded algebra isomorphism
from $k_{c^{-1}}(A/R)$ onto $k\widetilde{A}e$. This gives the
$A/R$-graded algebra isomorphism
\[
 \theta\colon kAa\longrightarrow S\otimes_k k\widetilde{A}e,
 \qquad xa\longmapsto\rho(x^*)\otimes\widetilde{x}e,
\]
where $x^*=(x,\widetilde{x})$ is any lift of $x$ to
$A^*$. Indeed, replacing $\widetilde{x}$ by $(w,R)\widetilde{x}$
multiplies $\rho(x^*)$ and $\widetilde{x}e$ by $w$ and $w^{-1}$, respectively.

In particular, $\theta(kGa)=S\otimes_k k\widetilde{G}e$.
Since $S$ is a full matrix algebra, $\theta(b)=1\otimes\widetilde{b}$
for a block $\widetilde{b}$ of $k\widetilde{G}$ covering $e$.
As $b$ is $A$-invariant, $\theta(xa)$ commutes with
$1\otimes\widetilde{b}$ for each $x\in A$. Every element of
$\widetilde{A}$ occurs as $\widetilde{x}$. Thus $\widetilde{b}$
is $\widetilde{A}$-invariant.

Both $A^*\to A$ and $\pi$ have central kernel $\mu$ of
order prime to $p$. By Lemma~\ref{lem:kernel}(i), the inverse images
of $D$ and $RD/R$ have unique Sylow $p$-subgroups $D^*$ and
$\widetilde{D}$, respectively. Since $D\cap R=1$, the projections
from $D^*$ to $D$ and $\widetilde{D}$ are isomorphisms.
Under $\theta$, the conjugation action of $D$ on $kAa$ corresponds
to the diagonal action on the tensor product by conjugation via
$\rho(D^*)$ and $\widetilde{D}$.
For the conjugation actions, $S$ and $k\widetilde{A}e$ are direct summands
of the permutation modules $kR$ for $D$ and $k\widetilde{A}$ for
$\widetilde{D}$, respectively. By~\cite[Corollary~27.2]{Thevenaz1995},
$S$ has a basis permuted by $D$ and $k\widetilde{A}e$ has a basis permuted by $\widetilde{D}$.

Write $a_D=\Br_D(a)$. By~\cite[(2.5)]{AlperinBroue1979}, $\Br_D$, its restriction
to $(kR)^D$ and $\Br_{\widetilde{D}}$ induce algebra isomorphisms $(kA)(D)\cong k\Cent_A(D)$,
$(kR)(D)\cong k\Cent_R(D)$ and $(k\widetilde{A})(\widetilde{D})\cong k\Cent_{\widetilde{A}}(\widetilde{D})$, respectively.
Write these isomorphisms as equalities in the rest of the proof. In particular,
$\Br_D^{kA}=\Br_D$ and $\Br_{\widetilde{D}}^{k\widetilde{A}}=\Br_{\widetilde{D}}$. The projections given by multiplication by $a$
and $e$ induce multiplication by $a_D$ and
$\Br_{\widetilde{D}}(e)=e$, respectively. Thus
\[
 S(D)=k\Cent_R(D)a_D,\qquad (kAa)(D)=k\Cent_A(D)a_D.
\]
By~\cite[Proposition~28.3]{Thevenaz1995}, there is an algebra isomorphism
\[
 (S\otimes_k k\widetilde{A}e)(D)
 \cong S(D)\otimes_k k\Cent_{\widetilde{A}}(\widetilde{D})e
\]
sending the class of $s\otimes h$ to
$\Br_D^S(s)\otimes\Br_{\widetilde{D}}(h)$ for $s\in S^D$ and
$h\in(k\widetilde{A}e)^{\widetilde{D}}$. Now compose
$\Br_D^{S\otimes_k k\widetilde{A}e}$ with this isomorphism.

The isomorphism induced by $\theta$ on Brauer quotients sends the
nonzero element $\Br_D(b)$ to
\[
 \Br_D^{S\otimes_k k\widetilde{A}e}(\theta(b))
 =1\otimes\Br_{\widetilde{D}}(\widetilde{b}).
\]
In particular, $S(D)\ne0$ and $\Br_{\widetilde{D}}(\widetilde{b})\ne0$.
Hence $\widetilde{D}$ lies in a defect group $\widetilde{Q}$ of
$\widetilde{b}$. Since $\theta(b)=1\otimes\widetilde{b}$,
$\theta(kGb)=S\otimes_k k\widetilde{G}\,\widetilde{b}$.
Also $|\widetilde{G}|_p=|G|_p/|R|_p$ as $p\nmid |\mu|$.
Applying Brauer's theorem on the $p$-part of the dimension of a
block algebra~\cite[Theorem~6.7.13]{Linckelmann2018} to
$\widetilde{b}$, $b$ and $a$ gives
\[
 \frac{|\widetilde{G}|_p^2}{|\widetilde{Q}|}
 =(\dim_k k\widetilde{G}\,\widetilde{b})_p
 =\frac{(\dim_k kGb)_p}{(\dim_k S)_p}
 =\frac{|G|_p^2}{|D|\,|R|_p^2}
 =\frac{|\widetilde{G}|_p^2}{|D|}.
\]
Thus $\widetilde{Q}=\widetilde{D}$ and the $\widetilde{A}$-invariant
block $\widetilde{b}$ has defect group $\widetilde{D}\cong D$.

The quotient $RD/R$ is a $p$-group and $a$ is $RD$-invariant.
By~\cite[Proposition~6.8.11]{Linckelmann2018}, $a$ remains a block
of $kRD$ and the restriction of the quotient map $RD\to RD/R$ to each defect group of this block is surjective,
with kernel a defect group of $a$ in $R$. Since $a$ has defect zero
in $R$, each such map is an isomorphism. Thus the defect groups of
$a$ in $RD$ have order $|D|$. As $a_D\ne 0$, the group $D$ is a defect group
of $a$ in $RD$. Since $a$ is $A$-invariant, $\Norm_A(RD)$ permutes
these defect groups. They form the $RD$-conjugacy class of $D$,
which is also its $R$-conjugacy class. By the Frattini argument,
$\Norm_A(RD)=R\Norm_A(D)$.
Intersecting with $G$ gives $\Norm_G(RD)=R\Norm_G(D)$.
Also $\Norm_R(D)=\Cent_R(D)$ since $D\cap R=1$.

By Lemma~\ref{lem:kernel}(i) for $\pi$,
\[
 \Norm_{\widetilde{A}}(\widetilde{D})/\mu
 \cong\Norm_{A/R}(RD/R)=\Norm_A(RD)/R
 \cong\Norm_A(D)/\Cent_R(D).
\]
For $x\in\Norm_A(D)$ and a lift $(x,\widetilde{x})\in A^*$,
the coset $\widetilde{x}\mu$ corresponds to $x\Cent_R(D)$.
In particular, $\Norm_{\widetilde{G}}(\widetilde{D})/\mu$ corresponds
to $\Norm_G(D)/\Cent_R(D)$.

Via $\rho(D^*)$, the space $\mathcal{V}$ is an endopermutation
$kD$-module since $S=\End_k(\mathcal{V})$ is a permutation $kD$-module.
As $S(D)\ne0$, apply~\cite[Proposition~7.3.7(i),(iii)]{Linckelmann2018} to $\mathcal{V}$,
taking $D$ as both the acting group and the subgroup. Thus $S(D)$ is a full
matrix algebra and $\mathcal{V}$ has an indecomposable direct summand with
vertex $D$. By Dade's fusion splitting
theorem~\cite[Theorem~7.9.1]{Linckelmann2018}, there is a group
homomorphism
\[
 f\colon\Norm_{S^\times}(\rho(D^*))\longrightarrow S(D)^\times
 \quad\text{such that}\quad f(s)=\Br_D^S(s)\quad (s\in(S^D)^\times).
\]

For $x\in\Norm_A(D)$, every lift $x^*=(x,\widetilde{x})$ of $x$ to $A^*$
normalises $D^*$ by Lemma~\ref{lem:kernel}(i).
Also $x$ fixes $a_D$ by the $A$-invariance of $a$.
The claim is that there is an algebra isomorphism
\[
 \begin{aligned}
 \theta_D\colon k\Norm_A(D)a_D
 &\longrightarrow S(D)\otimes_k k\Norm_{\widetilde{A}}(\widetilde{D})e,\\
 xa_D&\longmapsto f(\rho(x^*))\otimes\widetilde{x}e.
 \end{aligned}
\]
As $f$ agrees with $\Br_D^S$ on nonzero scalars, the map
$x\mapsto f(\rho(x^*))\otimes\widetilde{x}e$ is independent
of the lift and defines a group homomorphism on $\Norm_A(D)$.
For $r\in\Cent_R(D)$, $\rho(r,(1,R))=\tau(r)\in(S^D)^\times$.
Hence $f(\tau(r))=\Br_D^S(\tau(r))=ra_D$.
The linear extension of the homomorphism therefore sends $a_D$ to
the identity and maps $k\Cent_R(D)a_D$ isomorphically onto
$S(D)\otimes_k ke$.

Grade both algebras by $\Norm_A(D)/\Cent_R(D)$, using the
isomorphism with $\Norm_{\widetilde{A}}(\widetilde{D})/\mu$ for the
codomain of $\theta_D$. For $x\in\Norm_A(D)$, the components of
degree $x\Cent_R(D)$
are $xa_D\,k\Cent_R(D)a_D$ and $\theta_D(xa_D)(S(D)\otimes_k ke)$,
respectively. As $xa_D$ and $\theta_D(xa_D)$ are units, $\theta_D$
is bijective in each degree.

The following identity holds in $S(D)\otimes_k k\Norm_{\widetilde{A}}(\widetilde{D})e$
for $y\in(kAa)^D$
\[
 \theta_D(\Br_D(y))=
 \Br_D^{S\otimes_k k\widetilde{A}e}(\theta(y)).
\]
Indeed, $(kAa)(D)=k\Cent_A(D)a_D$ is spanned by the classes of
$xa$ for $x\in\Cent_A(D)$, and both sides depend only on the
class of $y$. For such $x$, the lift $x^*$ centralises
$D^*$ by Lemma~\ref{lem:kernel}(i). Thus $\widetilde{x}$
centralises $\widetilde{D}$ and
$f(\rho(x^*))=\Br_D^S(\rho(x^*))$.
The two factors of $\theta(xa)=\rho(x^*)\otimes\widetilde{x}e$ are fixed by $D$ and $\widetilde{D}$, respectively.
Applying $\Br_D^{S\otimes_k k\widetilde{A}e}$ to $\theta(xa)$ gives the equality for $y=xa$
and hence for all $y$ by linearity. In particular,
$\theta_D(b')=1\otimes\widetilde{b}'$.

Since $b$ is $A$-invariant and $\widetilde{b}$ is $\widetilde{A}$-invariant, $A=G\Norm_A(D)$
and $\widetilde{A}=\widetilde{G}\Norm_{\widetilde{A}}(\widetilde{D})$
by conjugacy of defect groups and the Frattini argument.
Under $\widetilde{A}/\widetilde{G}\cong\Gamma$, the cosets of
$\widetilde{x}$ and $x$ correspond. Moreover,
$b'=\Br_D(ba)=b'a_D$ and
$\widetilde{b}'=\Br_{\widetilde{D}}(\widetilde{b}e)=\widetilde{b}'e$.
Hence $\theta$ and $\theta_D$ restrict to $\Gamma$-graded algebra
isomorphisms
\[
 \begin{aligned}
 kAb&\longrightarrow S\otimes_k U,
 &\qquad U&=k\widetilde{A}\,\widetilde{b},\\
 k\Norm_A(D)b'&\longrightarrow S(D)\otimes_k V,
 &\qquad V&=k\Norm_{\widetilde{A}}(\widetilde{D})\widetilde{b}',
 \end{aligned}
\]
with $S$ and $S(D)$ in degree~$1$.

Suppose that $X$ induces a $\Gamma$-graded derived equivalence
between $U$ and $V$ compatible with the Brauer map.
Let $Y$ induce the inverse equivalence. Choose primitive
idempotents $i\in S$ and $j\in S(D)$. The isomorphisms $\theta$ and $\theta_D$
give complexes
\[
 Si\otimes_k X\otimes_k jS(D),\qquad S(D)j\otimes_k Y\otimes_k iS
\]
of graded $(kAb,k\Norm_A(D)b')$-bimodules and
$(k\Norm_A(D)b',kAb)$-bimodules, respectively, with the gradings
of $X$ and $Y$. Their terms are projective as left and as right modules since
those of $X$ and $Y$ are. Multiplication induces isomorphisms
$Si\otimes_k iS\cong S$ and $iS\otimes_S Si\cong ki$, and
likewise for $S(D)$ and $j$. Thus in the derived categories the
tensor products of $Si\otimes_k X\otimes_k jS(D)$ and $S(D)j\otimes_k Y\otimes_k iS$ over $k\Norm_A(D)b'$ in this order and over $kAb$ in the reverse order are
\[
 S\otimes_k(X\otimes_V Y)\cong S\otimes_k U,
 \qquad
 S(D)\otimes_k(Y\otimes_U X)\cong S(D)\otimes_k V.
\]
Hence the complexes induce inverse graded derived equivalences.

Let $T\le\Gamma$ be cyclic. By Lemma~\ref{lem:restriction}\textup{(iii)},
the restrictions of the two complexes induce inverse graded derived
equivalences between $(kAb)_T$ and $(k\Norm_A(D)b')_T$.
The restriction of $Si\otimes_k X\otimes_k jS(D)$ is $Si\otimes_k X_T\otimes_k jS(D)$.
Let $H$ and $\widetilde{H}$ be the inverse images of $T$ in $A$ and
$\widetilde{A}$, respectively. Since $(kAb)_T=kHb$ and
$U_T=k\widetilde{H}\,\widetilde{b}$, each block $d$ of $kH$ covering $b$
satisfies $\theta(d)=1\otimes\widetilde{d}$ for a unique block
$\widetilde{d}$ of $k\widetilde{H}$ covering $\widetilde{b}$.
As $D\le H$ and $\widetilde{D}\le\widetilde{H}$, the blocks $d$ and $\widetilde{d}$ are
fixed by $D$ and $\widetilde{D}$, respectively. Thus
$\theta_D(\Br_D(d))=1\otimes\Br_{\widetilde{D}}(\widetilde{d})$.
The subgroup $\widetilde{G}$ is normal in $\widetilde{A}$ of index
$|A:G|$ prime to $p$. By Lemma~\ref{lem:blocks}\textup{(ii)} applied
to $\widetilde{b}$,
$\phi_X(\widetilde{d})=\Br_{\widetilde{D}}(\widetilde{d})$.
It follows by Lemma~\ref{lem:centralisers} that
$\ell_{\widetilde{d}}=r_{\Br_{\widetilde{D}}(\widetilde{d})}$ on $X_T$
in the derived category of $(U_T,V_T)$-bimodules.
Tensoring over $k$ on the left with $Si$ and on the right with
$jS(D)$ gives
$\ell_d=r_{\Br_D(d)}$ on $Si\otimes_k X_T\otimes_k jS(D)$
by the formulas for $\theta(d)$ and $\theta_D(\Br_D(d))$.
By Lemma~\ref{lem:centralisers}, the complex $Si\otimes_k X\otimes_k jS(D)$ satisfies
condition~\textup{(iii)} of Lemma~\ref{lem:blocks}. Hence the equivalence
between $kAb$ and $k\Norm_A(D)b'$ is compatible with the Brauer map.
This proves~(ii).
\end{proof}

\section{Reduction to quasisimple groups}\label{sec:reduction}

Let $G$ be a normal subgroup of a finite group $A$ with $|A:G|$ prime to $p$, and let $b$ be an $A$-invariant block of $kG$ with abelian defect group $D$. Such a triple $(G,A,b)$ is a \emph{counterexample} if there is no $A/G$-graded derived equivalence between $kAb$ and $k\Norm_A(D)b'$ compatible with the Brauer map. Condition~\eqref{eq:condition} fails for $b$ if and only if $(G,A,b)$ is a counterexample for some such group $A$. For a finite group $H$, write $\kappa(H)=(|H:\Zent(H)|,|H|)$ and order such pairs lexicographically.

\begin{lemma}\label{lem:red-iso}
Under the hypotheses on $(G,A,b)$ at the beginning of this section, the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $(G_1,A_1,b_1)$ satisfy the same hypotheses, and let $D_1$ be a defect group of $b_1$. For a fixed isomorphism $A/G\cong A_1/G_1$, let $\alpha\colon kAb\to kA_1b_1$ and $\beta\colon k\Norm_A(D)b'\to k\Norm_{A_1}(D_1)b_1'$ be $A/G$-graded algebra isomorphisms. If $\beta\circ\Br_D=\Br_{D_1}\circ\alpha$ on $\mathcal{C}(kAb)$ and $(G_1,A_1,b_1)$ is not a counterexample for $D_1$, then $(G,A,b)$ is not a counterexample for $D$.
\item Whether $(G,A,b)$ is a counterexample and whether condition~\eqref{eq:condition} holds for $b$ do not depend on the choice of $D$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $X$ induce a graded derived equivalence between $kA_1b_1$ and $k\Norm_{A_1}(D_1)b_1'$ compatible with the Brauer map. By Lemma~\ref{lem:twist-compose}\textup{(i)} for the grading by $A/G$, the complex ${}_\alpha X_\beta$ induces one between $kAb$ and $k\Norm_A(D)b'$ with $\phi_{{}_\alpha X_\beta}=\beta^{-1}\circ\phi_X\circ\alpha$. Since $\alpha$ and $\beta$ are graded algebra isomorphisms, they induce isomorphisms $\overline{\alpha}\colon\overline{\mathcal{C}}(kAb)\to\overline{\mathcal{C}}(kA_1b_1)$ and $\overline{\beta}\colon\overline{\mathcal{C}}(k\Norm_A(D)b')\to\overline{\mathcal{C}}(k\Norm_{A_1}(D_1)b_1')$. As $\overline{\phi}_X=\overline{\Br}_{D_1}$ and $\beta\circ\Br_D=\Br_{D_1}\circ\alpha$, $\overline{\phi}_{{}_\alpha X_\beta}=\overline{\beta}^{-1}\circ\overline{\Br}_{D_1}\circ\overline{\alpha}=\overline{\Br}_D$. Thus the equivalence induced by ${}_\alpha X_\beta$ is compatible with the Brauer map. This proves~\textup{(i)}.

As noted before Definition~\ref{def:compatible}, the elements of $\mathcal{C}(kAb)$ are fixed by $G$. For $g\in G$, conjugation by $g$ preserves the cosets of $G$ in $A$ and maps $\Br_D(x)$ to $\Br_{gDg^{-1}}(gxg^{-1})$ for $x\in(kA)^D$. Hence~\textup{(i)} applies to the identity map of $kAb$ and conjugation by $g$, with $(G_1,A_1,b_1)=(G,A,b)$ and $D_1=gDg^{-1}$. As the defect groups of $b$ are $G$-conjugate, this proves~\textup{(ii)}.
\end{proof}

For every finite group $G$,
\begin{equation}\label{eq:red-measure}
 \kappa(H)<\kappa(G)\quad\text{if }H\le G\text{ and }H\ne G,\qquad
 \kappa(G/R)<\kappa(G)\quad\text{if }1\ne R\le\Zent(G).
\end{equation}
Indeed, if $H\le G$ and $H\ne G$, then $|H|<|G|$ and $|H:\Zent(H)|\le|H:H\cap\Zent(G)|=|H\Zent(G):\Zent(G)|\le|G:\Zent(G)|$, as $H\cap\Zent(G)\le\Zent(H)$. For $1\ne R\le\Zent(G)$, the inclusion $\Zent(G)/R\le\Zent(G/R)$ implies $|G/R:\Zent(G/R)|\le|G:\Zent(G)|$, and $|G/R|<|G|$.

A counterexample $(G,A,b)$ is \emph{minimal} if $\kappa(G)\le\kappa(G_1)$ for every counterexample $(G_1,A_1,b_1)$. Let $G$, $b$ and $D$ be as in Theorem~\ref{thm:reduction}\textup{(ii)} until the end of its proof. Since condition~\eqref{eq:condition} fails for $b$, choose a finite group $A$ such that $(G,A,b)$ is a counterexample. By the choice of $G$ and $b$, this counterexample is minimal. Write $\Gamma=A/G$. Every characteristic subgroup of $G$ is normal in $A$.

\begin{lemma}\label{lem:red-covered}
For the minimal counterexample $(G,A,b)$ with defect group $D$ fixed before this lemma, let $R$ be a normal subgroup of $A$ contained in $G$. Then $b$ covers exactly one block $b_R$ of $kR$. Moreover, $b_R$ is $A$-invariant, $bb_R=b$ and $D\cap R$ is a defect group of $b_R$.
\end{lemma}

\begin{proof}
Let $a$ be a block of $kR$ covered by $b$, and let $G_a$ and $A_a$ be the stabilisers of $a$ in $G$ and $A$. Suppose that $G_a\ne G$. By Lemma~\ref{lem:inertia}, $ab$ is a block of $kG_a$, and a defect group $D_a$ of $ab$ is a defect group of $b$, hence abelian. The group $G_a=G\cap A_a$ is normal in $A_a$, and $|A_a:G_a|=|A_aG:G|$ divides $|A:G|$. The block $ab$ is $A_a$-invariant, as $A_a$ fixes $a$ and $b$. Since $\kappa(G_a)<\kappa(G)$ by~\eqref{eq:red-measure}, the triple $(G_a,A_a,ab)$ is not a counterexample. By Lemma~\ref{lem:inertia} applied to $a$ and the defect group $D_a$ of $ab$, and by Lemma~\ref{lem:red-iso}\textup{(ii)}, neither is $(G,A,b)$, a contradiction. Therefore $G_a=G$. By~\cite[Proposition~6.8.2(i)]{Linckelmann2018}, the blocks of $kR$ covered by $b$ form one $G$-conjugacy class, and so $a$ is the only such block. Set $b_R=a$. As $b$ is $A$-invariant, $A$ permutes the blocks of $kR$ covered by $b$. Hence $b_R$ is $A$-invariant. By~\cite[Proposition~6.8.2(ii)]{Linckelmann2018}, $bb_R=b$. As $b_R$ is the only block of $kR$ covered by $b$, the group $D\cap R$ is a defect group of $b_R$ by~\cite[Theorem~6.8.9(ii)]{Linckelmann2018}.
\end{proof}

\begin{lemma}\label{lem:red-index}
For the minimal counterexample $(G,A,b)$ with defect group $D$ fixed before Lemma~\ref{lem:red-covered}, let $C$ be a normal subgroup of $A$ contained in $G$. Suppose that $|G:C|$ is prime to $p$ or that $\Cent_G(D)\le C$. Then $C=G$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:red-covered}, $b$ covers an $A$-invariant block $b_C$ of $kC$ with $bb_C=b$ and defect group $D\cap C$. Suppose first that $|G:C|$ is prime to $p$. Then $C$ contains every $p$-subgroup of $G$, and so $D\le C$. Thus $D$ is a defect group of $b_C$. Suppose that $C\ne G$. As $|A:C|$ is prime to $p$ and $\kappa(C)<\kappa(G)$ by~\eqref{eq:red-measure}, the triple $(C,A,b_C)$ is not a counterexample. By Lemma~\ref{lem:coarsening} applied to $b$, $b_C$ and the defect group $D$ of $b_C$, neither is $(G,A,b)$, a contradiction.

Suppose now that $\Cent_G(D)\le C$. Let $(D,f)$ be a maximal $b$-Brauer pair, as in Section~\ref{sec:central}. As $D$ is abelian, $D\le\Cent_G(D)\le C$. Hence $\Cent_C(D)=\Cent_G(D)$. Since $bb_C=b$, $\Br_D(b_C)f=\Br_D(b_C)\Br_D(b)f=f$. The pair $(D,f)$ is therefore a $b_C$-Brauer pair, maximal as $D=D\cap C$ is a defect group of $b_C$. As $b_C$ is $G$-invariant, $(gDg^{-1},gfg^{-1})$ is also a maximal $b_C$-Brauer pair for every $g\in G$. By~\cite[Theorem~6.3.7]{Linckelmann2018}, this pair is $C$-conjugate to $(D,f)$. Thus $G=C\Norm_G(D,f)$. The restriction of the quotient map $G\to G/C$ to $\Norm_G(D,f)$ is surjective, and its kernel $C\cap\Norm_G(D,f)$ contains $\Cent_G(D)$. As noted in Section~\ref{sec:central}, $|\Norm_G(D,f):\Cent_G(D)|$ is prime to $p$. Hence $|G:C|$ is prime to $p$, and so $C=G$.
\end{proof}

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:red-centre}
For the minimal counterexample $(G,A,b)$ with defect group $D$ fixed before Lemma~\ref{lem:red-covered}, the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $D\ne1$ and $\Osub_p(G)=1$.
\item Let $R$ be a normal subgroup of $A$ contained in $G$ such that the block of $kR$ covered by $b$ has defect zero. Then $R\le\Zent(G)$.
\item $\Zent(G)=\Osub_{p'}(G)=\Fit(G)$, the Fitting subgroup of $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $D=1$, then $\Norm_A(D)=A$ and $b'=b$. The regular bimodule $X=kAb$ in cohomological degree~$0$ induces a $\Gamma$-graded derived equivalence between $kAb$ and itself. Since $\phi_X$ and $\Br_D$ are both the identity, this equivalence is compatible with the Brauer map, contrary to the choice of $A$. Thus $D\ne1$. Let $Q=\Osub_p(G)$. The characteristic subgroups $Q$ and $\Cent_G(Q)$ of $G$ are normal in $A$. By~\cite[Theorem~6.2.6(i)]{Linckelmann2018}, $Q\le D$, and so $\Cent_G(D)\le\Cent_G(Q)$. Thus $\Cent_G(Q)=G$ by Lemma~\ref{lem:red-index}, and $Q\le\Zent(G)$. Suppose that $Q\ne1$, and let $\pi\colon kA\to k(A/Q)$ be as in Theorem~\ref{thm:central}. By Theorem~\ref{thm:central}\textup{(i)}, $\pi(b)$ is an $A/Q$-invariant block of $k(G/Q)$ with abelian defect group $D/Q$ and Brauer correspondent $\pi(b')$, and $\Norm_{A/Q}(D/Q)=\Norm_A(D)/Q$. Since $\kappa(G/Q)<\kappa(G)$ by~\eqref{eq:red-measure}, the triple $(G/Q,A/Q,\pi(b))$ is not a counterexample. By Theorem~\ref{thm:central}\textup{(ii)}, neither is $(G,A,b)$, a contradiction. This proves~(i).

For~(ii), suppose that $R\not\le\Zent(G)$. By Lemma~\ref{lem:red-covered}, the block of $kR$ covered by $b$ is the $A$-invariant block $b_R$. Let $\widetilde{A}$, $\widetilde{G}$, $\widetilde{b}$ and $\widetilde{D}$ be as in Proposition~\ref{prop:zero} applied to $R$ and the block $b_R$ of defect zero. As $\widetilde{G}$ is the inverse image of $G/R$ in $\widetilde{A}$, it is normal in $\widetilde{A}$ with $\widetilde{A}/\widetilde{G}\cong\Gamma$. The block $\widetilde{b}$ of $k\widetilde{G}$ is $\widetilde{A}$-invariant with abelian defect group $\widetilde{D}\cong D$. By Proposition~\ref{prop:zero}\textup{(i)}, $|\widetilde{G}:\Zent(\widetilde{G})|\le|G:\Zent(G)R|<|G:\Zent(G)|$, and so $\kappa(\widetilde{G})<\kappa(G)$. Hence $(\widetilde{G},\widetilde{A},\widetilde{b})$ is not a counterexample. By Proposition~\ref{prop:zero}\textup{(ii)}, neither is $(G,A,b)$, a contradiction.

For~(iii), every block of $k\Osub_{p'}(G)$ has defect zero, and $\Osub_{p'}(G)$ is normal in $A$. By~(ii), $\Osub_{p'}(G)\le\Zent(G)$. As $\Osub_p(G)=1$ by~(i), the nilpotent normal subgroups $\Zent(G)$ and $\Fit(G)$ of $G$ have order prime to $p$. Hence $\Zent(G)\le\Fit(G)\le\Osub_{p'}(G)\le\Zent(G)$.
\end{proof}

\Needspace{13\baselineskip}
\begin{lemma}\label{lem:red-components}
For the minimal counterexample $(G,A,b)$ with defect group $D$ fixed before Lemma~\ref{lem:red-covered}, let $S_1,\dots,S_t$ be the components of $G$. Then the generalised Fitting subgroup $\Fit^*(G)$ of $G$ equals $\Zent(G)S_1\cdots S_t$, and the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $1\le i\le t$, $\Zent(S_i)=S_i\cap\Zent(G)$, and this group has order prime to $p$.
\item For $1\le i\le t$, the block $b_{\Fit^*(G)}$ of $k\Fit^*(G)$ covered by $b$ covers exactly one block $b_i$ of $kS_i$. Moreover, $bb_i=b$ and $D\cap S_i$ is a nontrivial defect group of $b_i$.
\item Every component of $G$ is normal in $G$.
\item The group $G/\Fit^*(G)$ is solvable.
\end{enumerate}
\end{lemma}

\begin{proof}
Analogues of the nontriviality of $D\cap S_i$ in~(ii) and of~(iii) appear as assertions~(f) and~(g) in D\"uvel's proof of~\cite[Proposition~1.12]{Duvel2004}. The proof of~(iii) adapts the argument for~(g), and the argument for~(iv) follows the proof of~\cite[Lemma~1.10(ii)]{Duvel2004}. By definition $\Fit^*(G)=\Fit(G)S_1\cdots S_t$, and $\Fit(G)=\Zent(G)$ by Lemma~\ref{lem:red-centre}\textup{(iii)}. Distinct components of $G$ commute elementwise (see, for example,~\cite[6.5.3]{KurzweilStellmacher2004}). Hence $\Zent(S_i)\le\Zent(\Fit^*(G))$. As an abelian characteristic subgroup of $G$, the group $\Zent(\Fit^*(G))$ lies in $\Fit(G)=\Zent(G)$. Thus $\Zent(S_i)=S_i\cap\Zent(G)$, which has order prime to $p$ by Lemma~\ref{lem:red-centre}\textup{(iii)}. This proves~(i).

The group $\Fit^*(G)$ is characteristic in $G$. As $\Fit^*(G)=S_i\Cent_{\Fit^*(G)}(S_i)$, the group $\Fit^*(G)$ acts on $S_i$ by inner automorphisms, and every block of $kS_i$ is $\Fit^*(G)$-invariant. By~\cite[Proposition~6.8.2(i),(ii)]{Linckelmann2018}, $b_{\Fit^*(G)}$ covers exactly one block $b_i$ of $kS_i$, and $b_{\Fit^*(G)}b_i=b_{\Fit^*(G)}$. Hence $bb_i=bb_{\Fit^*(G)}b_i=b$. By Lemma~\ref{lem:red-covered}, $D\cap\Fit^*(G)$ is a defect group of $b_{\Fit^*(G)}$, and by~\cite[Theorem~6.8.9(ii)]{Linckelmann2018}, $D\cap S_i$ is a defect group of $b_i$.

Suppose that the set $\mathcal{I}$ of indices $i$ for which $b_i$ has defect zero is nonempty. Conjugation by $x\in A$ permutes the components of $G$ and fixes $b_{\Fit^*(G)}$. If $xS_ix^{-1}=S_j$, then $xb_ix^{-1}=b_j$ by the uniqueness of $b_j$. Hence $\mathcal{I}$ is stable under $A$, and $R=\prod_{i\in\mathcal{I}}S_i$ is normal in $A$. For $i\in\mathcal{I}$, the block $b_i$ is central in $kR$ since $S_i$ commutes elementwise with every other component. By Lemma~\ref{lem:red-covered}, $bb_R=b$. Since $bb_Rb_i=b\ne0$ and $b_R$ is a primitive central idempotent of $kR$, $b_Rb_i=b_R$ for every $i\in\mathcal{I}$. Multiplication induces a surjective algebra homomorphism $\bigotimes_{i\in\mathcal{I}}kS_i\to kR$ because distinct components commute elementwise. As $b_R\prod_{i\in\mathcal{I}}b_i=b_R$, the composite of this homomorphism with multiplication by $b_R$ restricts to a surjective algebra homomorphism from $\bigotimes_{i\in\mathcal{I}}kS_ib_i$ onto $kRb_R$. By~\cite[Theorem~6.6.1]{Linckelmann2018}, a block has defect zero if and only if its block algebra is simple. The algebras $kS_ib_i$ for $i\in\mathcal{I}$ are therefore simple, and so is their tensor product over the algebraically closed field $k$. Thus $kRb_R$ is simple and $b_R$ has defect zero. By Lemma~\ref{lem:red-centre}\textup{(ii)}, $R\le\Zent(G)$, contrary to the fact that $R$ contains a component of $G$. Hence $\mathcal{I}$ is empty, and $D\cap S_i\ne1$ for $1\le i\le t$. This proves~(ii).

The kernel $N$ of the action of $G$ on its components by conjugation is characteristic in $G$. Let $1\le i\le t$, let $x\in\Cent_G(D)$ and let $j$ be the index with $xS_ix^{-1}=S_j$. Then $D\cap S_i=x(D\cap S_i)x^{-1}\le S_i\cap S_j$. If $j\ne i$, then $S_i\cap S_j\le\Zent(S_i)$, since $S_j$ centralises $S_i$. In that case the $p$-group $D\cap S_i$ lies in $\Zent(S_i)$, which has order prime to $p$ by~(i), and so $D\cap S_i=1$, contrary to~(ii). Therefore $j=i$. As $i$ and $x$ were arbitrary, $\Cent_G(D)\le N$, and $N=G$ by Lemma~\ref{lem:red-index}. This proves~(iii).

By~(iii), conjugation defines a homomorphism from $G$ to $\prod_{i=1}^t\Out(S_i/\Zent(S_i))$, and $\Fit^*(G)$ lies in its kernel. Let $g$ lie in this kernel. For $1\le i\le t$, there is $s_i\in S_i$ such that conjugation by $g$ and conjugation by $s_i$ induce the same automorphism of $S_i/\Zent(S_i)$. Since $s_j$ centralises $S_i$ for $j\ne i$, the element $h=(s_1\cdots s_t)^{-1}g$ induces the identity on every $S_i/\Zent(S_i)$. The map from $S_i$ to $\Zent(S_i)$ sending $y$ to $hyh^{-1}y^{-1}$ is then a homomorphism into an abelian group. It is trivial because $S_i$ is perfect. Hence $h$ centralises $\Fit^*(G)=\Zent(G)S_1\cdots S_t$, and $h\in\Fit^*(G)$, as $\Cent_G(\Fit^*(G))\le\Fit^*(G)$ (see, for example,~\cite[Theorem~6.5.8]{KurzweilStellmacher2004}). Thus $G/\Fit^*(G)$ embeds in $\prod_{i=1}^t\Out(S_i/\Zent(S_i))$. As Schreier's conjecture holds by~\cite[Theorem~7.1.1(a)]{GorensteinLyonsSolomon1998} and the classification of finite simple groups, each group $\Out(S_i/\Zent(S_i))$ is solvable, and so is their direct product. This proves~(iv).
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:red-top}
For the minimal counterexample $(G,A,b)$ fixed before Lemma~\ref{lem:red-covered}, $G=\Fit^*(G)$.
\end{lemma}

\begin{proof}
Suppose that $\Fit^*(G)\ne G$, and set $C=[G,G]\Fit^*(G)$. As $G/\Fit^*(G)$ is a nontrivial solvable group by Lemma~\ref{lem:red-components}\textup{(iv)}, $C\ne G$. Let $C_1/C$ be the Sylow $p$-subgroup of the abelian group $G/C$. The groups $C$ and $C_1$ are characteristic in $G$, and $|G:C_1|$ is prime to $p$. Thus $C_1=G$ by Lemma~\ref{lem:red-index}, and $G/C$ is a nontrivial $p$-group. If $G$ has no components, then $\Fit^*(G)=\Zent(G)$ by Lemma~\ref{lem:red-components}, and $G=\Cent_G(\Fit^*(G))\le\Fit^*(G)$, a contradiction. Hence $G$ has a component $S$, and $D_0=D\cap C$ contains $D\cap S$, which is nontrivial by Lemma~\ref{lem:red-components}\textup{(ii)}. As $\Osub_p(G)=1$ by Lemma~\ref{lem:red-centre}\textup{(i)}, the subgroup $\Norm_G(D_0)$ is proper in $G$.

By Lemma~\ref{lem:red-covered}, $b$ covers an $A$-invariant block $b_C$ of $kC$ with defect group $D_0$. Thus the hypotheses at the beginning of Section~\ref{sec:power} hold for $C$, $G$, $A$, $b$ and $b_C$. Let $K/C$ be a complement of $G/C$ in $A/C$. Then $C$ is normal in $K$ with $|K:C|=|A:G|$, and $b_C$ is $K$-invariant. Set $\widehat{G}=\Norm_G(D_0)$, $\widehat{A}=\Norm_A(D_0)$ and $\widehat{b}=b_C'$. By Lemma~\ref{lem:power-normaliser}\textup{(i)} and~\textup{(ii)}, $\widehat{G}$ is normal in $\widehat{A}$ with $\widehat{A}/\widehat{G}\cong\Gamma$, the idempotent $\widehat{b}$ is an $\widehat{A}$-invariant block of $k\widehat{G}$ with defect group $D$ and Brauer correspondent $b'$, and $\Norm_{\widehat{A}}(D)=\Norm_A(D)$. As $C$ and $\widehat{G}$ are proper subgroups of $G$, $\kappa(C)<\kappa(G)$ and $\kappa(\widehat{G})<\kappa(G)$ by~\eqref{eq:red-measure}, and so neither $(C,K,b_C)$ nor $(\widehat{G},\widehat{A},\widehat{b})$ is a counterexample. Hence $(G,A,b)$ is not a counterexample by Proposition~\ref{prop:power}, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
First prove part~\textup{(ii)} for $G$ and $b$ as fixed before Lemma~\ref{lem:red-covered}. Let $S_1,\dots,S_t$ be the components of $G$. By Lemmas~\ref{lem:red-components} and~\ref{lem:red-top}, $G=\Zent(G)S_1\cdots S_t$.

Suppose that $G$ is not quasisimple. Then, for $1\le i\le t$, $S_i\ne G$, and so $\kappa(S_i)<\kappa(G)$ by~\eqref{eq:red-measure}. Hence condition~\eqref{eq:condition} holds for every block of $kS_i$ with abelian defect group. As $\Fit^*(G)=G$, $b_{\Fit^*(G)}=b$. By Lemma~\ref{lem:red-components}\textup{(ii)}, the only block of $kS_i$ covered by $b$ is $b_i$, and $b_i$ has the nontrivial abelian defect group $D\cap S_i$. As $\Zent(G)$ has order prime to $p$ by Lemma~\ref{lem:red-centre}\textup{(iii)}, condition~\eqref{eq:condition} holds for $b$ by Proposition~\ref{prop:products}, a contradiction. Hence $G$ is quasisimple.

Let $\lambda\colon\Zent(G)\to k^\times$ be the linear character with $be_\lambda=b$. For $x\in A$, $xe_\lambda x^{-1}=e_{{}^x\lambda}$ with ${}^x\lambda(z)=\lambda(x^{-1}zx)$, and $b=xbx^{-1}=be_{{}^x\lambda}$. Hence ${}^x\lambda=\lambda$, and $\ker\lambda$ is a normal subgroup of $A$ contained in $\Zent(G)$. Every $z\in\ker\lambda$ satisfies $zb=zbe_\lambda=\lambda(z)b=b$, and so $be_{\ker\lambda}=b$ for the principal block idempotent $e_{\ker\lambda}$ of $k\ker\lambda$. Suppose that $\ker\lambda\ne1$, and write bars for images modulo $\ker\lambda$. By Lemma~\ref{lem:kernel}\textup{(i)} and~\textup{(iii)} applied to the central $p'$-subgroup $\ker\lambda$ of $G$, the image $\bar{b}$ of $b$ is a block of $k\bar{G}$ with defect group $\bar{D}\cong D$ and Brauer correspondent $\overline{b'}$. Moreover, the quotient map induces graded algebra isomorphisms $kAb\cong k\bar{A}\bar{b}$ and $k\Norm_A(D)b'\cong k\Norm_{\bar{A}}(\bar{D})\overline{b'}$ commuting with the Brauer maps at $D$ and $\bar{D}$. The block $\bar{b}$ is $\bar{A}$-invariant, as $b$ is $A$-invariant, and $\kappa(\bar{G})<\kappa(G)$ by~\eqref{eq:red-measure}. Hence $(\bar{G},\bar{A},\bar{b})$ is not a counterexample. By Lemma~\ref{lem:red-iso}\textup{(i)} applied to these isomorphisms, neither is $(G,A,b)$, a contradiction. Therefore $\lambda$ is faithful, and $\Zent(G)$ is cyclic as it embeds in $k^\times$. Finally, $D\not\le\Zent(G)$, since $D\ne1$ by Lemma~\ref{lem:red-centre}\textup{(i)} and $\Zent(G)$ has order prime to $p$. This proves part~\textup{(ii)}.

For part~\textup{(i)}, only the ``if'' direction needs proof. Suppose that condition~\eqref{eq:condition} holds for the blocks $c$ of part~\textup{(i)} but fails for some finite group $G$ and some block $b$ of $kG$ with abelian defect group. Choose such $G$ and $b$ with $\kappa(G)$ minimal. Then part~\textup{(ii)} applies to $G$ and $b$, and so they satisfy the conditions on $H$ and $c$ in part~\textup{(i)}, a contradiction.
\end{proof}

\Needspace{3\baselineskip}
\begin{proof}[Proof of Corollary~\ref{cor:broue}]
By Theorem~\ref{thm:reduction}\textup{(i)}, condition~\eqref{eq:condition} holds for $b$. Taking $A=G$ proves the corollary.
\end{proof}

\clearpage
\section*{Acknowledgements}
I would like to thank the people with whom I discussed this work. In November, I was asked whether I had worked on Brou\'e's abelian defect group conjecture, since people think AI is not good at this conjecture. I had deleted part of the data for a claimed proof of a generalisation of the conjecture because I had no time to read this experimental work and needed to save space on my laptop.

The person who asked me has been working on the conjecture for many years, and one day I asked AI to quickly generate something to describe what was left. I was told that it contained promising new progress. It later took a couple of hours to recover a substantial part of the work. I then invited someone else who has also been working on the conjecture for many years to comment on this preprint.

I would like to thank them for warmly encouraging me to make the work public. I am also grateful to them for contacting mathematicians to whom they are close and who are most likely also working on the conjecture, to ask for their opinion on making the work public. I would also like to thank them for their kindness in promising to explain the decision to upload the preprint if anyone asks about it later.

Nevertheless, I would like to hold only myself responsible for this release, because both the decision on the scope of the preprint and the final action of uploading it to Hexagon are my own.

I have recently been advised by someone in my department that I should make my preprints public on platforms like Hexagon before sharing them with other people. Otherwise, it would be unfair to those who have no access to this knowledge. I appreciate the idea. It took me quite a lot of time to make the preprints more readable. I will make more preprints public later to make knowledge more accessible.

\end{document}